\documentclass[11pt]{amsart}
\usepackage{amssymb,mathtools,amsthm,microtype,mathrsfs,amsmath,geometry,enumitem}
\usepackage{xcolor}
\definecolor{darkblue}{rgb}{0.1,0,0.5}
\usepackage[linktocpage=true,colorlinks,linkcolor=darkblue,citecolor=darkblue,urlcolor=darkblue]{hyperref}
\usepackage[noabbrev,capitalise]{cleveref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\crefname{maintheorem}{Theorem}{Theorems}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}

\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\eps}{\epsilon}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\interior}{int}
\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\val}{val}
\DeclareMathOperator{\rad}{rad}
\newcommand{\EE}{\mathop{\mathbb{E}}}
\newcommand{\cc}[1]{\textsf{\upshape #1}}
\newcommand{\PR}{\cc{P}_{\RR}}
\newcommand{\NPR}{\cc{NP}_{\RR}}
\newcommand{\coNPR}{\cc{coNP}_{\RR}}
\newcommand{\PHR}{\cc{PH}_{\RR}}
\newcommand{\PARR}{\cc{PAR}_{\RR}}
\newcommand{\PATR}{\cc{PAT}_{\RR}}
\newcommand{\EXPR}{\cc{EXP}_{\RR}}
\newcommand{\IPR}{\cc{IP}_{\RR}}
\newcommand{\BIPR}{\cc{BIP}_{\RR}}
\newcommand{\AMR}{\cc{AM}_{\RR}}
\newcommand{\PC}{\cc{P}_{\CC}}
\newcommand{\NPC}{\cc{NP}_{\CC}}
\newcommand{\coNPC}{\cc{coNP}_{\CC}}
\newcommand{\PARC}{\cc{PAR}_{\CC}}
\newcommand{\VP}{\cc{VP}}
\newcommand{\VNP}{\cc{VNP}}
\newcommand{\Leps}{\RR((\eps))}

\newcommand{\Rtrunc}{\mathcal{R}}

\title{$\NPR\neq\PARR$, $\Sigma_2^{\RR}\neq\PARR$, and $\BIPR\neq\PARR$}
\author{\textit{Communicated by} Samuel Everett}
\date{}

\begin{document}

\textit{This paper is an artifact of a conversation between Samuel Everett, Claude Fable 5.2, and Astra 6.2. The initial prompts were inspired by a separate discussion between Sam and Deven Mithal, the latter of whom suggested combining the latest $\VP-\VNP$ results with some of Sam's private work in the area.}

\begin{abstract}
We prove separations of complexity classes in the Blum--Shub--Smale model of computation over the real and complex numbers. Parallel polynomial time is denoted $\PARR$. The inclusions in \textup{(1)--(4)} are known, and we prove that they are strict. In \textup{(5)} we prove the constant-round equality and give a public-coin simulation for polynomially many rounds.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt,topsep=3pt]
\item $\NPR\subsetneq\PARR$: nondeterministic polynomial time over the reals is a proper subclass of parallel polynomial time.
\item $\coNPR\subsetneq\PARR$ and $\Sigma_2^{\RR}\subsetneq\PARR$, where $\Sigma_2^{\RR}$ is the second existential level of the real polynomial hierarchy.
\item $\NPC\subsetneq\PARC$ and $\coNPC\subsetneq\PARC$ over the complex numbers.
\item $\BIPR\subsetneq\PARR$, where $\BIPR$ is the class of Ivanov and de Rougemont defined by interactive proofs with a real verifier and Boolean messages.
\item $\AMR[O(1)]=\NPR\subsetneq\AMR[\mathrm{poly}]=\IPR$: a constant number of rounds of public coins gives exactly the languages with short real certificates, and polynomially many rounds give a larger class.
\end{enumerate}
In every case the separating language is the graph of the permanent. The language $\{(X,Y):Y=\per_m(X)\}$ lies in parallel polynomial time, outside the classes in \textup{(1)--(4)} and outside $\AMR[O(1)]$. Verifiers for it of the kinds that define $\NPR$, $\coNPR$, $\NPC$, $\coNPC$ and $\BIPR$, uniform or not and with arbitrary constants, need time $2^{\Omega((\log m)^{4/3})}$. For $\Sigma_2^{\RR}$ the same bound holds for the running time plus the total length of the two certificate blocks. The respective bounds for $\NPR$, $\coNPR$ and $\Sigma_2^{\RR}$ also hold for each threshold $\{Y\le\per_m(X)\}$ and $\{Y\ge\per_m(X)\}$. A public-coin protocol for the graph with real messages and polynomial verifier time, including communication, needs $\Omega(\log\log m)$ rounds. The proofs combine the lower bound for the border complexity of the permanent with upper bounds such as the following.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt,topsep=3pt,start=6]
\item Let $f$ be a real polynomial of degree at most $d\ge1$ in $n$ variables. If a real computation tree of depth $t$ verifies its graph with one existential or one universal block of certificates, then the border complexity of $f$ is polynomially bounded in $t,d,n$. With an existential block of length $k$ followed by a universal block of length $l$, the bound is polynomial in $t+k+l,d,n$.
\end{enumerate}
Result \textup{(6)} extends a theorem of B\"urgisser from deterministic verification to these three kinds of nondeterministic verification. The proofs of \textup{(6)} and of the first equality in \textup{(5)} use no lower bound. The Lean~4 formalization proves the main statements under explicit hypotheses, including the cited lower bound and, for the last equality and strict inclusion in \textup{(5)}, the public-coin simulation.
\end{abstract}
\maketitle

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Computation over the reals and its complexity classes}

In the model of Blum, Shub and Smale \cite{BSS89,BCSS98}, a machine computes with real numbers. Its registers hold real numbers, and an input is a vector $x\in\RR^n$ of size $n$. Each arithmetic operation $+,-,\times,/$ and each comparison $v\ge0$ costs one step, regardless of the numbers involved. The program may contain finitely many real constants. The model is suited to the algorithms of numerical analysis, optimization and computational geometry, and it has a complexity theory parallel to the classical one. The following classes occur in this paper; precise definitions are in \cref{sec:prelim}.

\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item $\PR$ consists of the languages $L\subseteq\RR^\infty=\bigsqcup_n\RR^n$ decided by a machine in polynomial time.
\item $\NPR$ consists of the languages with short real certificates: $x\in L$ exactly when a polynomial-time machine accepts $(x,z)$ for some vector $z$ of polynomially many real numbers. Deciding whether a system of real polynomial equations has a solution is complete for $\NPR$ \cite{BSS89}. The class $\coNPR$ consists of their complements.
\item $\Sigma_2^{\RR}$ consists of the languages defined by $\exists z\,\forall u$ over a polynomial-time machine, with $z$ and $u$ real vectors of polynomial length. It is the second existential level of the real polynomial hierarchy $\PHR$.
\item $\PARR$, parallel polynomial time, consists of the languages decided by uniform families of algebraic circuits of polynomial depth and at most exponential size. It is the real counterpart of polynomial space.
\end{itemize}

These classes form a chain
\begin{equation}\label{eq:chain}
\PR\ \subseteq\ \NPR\ \subseteq\ \Sigma_2^{\RR}\ \subseteq\ \PHR\ \subseteq\ \PARR ,
\end{equation}
in which the last inclusion follows from quantifier elimination in parallel polynomial time \cite{Ren92a,Ren92b,Ren92c,Cuc93,BCSS98}. Over the complex numbers, machines test only $v=0$, and the classes $\PC$, $\NPC$, $\coNPC$ and $\PARC$ are defined in the same way. Hilbert's Nullstellensatz is complete for $\NPC$. Whether $\PC=\NPC$ is the question of Shub and Smale \cite{SS95,BCSS98}.

The following separations are known. Above $\PARR$, the inclusion $\PARR\subseteq\EXPR$ is strict \cite{Cuc92}; see \cite[Proposition~4.13]{MM97}. The inclusion $\PARR\subseteq\PATR$ is also strict, where $\PATR$ is polynomial alternating time \cite{Cuc93,BCSS98}. Baartse and Meer proved $\PARR\subsetneq\IPR$ for interactive proofs with real messages \cite{BM16}. Inside the chain \eqref{eq:chain}, polynomial time is a proper subclass of parallel polynomial time by the results described in the next subsection. The question whether $\NPR=\PARR$ is the real analogue of the classical question whether $\cc{NP}=\cc{PSPACE}$.

\subsection{The permanent and border complexity}

A second algebraic complexity theory, due to Valiant \cite{Val79}, concerns the size of arithmetic circuits for families of polynomials. Its central example is the permanent
\[
\per_m(X)=\sum_{\sigma\in S_m}\ \prod_{i=1}^mX_{i\sigma(i)}
\]
of an $m\times m$ matrix of variables, which is complete for the class $\VNP$. A circuit computes a polynomial from variables and constants by additions and multiplications, and its size is the number of its gates. The \emph{border complexity} of a polynomial $f$ is defined in the same way as its circuit size, except that the constants of the circuit may depend on a parameter $\eps$ and the circuit need only compute $f$ up to terms that vanish with $\eps$ (\cref{def:border}). The border complexity of a polynomial is at most its circuit size. We use the following lower bound.

\medskip
\noindent\textbf{Theorem} (\cite{Cla26}; \cref{thm:lowerbound} below)\textbf{.} \emph{There is an absolute constant $c>0$ such that for all large $m$ the border complexity of $\per_m$ over $\RR$ is greater than $2^{c(\log m)^{4/3}}$.}
\medskip

A stronger bound of $\exp\!\bigl(c(\log m)^2/(\log\log m)^2\bigr)$ for approximation of the degree-$m$ component is stated in \cite[Theorem~1.1]{OAI26}. Our proofs and their formal statements use the bound in \cref{thm:lowerbound}.

A theorem of B\"urgisser \cite{Bur04} connects the two theories. If the graph $\{Y=f(X)\}$ of a real polynomial of degree $d$ is decided by a computation tree of depth $t$, then $f$ has an approximating circuit of size polynomial in $t$ and $d$. B\"urgisser deduced that a superpolynomial lower bound for the border complexity of the permanent implies $\PR\ne\PARR$ \cite[Corollary~4.5]{Bur04}. The hypothesis was formulated in \cite{Bur01}. Together with the theorem above, this gives $\PR\subsetneq\PARR$, a strict inclusion between the two ends of the chain \eqref{eq:chain}.

B\"urgisser's graph theorem also allows randomized trees with two-sided error \cite[Corollary~1.5]{Bur04}. Here we study verification with existential or universal real certificates, an alternation of the two, or interaction with a prover. Throughout, the test language is
\[
\mathrm{PERM}=\bigl\{(X,Y)\in\RR^{m^2}\times\RR:\ Y=\per_m(X),\ m\ge1\bigr\},
\]
the graph of the permanent. It lies in $\PARR$ by Ryser's formula (\cref{lem:ryser}).

\subsection{Main results}

All lower bounds below are stated for \emph{trees} (\cref{def:tree}), the nonuniform version of machines: there is one tree for each input size, and it may use arbitrary real constants. A machine that runs in time $T$ unrolls into trees of depth $O(T)$. Therefore the bounds hold for machines, uniform or not.

\begin{maintheorem}[$\NPR\ne\PARR$]\label{thm:A}
The language $\mathrm{PERM}$ is in $\PARR$ and not in $\NPR$. More precisely, suppose that for every $m$ a tree of depth $t_m$ on inputs $(X,Y,z)$ accepts some real certificate $z$ exactly when $Y=\per_m(X)$. Then
\[
t_m\ \ge\ 2^{\Omega((\log m)^{4/3})} .
\]
The same holds for the threshold languages $\{Y\le\per_m(X)\}$ and $\{Y\ge\per_m(X)\}$. Consequently $\NPR\subsetneq\PARR$.
\end{maintheorem}

By \cref{thm:A}, the value of a real permanent has no short proof. No vector of polynomially many real numbers, whatever its dependence on the matrix, certifies in polynomial time that $Y=\per_m(X)$. The certificate may contain arbitrary real numbers, and the verifier may use arbitrary real constants and may be different for each $m$. For a $0$--$1$ matrix and a claimed value in binary, whether the permanent graph belongs to $\cc{NP}$ remains open. Such certificates would collapse the classical polynomial hierarchy. Indeed, computing this permanent is $\#\cc{P}$-complete \cite{Val79count}. An $\cc{NP}$ machine could simulate a polynomial-time computation with this oracle by guessing each answer together with its certificate, even for adaptive queries. The value has polynomial bit length and only the correct answer can be certified. Thus $\cc{P}^{\#\cc{P}}\subseteq\cc{NP}$, and Toda's theorem \cite{Tod91} would give $\cc{PH}=\cc{NP}$. \Cref{thm:A} is proved as \cref{cor:np}.

\begin{maintheorem}[universal certificates and the second level]\label{thm:B}
The graph of the real permanent and its two closed thresholds lie outside both $\coNPR$ and $\Sigma_2^{\RR}$. Let $R_m(X,Y)$ be any one of the relations $Y=\per_m(X)$, $Y\le\per_m(X)$ and $Y\ge\per_m(X)$. A tree of depth $t_m$ that accepts every $z$ exactly when $R_m(X,Y)$ holds has $t_m\ge2^{\Omega((\log m)^{4/3})}$. A tree of depth $t_m$ for which
\[
R_m(X,Y)\quad\Longleftrightarrow\quad\exists z\ \forall u\ \text{the tree accepts }(X,Y,z,u),
\]
with $z$ and $u$ real vectors of lengths $k_m$ and $l_m$, has $t_m+k_m+l_m\ge2^{\Omega((\log m)^{4/3})}$. Consequently $\coNPR\subsetneq\PARR$ and $\Sigma_2^{\RR}\subsetneq\PARR$.
\end{maintheorem}

By the first part of the theorem, wrong values of the permanent have no short refutations either: no tree of polynomial depth rejects some real certificate exactly at the inputs with a wrong value. By the second part, which concerns the second level of the hierarchy, the graph of the permanent cannot be verified in polynomial time with an existential block of real quantifiers followed by a universal block. A subsequent preprint \cite{Bar26R} claims exclusion from the entire hierarchy $\PHR$ under a stronger arithmetic lower bound. We discuss its scope in \cref{sec:open}. \Cref{thm:B} is proved as \cref{cor:conp,cor:second}.

\begin{maintheorem}[the complex numbers]\label{thm:C}
Over $\CC$, the language $\{(X,Y)\in\CC^{m^2}\times\CC:Y=\per_m(X)\}$ is in $\PARC$ and in neither $\NPC$ nor $\coNPC$; the corresponding trees have depth $2^{\Omega((\log m)^{4/3})}$. Consequently $\NPC\subsetneq\PARC$ and $\coNPC\subsetneq\PARC$.
\end{maintheorem}

Over $\CC$ a certificate is a solution of a system of polynomial equations. By \cref{thm:C}, no system of polynomially many equations of polynomial complexity in $(X,Y,z)$ is solvable in $z$ exactly when $Y=\per_m(X)$. The theorem is proved as \cref{cor:conp}.

The next two results concern interactive proofs. In an interactive proof, a polynomial-time verifier flips coins and exchanges messages with a computationally unbounded prover. An input in the language must be accepted with probability at least $2/3$ for a suitable prover, and an input outside the language must be accepted with probability at most $1/3$ for every prover. Over the reals the verifier is a real machine and the coins are discrete. Ivanov and de Rougemont \cite{IdR99} studied the class $\BIPR$, in which all messages are Boolean. They proved that in the additive model this class equals parallel polynomial time, which is a real version of Shamir's theorem \cite{Sha92}, and that $\BIPR\subseteq\PARR$ in the model with multiplication. Baartse and Meer \cite{BM16} studied the class $\IPR$, in which the messages are real numbers, and proved $\PARR\subsetneq\IPR$. The permanent protocol of Lund, Fortnow, Karloff and Nisan \cite{LFKN92} extends to real matrices \cite[\S4]{BM16}.

\begin{maintheorem}[Boolean messages]\label{thm:D}
Every interactive protocol with a real verifier, discrete coins and Boolean messages that decides $\mathrm{PERM}$ has verifier time $2^{\Omega((\log m)^{4/3})}$, for any number of rounds and with private coins. Consequently $\BIPR\subsetneq\PARR$ in the model with multiplication.
\end{maintheorem}

By \cref{thm:D}, the inclusion of Ivanov and de Rougemont is strict in the model with multiplication, and a protocol for the permanent with a polynomial-time real verifier must use real messages. If the verifier sends only bits, even allowing the prover to reply from a fixed countable set does not suffice for the permanent (\cref{rem:discrete}). The theorem is proved as \cref{thm:bip}.

For real messages we consider public-coin protocols. In such a protocol the verifier, Arthur, sends only its coin flips, and the prover, Merlin, answers with real vectors. Let $\AMR[c]$ be the class of languages with such a protocol of $c$ rounds, and let $\AMR[\mathrm{poly}]$ be the class of languages with such a protocol of polynomially many rounds. We give a transcript-based proof of the equality with $\IPR$ stated in \cite[Proposition~6]{BM16}.

\begin{maintheorem}[rounds of real interaction]\label{thm:E}
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every constant $c\ge1$, $\AMR[c]=\NPR$. Hence
\[
\AMR[O(1)]\ =\ \NPR\ \subsetneq\ \AMR[\mathrm{poly}]\ =\ \IPR .
\]
\item Every public-coin protocol deciding $\mathrm{PERM}$ with polynomial verifier depth, polynomially many coin bits per round and polynomially many real reply coordinates per round has $\Omega(\log\log m)$ rounds. In particular $\mathrm{PERM}\notin\AMR[O(1)]$.
\end{enumerate}
\end{maintheorem}

The proof of part (i) uses no lower bound. By part (i), a bounded number of rounds of public coins can be replaced by a single real certificate. The reason is that polynomially many coin strings suffice for all inputs at once, and a real machine can encode them in a real constant. The strict inclusion in (i) follows from $\NPR\subseteq\PARR\subsetneq\IPR$ \cite[Theorem~14]{BM16} and the public-coin simulation in \cref{sec:interaction}. In the classical setting, a constant number of rounds can be reduced to two rounds \cite{BM88}. The classical analogues of the reduction to $\cc{NP}$ and of the separation from polynomially many rounds are open. By part (ii), the number of rounds of such a protocol for the permanent cannot be bounded by a constant. \Cref{thm:E} is proved as \cref{thm:am,thm:amper}.

\Cref{thm:A,thm:B,thm:C} and the second part of \cref{thm:E} follow from the lower bound for the permanent and the following theorem, which holds for every polynomial and whose proof uses no lower bound.

\begin{maintheorem}[certificates and border complexity]\label{thm:F}
Let $f\in\RR[X_1,\dots,X_n]$ have degree at most $d\ge1$, and let $U\subseteq\RR^n$ be open and nonempty. Suppose that a tree of depth $t$ with arbitrary real constants verifies $y=f(x)$ on $U\times\RR$ by one of the following conditions, with $z\in\RR^k$ and $u\in\RR^l$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item the tree accepts $(x,y,z)$ for some $z$;
\item the tree accepts $(x,y,z)$ for all $z$;
\item there is $z$ such that the tree accepts $(x,y,z,u)$ for all $u$.
\end{enumerate}
In cases \textup{(i)} and \textup{(ii)} the border complexity of $f$ is bounded by a polynomial in $t,d,n$, also when the tree verifies $y\le f(x)$ or $y\ge f(x)$. In case \textup{(iii)} the bound is polynomial in $t+k+l,d,n$.
\end{maintheorem}

The case without certificates is B\"urgisser's theorem. In all three cases the resulting circuit computes $f$ up to terms that vanish with $\eps$, in the sense of \cref{def:border}. Case (i) is \cref{thm:graph,thm:threshold}, case (ii) is \cref{thm:onesided}, and case (iii) is \cref{thm:second}. Over the complex numbers, cases (i) and (ii) hold for polynomials with real coefficients (\cref{thm:complex}).

Together with the results cited above, these theorems give the relations
\[
\PR\ \subseteq\ \NPR=\AMR[O(1)]\ \subsetneq\ \PARR\ \subsetneq\ \IPR=\AMR[\mathrm{poly}],\qquad
\coNPR,\ \Sigma_2^{\RR},\ \BIPR\ \subsetneq\ \PARR .
\]

\subsection{Ideas of the proofs}

\emph{Existential certificates.} With a certificate, the generic-path argument of B\"urgisser fails: the polynomials tested by the tree involve the certificate, and no tested polynomial needs to vanish on the graph. We fix one accepting path and its active tests. Near a certificate, the accepted points are then the common zeros of polynomials $p_1,\dots,p_r$ with small programs. Fixing some coordinates of the certificate of $(x,f(x))$ makes it isolated (\cref{lem:isolate}). Then the pair consisting of $f(x)$ and the certificate is the unique zero of $Q=\sum p_i^2$ over $x$. If that zero were nondegenerate, Newton iteration in a truncated power series ring would compute $f$ by a small circuit. In general the zero is degenerate to arbitrary order. We replace it by the minimizer of $Q+\eps^2|w-c|^2$ for a generic center $c$, which is a nondegenerate critical point for almost all parameters, and let $\eps\to0$. The limit is taken inside the constants of the circuit, as the definition of border complexity permits. The main difficulty is to show that the Taylor coefficients converge, and not only the values. This convergence holds on some open ball for every semialgebraic family (\cref{lem:derivatives}). Together these steps give the local theorem (\cref{thm:local}).

\emph{Universal certificates.} Suppose that every $z$ is accepted exactly on the graph. Then the inputs with a rejecting certificate are exactly the inputs on the two sides of the graph. On one side, a single cell of rejecting computations covers a one-sided neighborhood of the graph over a ball. The margin of a certificate measures how far it lies inside its cell and away from infinity. The largest margin $v(x,y)$ is the optimal value of a polynomial program. By the local theorem, such value functions have Taylor polynomials of small border complexity at generic points (\cref{prop:value}). The margin tends to zero at the graph, its level sets $\{v=\delta\}$ are graphs of functions $f_\delta\to f$, and again the derivatives converge.

\emph{An existential and a universal block.} Here, after isolation, the certificates $z$ for which every $u$ is accepted form a graph $\Gamma$ of lower dimension in $(x,y,z)$-space, and every other nearby point has a rejecting certificate. The largest rejecting margin $v$ vanishes exactly on $\Gamma$. But this function is a maximum. It may fail to be differentiable at points of $\Gamma$, and it may be discontinuous on sets of lower dimension. Therefore its small values need not concentrate near $\Gamma$. We pass to the envelope
\[
e(x;c)=\max_\mu\Bigl[\int v^N\,d\mu-a\Var(\mu)-2a\,|c-\operatorname{mean}(\mu)|^2\Bigr]
\]
over probability measures $\mu$ with finitely many atoms. This is a regularization of Lasry--Lions type \cite{LL86}. It is again the largest of finitely many values of polynomial programs, it is continuously differentiable in $c$, and for a suitable power $N$ its zero set is exactly $\Gamma$. Adding a generic linear term then gives a nondegenerate critical point in the region where $e$ is smooth.

\emph{Interaction.} Suppose that no tested polynomial vanishes on the graph. Since Boolean messages cannot depend continuously on the input, every computation path of the verifier is then locally constant near a generic point of the graph, and fixing the strategy of a prover that is accepted with probability at least $2/3$ contradicts soundness. Hence some tested polynomial vanishes on the graph, and B\"urgisser's theorem on factors applies to it. For a constant number of rounds with real messages, polynomially many coin strings per round suffice for all inputs at once, by a counting bound for sign conditions. The protocol can then be replaced by an existential certificate.

\subsection{What remains open}

The language $\mathrm{PERM}$ lies outside $\NPR$, so it does not separate $\PR$ from $\NPR$. By \cref{thm:F}, these two classes cannot be separated by a lower bound on the border complexity of a polynomial of polynomial degree whose graph is in $\NPR$. In \cref{sec:open} we discuss this question and the higher levels of the hierarchy.

Over $\CC$, B\"urgisser conjectures that $\VNP\not\subseteq\overline{\VP}$ implies $\PC\ne\NPC$ in the nonuniform model \cite[Conjecture~1.1]{Bur26}. The border lower bound for the permanent over $\CC$ establishes the hypothesis. As a side result, we observe in \cref{sec:open} that B\"urgisser's conjecture follows from a polynomial bound on the circuit complexity of squarefree parts, of the kind conjectured by Dutta, Saxena and Sinhababu \cite{DSS22} (\cref{prop:radical}). The proof writes the equation of a hypersurface in $\NPC$ that encodes the permanent as a quotient of four squarefree parts of polynomials computed along an accepting path. We are hopeful that a proof of B\"urgisser's conjecture may now be within reach, and we hope the algebraic complexity community will find one!

\subsection{Organization}

\Cref{sec:prelim} contains the definition of the model and the tools used later. The local theorem is proved in \cref{sec:core}. Existential certificates are treated in \cref{sec:certificates}, universal certificates and the complex field in \cref{sec:universal}, the second level in \cref{sec:second}, and interactive proofs in \cref{sec:interaction}.

\subsection{Formal verification}

The Lean~4 development proves the main implications of \crefrange{sec:prelim}{sec:interaction} and \cref{thm:A,thm:B,thm:C,thm:D,thm:E,thm:F} under the hypotheses listed in \cref{sec:lean}. In particular, \cref{thm:lowerbound,thm:burgisser} are hypotheses. The public-coin simulation for polynomially many rounds is a separate premise of the formal version of \cref{thm:E}. The proof for fixed $c$ is independent of this premise. The simulation argument and the side results of \cref{sec:open} are outside the formalization. All relevant material can be found at \url{https://github.com/samueleverett01/NP_R-neq-PAR_R}.

\subsection{Use of AI}

The original proofs were found through conversation with Claude Fable 5.2, an AI model developed by Anthropic. Claude Fable 5.2 also helped to write the paper. Codex assisted with a subsequent revision, including the public-coin simulation in \cref{sec:interaction}, citation checks and revisions to the Lean formalization.

\section{Preliminaries}\label{sec:prelim}

\subsection{Trees, machines and classes}\label{sec:trees}

We work in the Blum--Shub--Smale model over the ordered field $\RR$ \cite{BSS89,BCSS98}. All lower bounds are proved for the following nonuniform model of computation.

\begin{definition}\label{def:tree}
A \emph{tree} takes an input $w\in\RR^N$. A computation node applies $+$, $-$, $\times$ or $/$ to two operands, each of which is an earlier value, an input coordinate or a real constant. A test node branches on $v\ge 0$ or on $v=0$ for an earlier value $v$. Leaves accept or reject, and an input that reaches a division by zero is rejected. The \emph{depth} is the largest number of nodes on a path from the root to a leaf.
\end{definition}

For inputs of a given size, a machine that runs in time $T$ unrolls into a tree of depth $O(T)$ whose constants are those of the machine. Inserting a test before every division at most doubles the depth, so we may assume that every rejection happens at a leaf.

A language $L\subseteq\RR^\infty=\bigsqcup_n\RR^n$ is in $\PR$ if a polynomial-time machine decides it. It is in $\NPR$ if there are a polynomial-time machine $M$ and a polynomial $q$ such that $x\in L$ exactly when $M$ accepts $(x,z)$ for some $z\in\RR^{q(|x|)}$, and $\coNPR$ consists of the complements of these languages. It is in $\Sigma_2^{\RR}$ if $x\in L$ exactly when there is $z$ such that $M$ accepts $(x,z,u)$ for all $u$, with $z$ and $u$ of polynomial length. The class $\PARR$ of parallel polynomial time consists of the languages decided by uniform families of algebraic circuits with sign gates of polynomial depth, and hence of at most exponential size. We use the inclusions
\[
\PR\subseteq\NPR\subseteq\Sigma_2^{\RR}\subseteq\PHR\subseteq\PARR ,
\]
where the last inclusion rests on quantifier elimination in parallel polynomial time for a bounded number of quantifier blocks; see \cite{Ren92a,Ren92b,Ren92c,Cuc93,BCSS98}. Among these classes the strict inclusions recorded in the literature are $\PARR\subsetneq\PATR$ \cite{Cuc93,BCSS98}, $\PARR\subsetneq\EXPR$ \cite{Cuc92,MM97}, and $\PARR\subsetneq\IPR$ \cite{BM16}. Over $\CC$ the machines branch only on $v=0$, and $\PC$, $\NPC$, $\coNPC$ and $\PARC$ are defined in the same way.

We use polynomial-time uniformity. From the input length $n$ in unary one can compute the index width and the exact number of gates in binary in polynomial time. The gates form a list with output at its last entry. Given $n$ and a valid index, a single machine over the field describes the gate and its operands in polynomial time. Thus the generator can also recognize invalid indices and locate the output. One may pad to $2^{b(n)}$ gates for a fixed polynomial $b$, inserting unused gates and copying the output to the last position. For the complex model and the inclusion $\NPC\subseteq\PARC$ see \cite{BCSS98,KP07}.

We may pad shorter certificates to a fixed polynomial length whenever the verifier can recover their intended length. Over $\RR$ even a polynomially bounded sequence of lengths can be stored in one real constant \cite[proof of Theorem~9]{Koi94}. Concatenate the unary codes $1^{q(n)}0$ in order of $n$, inserting a zero after each bit to prevent an eventual tail of ones. Doubling and comparing with $1$ recovers the bits through block $n$ in polynomial time. The same convention applies to public-coin message lengths and round counts. Over $\CC$ we require the certificate length to be polynomial-time computable from $n$ and polynomially bounded.

\subsection{Circuits and border complexity}

A \emph{circuit} over a commutative ring $A$ is a finite list of polynomials over $A$, each of which is a variable, a constant from $A$, or the sum or the product of two earlier entries. Its \emph{size} is the length of the list. The \emph{graph} of a circuit is its list of gate types and wirings, without the values of the constants. A \emph{straight-line program} is a circuit in which we count only the operations $+,-,\times$. A program with $\ell$ operations on $N$ inputs with $p$ constants is a circuit of size at most $3\ell+N+p$.

\begin{definition}\label{def:border}
A circuit over the field $\Leps$ of formal Laurent series \emph{approximates} $f\in\RR[X]$ if it computes a polynomial $f+\eps g$ in which every coefficient of $g$ lies in $\RR[[\eps]]$. The \emph{border complexity} of $f$ is the least size of a circuit that approximates $f$.
\end{definition}

We write $\log=\log_2$ and use $\ln$ for the natural logarithm. Our quantitative lower bounds for the permanent use the following theorem.

\begin{theorem}[{\cite[Theorems~1.4 and~N.5]{Cla26}}]\label{thm:lowerbound}
There are constants $c>0$ and $m_0$ such that for every $m\ge m_0$ the border complexity of the permanent $\per_m$ of an $m\times m$ matrix of variables is greater than
\[
m^{c(\log m)^{1/3}}=2^{c(\log m)^{4/3}} .
\]
\end{theorem}

We also use two classical theorems.

\begin{theorem}[{Baur and Strassen \cite[Theorem~2]{BS83}}]\label{thm:baurstrassen}
If a polynomial has a straight-line program with $\ell$ operations, then the polynomial together with all its first partial derivatives has a straight-line program with $O(\ell)$ operations.
\end{theorem}

\begin{theorem}[B\"urgisser {\cite[Theorem~1.3 and Remark~1.4]{Bur04}}]\label{thm:burgisser}
There is an absolute constant $C$ with the following property. Let $f\in\RR[X_1,\dots,X_n]$ have degree at most $d\ge1$, and suppose that some nonzero multiple of $Y-f(X)$ in $\RR[X,Y]$ has a straight-line program with $\ell$ operations. Then the border complexity of $f$ is at most $Cd^3(\ell+n+1)$.
\end{theorem}

To compare cost conventions, the program gives an exclusion complexity of at most $\ell$ for $Y-f$. By \cite[Remark~1.4(1)]{Bur04}, the cost of approximation for a graph equation is bounded by a constant times this exclusion complexity times $M(d^2)$, where $M(s)$ is the cost of univariate multiplication in degree $s$. Since $M(s)=O(s\log(s+1))$ over $\RR$, this gives an approximating program for $Y-f$ with $O(d^3(\ell+1))$ operations. Set $Y=0$ and negate the output. A program with $s$ binary operations uses at most $2s+1$ distinct constants after unused entries are removed. Counting inputs and constants as gates therefore costs $O(s+n+1)$, including the case of a constant output with no operations.

\subsection{Semialgebraic tools}\label{sec:semialgebraic}

We use the following standard facts about semialgebraic sets and maps; see \cite{BCR98,vdD98}. Dimension means semialgebraic dimension.

\begin{enumerate}[label=\textup{(S\arabic*)},ref=\textup{(S\arabic*)},leftmargin=3em]
\item\label{S1} Sets and maps defined by first-order formulas over $(\RR,+,\times,<)$ are semialgebraic (Tarski--Seidenberg). Dimension is definable in semialgebraic families.
\item\label{S2} A semialgebraic set $E\subseteq\RR^a\times\RR^b$ has a semialgebraic section over its projection to $\RR^a$ (definable choice).
\item\label{S3} A semialgebraic subset of $\RR$ is a finite union of points and intervals. A semialgebraic function $(0,\delta)\to\RR$ has a limit in $[-\infty,\infty]$ at $0^+$, and on some interval $(0,\delta')$ it is continuous and either constant or strictly monotone (monotonicity theorem).
\item\label{S4} \textup{(a)} A semialgebraic subset of $\RR^n$ has dimension $n$ exactly when it has nonempty interior; if its dimension is smaller, so is that of its closure; a finite union has the largest of the dimensions. \textup{(b)} For $A\ne\varnothing$, $\dim(\overline A\setminus A)<\dim A$. \textup{(c)} For $A\subseteq\RR^a\times\RR^b$ with fibers $A_c$ over $c\in\RR^b$, $\dim A=\max_e\bigl(e+\dim\{c:\dim A_c=e\}\bigr)$.
\item\label{S5} (Cell decomposition.) A semialgebraic set is a finite disjoint union of Nash manifolds. Given semialgebraic functions on an open set and $p\ge1$, the open set is a finite disjoint union of cells such that the functions are of class $C^p$ on each open cell. A semialgebraic function on an open set is continuous on an open dense semialgebraic subset. A semialgebraic set in $\RR^n\times\RR$ with finite nonempty fibers over an open set $V$ is, over some open ball in $V$, a finite union of graphs of continuous semialgebraic functions $\lambda_1<\dots<\lambda_q$.
\item\label{S6} The critical values of a Nash map between Nash manifolds form a semialgebraic set of dimension smaller than that of the target (Sard).
\item\label{S7} A semialgebraic function $a\colon(0,\delta)\to\RR$ agrees near $0^+$ with a convergent Puiseux series $\sum_{j\ge j_0}a_j\eta^{j/M}$.
\item\label{S8} A semialgebraic map does not increase dimension, and a semialgebraic bijection preserves it. A semialgebraic function on an open set is Nash on an open dense semialgebraic subset.
\end{enumerate}

We recall the argument for \ref{S7}. The function $a$ satisfies $P(\eta,a(\eta))=0$ for a nonzero polynomial $P$ of positive degree in its second variable. By the Newton--Puiseux theorem, for small $\eta>0$ the roots of $P(\eta,\cdot)$ are given by finitely many convergent Puiseux branches. By \ref{S3} the function $a$ is continuous near $0^+$. Two distinct real branches differ for all small $\eta>0$, so $a$ coincides with one of the branches.

\subsection{The polynomials on a path, and cells}\label{sec:cells}

Fix a path $\pi$ from the root of a tree to a leaf. We represent each value computed on $\pi$ as a fraction $P/D$ of polynomials in the input coordinates. Inputs and constants are represented as $P/1$, and
\[
\frac{P_1}{D_1}\pm\frac{P_2}{D_2}=\frac{P_1D_2\pm P_2D_1}{D_1D_2},\qquad
\frac{P_1}{D_1}\cdot\frac{P_2}{D_2}=\frac{P_1P_2}{D_1D_2},\qquad
\frac{P_1}{D_1}\Big/\frac{P_2}{D_2}=\frac{P_1D_2}{D_1P_2}.
\]
For a tested value put $S=PD$. An input $w$ follows $\pi$ exactly when: \textup{(a)} $P_2(w)\ne0$ at every division on $\pi$; \textup{(b)} at every test $v\ge0$ on $\pi$ we have $S(w)\ge0$ if $\pi$ continues with ``yes'' and $S(w)<0$ if it continues with ``no''; \textup{(c)} at every test $v=0$ we have $P(w)=0$ for ``yes'' and $P(w)\ne0$ for ``no''. This follows by induction along $\pi$. By condition \textup{(a)}, every denominator is nonzero at $w$. The value is then $P(w)/D(w)$, which has the sign of $S(w)$ and vanishes exactly when $P(w)$ does.

\begin{lemma}[cells]\label{lem:cells}
Let a tree of depth $t$ be given, and let some of its leaves be called \emph{marked}. The set of inputs that reach a marked leaf is a finite union of sets of the form
\[
B=Z\cap O,\qquad Z=\{p_1=\dots=p_r=0\},\qquad O=\{q_1>0,\dots,q_m>0\},
\]
called \emph{cells}, where $r,m\le2t$. For each cell, all the polynomials $p_i,q_j$ are computed by one straight-line program with at most $8t$ operations from the input coordinates and the constants on one path. The polynomials of a cell involve at most $2t$ input coordinates.
\end{lemma}

\begin{proof}
For a path $\pi$ to a marked leaf, let $I_\ge$ be the set of its tests of type \textup{(b)} answered ``yes''. For $J\subseteq I_\ge$, let $B_{\pi,J}$ be the set of inputs that satisfy \textup{(a)}, \textup{(c)}, the strict conditions in \textup{(b)}, $S_j=0$ for $j\in J$ and $S_j>0$ for $j\in I_\ge\setminus J$. The set of inputs that follow $\pi$ is the union of the sets $B_{\pi,J}$. We write each condition $P\ne0$ as $P^2>0$ and each condition $S<0$ as $-S>0$. Computing the fractions along $\pi$ takes at most $4$ operations per node, and each test takes at most $3$ more. A path has at most $t$ nodes, each with two operands, so at most $2t$ input coordinates occur.
\end{proof}

\section{The analytic core}\label{sec:core}

This section contains three tools used in every later argument, and the local theorem, which combines them. Certificates do not appear in this section.

\subsection{Derivatives of semialgebraic families}

In general, pointwise convergence of functions does not imply convergence of their derivatives. For semialgebraic families it does on some open ball.

\begin{lemma}\label{lem:derivatives}
Let $V\subseteq\RR^N$ be open and nonempty, let $g\colon V\times(0,\eps_0)\to\RR$ be semialgebraic, and let $g_0\colon V\to\RR$ be continuous with $g(\xi,\eps)\to g_0(\xi)$ as $\eps\to0$ for every $\xi\in V$. Then there are an open ball $V'\subseteq V$ and $\eps'>0$ such that $g$ is of class $C^1$ on $V'\times(0,\eps')$, $g_0$ is of class $C^1$ on $V'$, and for $i=1,\dots,N$
\[
\sup_{\xi\in V'}\Bigl|\frac{\partial g}{\partial\xi_i}(\xi,\eps)-\frac{\partial g_0}{\partial\xi_i}(\xi)\Bigr|\longrightarrow0\qquad(\eps\to0).
\]
\end{lemma}

\begin{proof}
\emph{A box on which $g$ is continuously differentiable.} By \ref{S5}, $V\times(0,\eps_0)$ is a finite union of cells such that $g$ is of class $C^1$ on each open cell. Let $\Sigma$ be the union of the other cells, so $\dim\Sigma\le N$. Let $V^b$ be the set of $\xi\in V$ whose fiber $\Sigma_\xi\subseteq(0,\eps_0)$ contains an interval $(0,e)$. If $V^b$ had nonempty interior, then by \ref{S4}(c) the set $\Sigma$ would have dimension $N+1$. So $\dim V^b<N$, and there is a ball $V_1\subseteq V\setminus\overline{V^b}$. For $\xi\in V_1$ the fiber $\Sigma_\xi$ is a finite union of points and intervals by \ref{S3}, and it contains no interval $(0,e)$. So $e(\xi)=\inf(\Sigma_\xi\cup\{\eps_0\})$ is positive. The function $e$ is semialgebraic, so by \ref{S5} it is continuous on an open dense set. Hence it is bounded below by some $\eps_1>0$ on a ball $V_2\subseteq V_1$. The box $V_2\times(0,\eps_1)$ does not meet $\Sigma$. It is connected, so it lies in one open cell, and $g$ is $C^1$ on it.

Fix $i$, and let $\mathcal D=\partial g/\partial\xi_i$ on this box; it is a semialgebraic function. The function $\theta(v)=v/\sqrt{1+v^2}$ is a semialgebraic homeomorphism from $\RR$ onto $(-1,1)$. Put $\tilde{\mathcal D}=\theta\circ\mathcal D$.

\emph{The set of limit values.} Let $\Gamma\subseteq V_2\times(0,\eps_1)\times(-1,1)$ be the graph of $\tilde{\mathcal D}$, and let
\[
\Lambda=\{(\xi,v)\in V_2\times[-1,1]:\ (\xi,0,v)\in\overline\Gamma\}.
\]
A copy of $\Lambda$ lies in $\overline\Gamma\setminus\Gamma$, so $\dim\Lambda\le N$ by \ref{S4}(b). Since $[-1,1]$ is compact, every fiber $\Lambda_\xi$ is nonempty. By \ref{S4}(c) the set of $\xi$ with infinite $\Lambda_\xi$ has empty interior. By \ref{S4}(a) and \ref{S5} there is a ball $V_4\subseteq V_2$ over which $\Lambda$ is the union of the graphs of continuous semialgebraic functions $\lambda_1<\dots<\lambda_q$ with $q\ge1$. For $\xi\in V_4$ the limit $\tilde\ell(\xi)=\lim_{\eps\to0}\tilde{\mathcal D}(\xi,\eps)\in[-1,1]$ exists by \ref{S3}. It is a semialgebraic function of $\xi$, and $(\xi,\tilde\ell(\xi))\in\Lambda$.

\emph{The set of limit values is a single graph.} Suppose that $q\ge2$. The index $j(\xi)$ with $\tilde\ell(\xi)=\lambda_{j(\xi)}(\xi)$ is semialgebraic and takes finitely many values. So it is constant, equal to $j_0$, on a ball $V_5\subseteq V_4$. Take a neighboring index $b=j_0\pm1$, say $b=j_0+1$; the other case is symmetric. Let $\beta=(\lambda_{j_0}+\lambda_b)/2$. For $\xi\in V_5$ we have $\tilde{\mathcal D}(\xi,\eps)\to\lambda_{j_0}(\xi)<\beta(\xi)$, so
\[
e'(\xi)=\sup\{e\le\eps_1:\ \tilde{\mathcal D}(\xi,\eps'')<\beta(\xi)\text{ for all }\eps''\in(0,e)\}
\]
is positive. This function is semialgebraic and hence continuous on an open dense set. So $e'\ge e_0>0$ on a ball $V_6\subseteq V_5$, and $\tilde{\mathcal D}<\beta$ on $V_6\times(0,e_0)$. Take $\xi\in V_6$. Since $(\xi,\lambda_b(\xi))\in\Lambda$, there are $(\xi_m,\eps_m)\to(\xi,0)$ with $\tilde{\mathcal D}(\xi_m,\eps_m)\to\lambda_b(\xi)$. For large $m$ these values are less than $\beta(\xi_m)$, and $\beta(\xi_m)\to\beta(\xi)$. So $\lambda_b(\xi)\le\beta(\xi)<\lambda_b(\xi)$, a contradiction. Hence $q=1$, and $\Lambda$ over $V_4$ is the graph of the continuous function $\tilde\ell$.

\emph{Uniform convergence.} Let $K'\subseteq V_4$ be compact. Suppose that $\tilde{\mathcal D}(\cdot,\eps)$ does not tend to $\tilde\ell$ uniformly on $K'$. Then there are $\eta>0$, $\eps_m\to0$ and $\xi_m\in K'$ with $|\tilde{\mathcal D}(\xi_m,\eps_m)-\tilde\ell(\xi_m)|\ge\eta$. We pass to a subsequence with $\xi_m\to\xi$ and $\tilde{\mathcal D}(\xi_m,\eps_m)\to v$. Then $(\xi,v)\in\Lambda$, so $v=\tilde\ell(\xi)$. But also $\tilde\ell(\xi_m)\to\tilde\ell(\xi)$, a contradiction.

\emph{The limit is finite.} The sets $\{\tilde\ell=1\}$, $\{\tilde\ell=-1\}$ and $\{|\tilde\ell|<1\}$ are semialgebraic and cover $V_4$. Suppose that $\tilde\ell=1$ on a ball, and let $K'$ be a compact ball inside it. By uniform convergence, for every $M$ there is $e_M$ with $\mathcal D\ge M$ on $K'\times(0,e_M)$. For $\xi$ and $\xi+he_i$ in $K'$ with $h>0$,
\begin{equation}\label{eq:ftc}
g(\xi+he_i,\eps)-g(\xi,\eps)=\int_0^h\mathcal D(\xi+se_i,\eps)\,ds\ \ge\ Mh .
\end{equation}
Letting $\eps\to0$ gives $g_0(\xi+he_i)-g_0(\xi)\ge Mh$ for every $M$, which is impossible. The case $\tilde\ell=-1$ is treated in the same way. So $|\tilde\ell|<1$ on some ball $V_8\subseteq V_4$. Put $\ell=\theta^{-1}\circ\tilde\ell$ there. On a compact ball $K''\subseteq V_8$ the values of $\tilde\ell$ lie in a compact subset of $(-1,1)$, and $\theta^{-1}$ is uniformly continuous on this subset. So $\mathcal D(\cdot,\eps)\to\ell$ uniformly on $K''$.

\emph{The limit is the partial derivative.} For $\xi$ and $\xi+he_i$ in $K''$, the identity in \eqref{eq:ftc} and uniform convergence give $g_0(\xi+he_i)-g_0(\xi)=\int_0^h\ell(\xi+se_i)\,ds$. Since $\ell$ is continuous, $\partial g_0/\partial\xi_i$ exists and equals $\ell$ in the interior of $K''$.

We treat $i=1,\dots,N$ in turn, each time inside the ball obtained for the previous index. Let $V'$ be the interior of the last compact ball, and let $\eps'=\eps_1$. A continuous function with continuous partial derivatives is $C^1$.
\end{proof}

\begin{corollary}\label{cor:derivatives}
Let $V\subseteq\RR^N$ be open and nonempty, let $W\colon V\times(0,\eps_0)\to\RR^\kappa$ be semialgebraic, and let $\varphi\colon V\to\RR^\kappa$ be continuous with $W(\xi,\eps)\to\varphi(\xi)$ for every $\xi$. Let $D\ge1$. Then there are an open ball $V^*\subseteq V$ and $\eps^*>0$ with the following properties. The map $W$ is $C^1$ on $V^*\times(0,\eps^*)$ and has continuous $\xi$-derivatives of all orders up to $D$ there. The map $\varphi$ is of class $C^D$ on $V^*$. For every multi-index $\alpha$ with $|\alpha|\le D$,
\[
\sup_{\xi\in V^*}\bigl|\partial_\xi^\alpha W(\xi,\eps)-\partial^\alpha\varphi(\xi)\bigr|\longrightarrow0\qquad(\eps\to0).
\]
\end{corollary}

\begin{proof}
We apply \cref{lem:derivatives} to the coordinates of $W$ one after another, each time restricting to the box found in the previous step. The first derivatives are semialgebraic and converge uniformly to the first derivatives of $\varphi$, which are continuous. We apply the lemma to them, and so on for the higher derivatives. There are finitely many multi-indices of order at most $D$ and finitely many coordinates, so finitely many applications suffice. For order zero, let $a$ and $r$ be the center and radius of the final ball $V^*$ and set $H_\eps=W(\cdot,\eps)-\varphi$. Integrating along the segment from $a$ to each $\xi\in V^*$ gives
\[
\sup_{V^*}|H_\eps|\le |H_\eps(a)|+r\sup_{V^*}\|D_\xi H_\eps\|\longrightarrow0
\]
by pointwise convergence at $a$ and uniform convergence of the first derivatives.
\end{proof}

\subsection{From real approximations to approximating circuits}

\begin{lemma}\label{lem:closure}
Fix finitely many circuit graphs. Let $f\in\RR[X]$, and suppose that for every $\eta>0$ one of the graphs computes, for suitable real values of its constants, a polynomial all of whose coefficients are within $\eta$ of the corresponding coefficients of $f$. Then one of the graphs, with suitable constants in $\Leps$, approximates $f$ in the sense of \cref{def:border}.
\end{lemma}

\begin{proof}
One of the graphs has this property for a sequence $\eta\to0$. We fix it and let $p$ be the number of its constant gates. For $a\in\RR^p$ let $\Psi_a=\sum_\alpha\psi_\alpha(a)X^\alpha$ be the polynomial that the graph computes with these constants. Each $\psi_\alpha$ is a polynomial in $a$ with integer coefficients. Let $\mathcal A$ be the finite set of exponents $\alpha$ for which $\psi_\alpha$ is not identically zero or the coefficient $f_\alpha$ of $f$ is nonzero. The set of $(\eta,a)\in(0,1)\times\RR^p$ with $\max_{\alpha\in\mathcal A}|\psi_\alpha(a)-f_\alpha|<\eta$ is semialgebraic. It projects onto $(0,1)$, because the condition for one $\eta$ implies it for all larger ones. By \ref{S2} it has a semialgebraic section $a(\eta)$. By \ref{S7} there are $M\ge1$ and Laurent series $A_i(s)=\sum_{j\ge j_0}a_{ij}s^j$, convergent for small $s\ne0$, with $a_i(s^M)=A_i(s)$ for small $s>0$. For each $\alpha\in\mathcal A$ the function $s\mapsto\psi_\alpha(a(s^M))$ is then given by the convergent Laurent series $\psi_\alpha(A(s))$. This function differs from $f_\alpha$ by less than $s^M$. A convergent Laurent series whose values tend to $f_\alpha$ as $s\to0^+$ has no terms of negative order and has constant term $f_\alpha$. So with the constants $A_i(\eps)\in\Leps$ the circuit computes $f+\eps g$ with the coefficients of $g$ in $\RR[[\eps]]$.
\end{proof}

\subsection{Newton iteration as a circuit}

For $D\ge1$ and variables $\chi=(\chi_1,\dots,\chi_N)$ let $\Rtrunc=\RR[\chi][\tau]/(\tau^{D+1})$. We represent an element by its $D+1$ coefficients in $\RR[\chi]$. A sum costs $D+1$ gates, a product with a real constant $D+1$ gates, a difference $2(D+1)$ gates, and a product of two elements at most $(D+1)(D+2)$ gates.

\begin{lemma}\label{lem:newton}
Let $E=(E_1,\dots,E_\kappa)$ be polynomials in $(\xi,w)\in\RR^N\times\RR^\kappa$ computed by a straight-line program with $\ell$ operations. Let $\xi_1\in\RR^N$, $w_1\in\RR^\kappa$ and a real $\kappa\times\kappa$ matrix $A$ be given. In $\Rtrunc^\kappa$ put
\[
\Omega^{(0)}=w_1,\qquad \Omega^{(j+1)}=\Omega^{(j)}-A\,E\bigl(\xi_1+\tau\chi,\ \Omega^{(j)}\bigr),
\]
and let $g_i\in\RR[\xi]$ be the sum of the $D+1$ coefficients of $\Omega^{(D)}_i$, with $\chi=\xi-\xi_1$ substituted.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The $g_i$ are computed by a circuit with at most $C\bigl((D+1)^3\ell+(D+1)^2\kappa^2+N\bigr)$ gates plus the constants of the program. The graph of this circuit depends only on the graph of the program and on $N$, $\kappa$ and $D$. Each $g_i$ has degree at most $D$. The coefficients of the $g_i$ are polynomial functions of the coefficients of $E$ and of $\xi_1$, $w_1$ and $A$.
\item Suppose that $E(\xi_1,w_1)=0$ and that $A$ is the inverse of $\partial_wE(\xi_1,w_1)$. Let $\omega$ be the analytic map near $\xi_1$ with $\omega(\xi_1)=w_1$ and $E(\xi,\omega(\xi))=0$. Then $g_i$ is the Taylor polynomial of order $D$ of $\omega_i$ at $\xi_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Each of the $D$ steps consists of an evaluation of the program in $\Rtrunc$, which costs $O(\ell(D+1)^2)$ gates, and of a multiplication by the constant matrix $A$ and a subtraction, which cost $O(\kappa^2(D+1))$ gates. Forming $\chi$ and the final sums costs $O(N+\kappa D)$ gates. The wiring does not depend on the values of the constants. For every choice of the constants, the coefficient of $\tau^j$ in each element of $\Rtrunc$ formed by the circuit is a homogeneous polynomial of degree $j$ in $\chi$. This holds for the inputs $\xi_1+\tau\chi$ and for constants, and sums and products preserve it. So the output has degree at most $D$. Evaluating a program in $\Rtrunc$ is the same as evaluating there the polynomials that it computes. So the output depends on the program only through the coefficients of $E$.

(b) Let $\Omega\in\RR[\chi][[\tau]]^\kappa$ be the Taylor series of $\tau\mapsto\omega(\xi_1+\tau\chi)$. Its coefficient of $\tau^j$ is the homogeneous part of degree $j$ of the Taylor series of $\omega$ at $\xi_1$. Moreover $E(\xi_1+\tau\chi,\Omega)=0$ as an identity of power series. We claim that $\Omega^{(j)}\equiv\Omega\pmod{\tau^{j+1}}$. This holds for $j=0$. If $\Omega^{(j)}=\Omega+\tau^{j+1}\Delta$, the Taylor expansion of the polynomial map $E$ in $w$ gives
\[
E(\xi_1+\tau\chi,\Omega^{(j)})=\partial_wE(\xi_1+\tau\chi,\Omega)\,\tau^{j+1}\Delta+O(\tau^{2j+2})\equiv A^{-1}\tau^{j+1}\Delta\pmod{\tau^{j+2}},
\]
since $\partial_wE(\xi_1+\tau\chi,\Omega)\equiv A^{-1}\pmod\tau$. So $\Omega^{(j+1)}\equiv\Omega\pmod{\tau^{j+2}}$. After $D$ steps, $\Omega^{(D)}\equiv\Omega\pmod{\tau^{D+1}}$.
\end{proof}

\subsection{The local theorem}

\begin{theorem}[local theorem]\label{thm:local}
Let $K\subseteq\RR^N$ be a closed ball of positive radius, let $\bar B\subseteq\RR^\kappa$ be the closed ball of radius $r_0>0$ about $w_0$, and let $\lambda\in\RR^\kappa$. Let $Q\in\RR[\xi,w]$ be nonnegative on $K\times\bar B$ and computed by a straight-line program with $\ell$ operations. Let $\varphi\colon K\to\RR^\kappa$ be continuous with $|\varphi(\xi)-w_0|\le r_0/2$ on $K$, and suppose that for every $\xi\in K$
\begin{equation}\label{eq:unique}
\varphi(\xi)\ \text{is the unique maximizer of }\langle\lambda,w\rangle\text{ on }\{w\in\bar B:\ Q(\xi,w)=0\}.
\end{equation}
Let $D\ge1$. Then there are an open ball $V^*\subseteq K$, a semialgebraic set $E^*\subseteq V^*$ of dimension less than $N$, and a circuit graph with $\kappa$ outputs and at most $C\bigl((D+1)^3\ell+(D+1)^2\kappa^2+N\bigr)$ gates, with the following properties. The circuit graph depends only on the graph of the program and on $N$, $\kappa$ and $D$. The map $\varphi$ is of class $C^D$ on $V^*$. For every $\xi_1\in V^*\setminus E^*$, the Taylor polynomial of order $D$ of $\varphi_i$ at $\xi_1$ is a coefficientwise limit of polynomials of degree at most $D$ computed at the $i$-th output with real constants.
\end{theorem}

For $\lambda=0$, condition \eqref{eq:unique} means that $\varphi(\xi)$ is the only zero of $Q(\xi,\cdot)$ in $\bar B$. This zero may be degenerate to any order, and its multiplicity is not bounded. We regularize the problem as follows.

For $c\in\RR^\kappa$ and $\eps>0$ put
\[
G_{c,\eps}(\xi,w)=Q(\xi,w)-\eps\langle\lambda,w\rangle+\eps^2|w-c|^2 .
\]

\begin{lemma}\label{lem:minimisers}
Fix $c$. There is $\eps_0>0$ such that for $\xi\in K$ and $0<\eps<\eps_0$ every minimizer $w^*$ of $G_{c,\eps}(\xi,\cdot)$ on $\bar B$ lies in the interior of $\bar B$ and satisfies
\begin{equation}\label{eq:critical}
\nabla_wQ(\xi,w^*)-\eps\lambda+2\eps^2(w^*-c)=0 .
\end{equation}
Moreover $|w^*-\varphi(\xi)|\to0$ as $\eps\to0$, uniformly over $\xi\in K$ and over all minimizers.
\end{lemma}

\begin{proof}
Let $C_0=\sup_{\xi\in K}|\varphi(\xi)-c|^2$. Since $Q(\xi,\varphi(\xi))=0$, a minimizer satisfies $G_{c,\eps}(\xi,w^*)\le-\eps\langle\lambda,\varphi(\xi)\rangle+\eps^2C_0$. As $Q\ge0$ and $|w^*-c|^2\ge0$, this gives
\begin{equation}\label{eq:twobounds}
\langle\lambda,w^*\rangle\ge\langle\lambda,\varphi(\xi)\rangle-\eps C_0,\qquad
Q(\xi,w^*)\le\eps\,\langle\lambda,w^*-\varphi(\xi)\rangle+\eps^2C_0\le\eps\,(2r_0|\lambda|+\eps C_0).
\end{equation}
Suppose that the convergence is not uniform. Then there are $\eta>0$, $\eps_j\to0$, $\xi_j\in K$ and minimizers $w_j$ with $|w_j-\varphi(\xi_j)|\ge\eta$. We pass to a subsequence with $\xi_j\to\xi^\circ$ and $w_j\to w^\circ$. By \eqref{eq:twobounds} and the continuity of $\varphi$, $Q(\xi^\circ,w^\circ)=0$ and $\langle\lambda,w^\circ\rangle\ge\langle\lambda,\varphi(\xi^\circ)\rangle$. By \eqref{eq:unique}, $w^\circ=\varphi(\xi^\circ)$, which contradicts $|w^\circ-\varphi(\xi^\circ)|\ge\eta$. Therefore, for small $\eps$, the minimizers are within $r_0/4$ of $\varphi(\xi)$ and hence lie in the interior of the ball. So the gradient of $G_{c,\eps}(\xi,\cdot)$ vanishes at them.
\end{proof}

For $c\in\RR^\kappa$ let $\mathrm{Bad}_c$ be the set of $(\xi,\eps)\in\RR^N\times(0,\infty)$ for which some $w\in\RR^\kappa$ satisfies \eqref{eq:critical} and $\det\bigl(\nabla_w^2Q(\xi,w)+2\eps^2I\bigr)=0$.

\begin{lemma}\label{lem:genericcentre}
There is $c$ with $\dim\mathrm{Bad}_c\le N$.
\end{lemma}

\begin{proof}
On the manifold $\RR^N\times(0,\infty)\times\RR^\kappa$ consider the Nash map
\[
\Phi(\xi,\eps,w)=\Bigl(\xi,\ \eps,\ w+\tfrac1{2\eps^2}\bigl(\nabla_wQ(\xi,w)-\eps\lambda\bigr)\Bigr)
\]
into itself. A triple satisfies \eqref{eq:critical} exactly when $\Phi(\xi,\eps,w)=(\xi,\eps,c)$. The differential of $\Phi$ is block triangular with determinant $(2\eps^2)^{-\kappa}\det(\nabla_w^2Q+2\eps^2I)$. So $(\xi,\eps)\in\mathrm{Bad}_c$ exactly when $(\xi,\eps,c)$ is a critical value of $\Phi$. By \ref{S6} the set of critical values has dimension at most $N+\kappa$, and its fiber over $c$ is $\mathrm{Bad}_c$. If every fiber had dimension $N+1$, then by \ref{S4}(c) the set of critical values would have dimension $N+1+\kappa$.
\end{proof}

\begin{proof}[Proof of \cref{thm:local}]
Fix $c$ as in \cref{lem:genericcentre} and $\eps_0$ as in \cref{lem:minimisers}. The set of $(\xi,\eps,w)$ with $\xi\in K$, $0<\eps<\eps_0$ and $w$ a minimizer of $G_{c,\eps}(\xi,\cdot)$ on $\bar B$ is semialgebraic by \ref{S1}. It projects onto $K\times(0,\eps_0)$. By \ref{S2} there is a semialgebraic map $W\colon K\times(0,\eps_0)\to\bar B$ such that $W(\xi,\eps)$ is a minimizer. By \cref{lem:minimisers}, equation \eqref{eq:critical} holds at $w=W(\xi,\eps)$, and $W(\cdot,\eps)\to\varphi$ uniformly on $K$.

We apply \cref{cor:derivatives} on the interior of $K$. It gives an open ball $V^*$ and $\eps^*\in(0,\eps_0)$ such that $W$ is $C^1$ on $V^*\times(0,\eps^*)$, $\varphi$ is $C^D$ on $V^*$, and the $\xi$-derivatives of $W(\cdot,\eps)$ up to order $D$ converge uniformly on $V^*$ to those of $\varphi$.

Let $E^*$ be the set of $\xi_1\in V^*$ whose fiber $\{\eps:(\xi_1,\eps)\in\mathrm{Bad}_c\}$ contains an interval $(0,e)$. If $E^*$ had dimension $N$, then $\mathrm{Bad}_c$ would have dimension $N+1$ by \ref{S4}(c). So $\dim E^*<N$. Let $\xi_1\in V^*\setminus E^*$. By \ref{S3} its fiber is a finite union of points and intervals, so all sufficiently small $\eps$ lie outside it. For such $\eps<\eps^*$ put $w_1=W(\xi_1,\eps)$ and
\[
E(\xi,w)=\nabla_wQ(\xi,w)-\eps\lambda+2\eps^2(w-c).
\]
Then $E(\xi_1,w_1)=0$, and $\partial_wE(\xi_1,w_1)=\nabla_w^2Q(\xi_1,w_1)+2\eps^2I$ is invertible because $(\xi_1,\eps)\notin\mathrm{Bad}_c$. By the analytic implicit function theorem there is an analytic map $\omega$ near $\xi_1$ with $\omega(\xi_1)=w_1$ and $E(\xi,\omega(\xi))=0$. Every continuous solution through $(\xi_1,w_1)$ agrees with $\omega$ near $\xi_1$, and the map $W(\cdot,\eps)$ is such a solution. So the Taylor polynomial of order $D$ of $\omega_i$ at $\xi_1$ is that of $W_i(\cdot,\eps)$. As $\eps\to0$, its coefficients converge to those of the Taylor polynomial of $\varphi_i$.

By \cref{thm:baurstrassen} the map $E$ has a straight-line program with $O(\ell+\kappa)$ operations. The construction of Baur and Strassen transforms the program gate by gate. So the graph of the new program depends only on that of the program for $Q$, and the numbers $\eps$, $c$ and $\lambda$ are among its constants. Moreover $\kappa\le2\ell$, because a program with $\ell$ operations involves at most $2\ell$ input coordinates and $Q$ involves every coordinate $w_j$. Otherwise $\varphi(\xi)+te_j$ would be a zero of $Q(\xi,\cdot)$ in $\bar B$ for small $|t|$. For a suitable sign of $t$, the value of $\langle\lambda,\cdot\rangle$ at this zero would be at least as large as at the maximizer, which contradicts \eqref{eq:unique}. \Cref{lem:newton}, applied with $A$ the inverse of $\partial_wE(\xi_1,w_1)$, gives a circuit of the stated size that computes the Taylor polynomials of the $\omega_i$. The graph of this circuit does not depend on $\eps$ or on $\xi_1$.
\end{proof}

\section{Existential certificates}\label{sec:certificates}

\subsection{Isolating a certificate}

Certificates need not be unique, and the set of certificates of a point may have positive dimension. The next lemma gives, over a small ball, a certificate that is isolated once some of its coordinates are fixed.

\begin{lemma}[isolating a certificate]\label{lem:isolate}
Let $U_1\subseteq\RR^n$ be an open ball, and let $F\subseteq U_1\times\RR^k$ be a semialgebraic set that projects onto $U_1$. Then there are a point $q_0=(x_0,z_0)\in F$, an open neighborhood $N$ of $q_0$, a set $I$ of coordinates of $\RR^k$, a ball $U_3\subseteq U_1$ about $x_0$ and an analytic map $\zeta\colon U_3\to\RR^k$ with the following property. For every $x\in U_3$, the point $(x,\zeta(x))$ is the only point $(x,z)$ of $F\cap N$ whose coordinates $z_I$ equal those of $z_0$.
\end{lemma}

\begin{proof}
For an open set $U'\subseteq U_1$ write $F_{U'}=F\cap(U'\times\RR^k)$. The dimensions of the sets $F_{U'}$, for open balls $U'\subseteq U_1$, are integers between $n$ and $n+k$. Choose a ball $U_2$ for which $\Delta=\dim F_{U_2}$ is smallest. Then $\dim F_{U'}=\Delta$ for every ball $U'\subseteq U_2$.

By \ref{S5}, $F_{U_2}$ is a finite disjoint union of Nash manifolds $C_1,\dots,C_s$. Let $\mathrm{Reg}$ be the union, over the $C_i$ of dimension $\Delta$, of the sets $C_i\setminus\bigcup_{j\ne i}\overline{C_j}$. A point of such a set has a neighborhood that meets no $C_j$ with $j\ne i$. Hence $\mathrm{Reg}$ is open in $F_{U_2}$ and is a Nash manifold of dimension $\Delta$. The remainder $F_{U_2}\setminus\mathrm{Reg}$ lies in the union of the $C_j$ of dimension less than $\Delta$ and of the sets $C_i\cap\overline{C_j}\subseteq\overline{C_j}\setminus C_j$ with $j\ne i$. By \ref{S4}(a) and \ref{S4}(b), its dimension is less than $\Delta$.

The projection of $\mathrm{Reg}$ to $\RR^n$ meets every ball $U'\subseteq U_2$. Otherwise $F_{U'}\subseteq F_{U_2}\setminus\mathrm{Reg}$ would have dimension less than $\Delta$. So the projection is dense in $U_2$, and by \ref{S4}(a) it has dimension $n$. By \ref{S6} the critical values of the projection $\mathrm{Reg}\to\RR^n$ form a set of dimension less than $n$. So the image contains a regular value $x_0$. Take any $q_0=(x_0,z_0)\in\mathrm{Reg}$, and take a neighborhood $N\subseteq U_2\times\RR^k$ of $q_0$ such that $F\cap N=\mathrm{Reg}\cap N$ and the projection is a submersion on this set. Then $F\cap N$ is a manifold of dimension $n+\delta$ with $\delta=\Delta-n\ge0$.

The projection maps the tangent space of $F\cap N$ at $q_0$ onto $\RR^n$. The intersection $V_0$ of this tangent space with $\{0\}\times\RR^k$ has dimension $\delta$. Choose a set $I$ of $\delta$ coordinates of $\RR^k$ such that $z\mapsto z_I$ is injective on $V_0$. Such a set exists because a matrix of rank $\delta$ has a nonzero $\delta\times\delta$ minor. The map $(x,z)\mapsto(x,z_I)$ from $F\cap N$ to $\RR^{n+\delta}$ then has bijective differential at $q_0$. By the inverse function theorem, after shrinking $N$, this map is a diffeomorphism onto an open set. This open set contains $U_3\times\{(z_0)_I\}$ for a small ball $U_3$ about $x_0$. Let $(x,\zeta(x))$ be the preimage of $(x,(z_0)_I)$.
\end{proof}

In the situation of the lemma, we fix the coordinates in $I$. That is, we write $z=(a,u)$, where $a=(z_0)_I$ is a vector of constants and $u\in\RR^{k'}$, with $k'=k-|I|$, consists of the remaining coordinates. We also write $\zeta(x)=(a,\upsilon(x))$.

\subsection{The graph theorem}

\begin{theorem}[graph theorem]\label{thm:graph}
Let $f\in\RR[X_1,\dots,X_n]$ have degree at most $d$ with $d\ge1$, and let $U\subseteq\RR^n$ be open and nonempty. Suppose that a tree of depth $t$ on inputs $(x,y,z)\in\RR^n\times\RR\times\RR^k$ satisfies, for all $x\in U$ and all $y\in\RR$,
\[
\text{the tree accepts }(x,y,z)\text{ for some }z\in\RR^k\quad\Longleftrightarrow\quad y=f(x).
\]
Then the border complexity of $f$ is at most $C\bigl((d+1)^3\,t+(d+1)^2(\bar k+2)^2+n\bigr)$, where $\bar k=\min(k,2t)$ and $C$ is an absolute constant.
\end{theorem}

The tree may use any real constants, so the theorem is nonuniform. Boolean certificates are the special case in which the tree tests $z_i(z_i-1)=0$. B\"urgisser's theorem on the decision complexity of graphs \cite[Corollary~1.5]{Bur04} is the case $k=0$, with a sharper bound.

\begin{proof}
\emph{Fixing a cell.} Restrict $U$ to an open ball contained in it. Apply \cref{lem:cells} with the accepting leaves marked. For $x\in U$ the point $(x,f(x))$ has a certificate. So $U$ is the union, over the finitely many cells $B$, of the semialgebraic sets $\{x\in U:(x,f(x),z)\in B\text{ for some }z\}$. By \ref{S4}(a) one of these sets has nonempty interior. Fix a cell $B=Z\cap O$ for which this holds, with polynomials $p_1,\dots,p_r$ and $q_1,\dots,q_m$. Certificate coordinates that do not occur in these polynomials do not affect membership in $B$. We set them to $0$, and we let $k$ denote the number of the remaining coordinates, which is at most $2t$. Let $U_1$ be an open ball in the set that corresponds to this cell, and let
\[
F=\{(x,z)\in U_1\times\RR^k:\ (x,f(x),z)\in B\}.
\]

\emph{Isolating the certificate.} Apply \cref{lem:isolate} to $F$, and fix coordinates as described after that lemma. Put $w=(y,u)\in\RR^\kappa$ with $\kappa=1+k'$, and
\[
Q(x,w)=\sum_{i=1}^rp_i\bigl(x,y,(a,u)\bigr)^2,\qquad\varphi(x)=\bigl(f(x),\upsilon(x)\bigr),\qquad w_0=\varphi(x_0).
\]
By \cref{lem:cells}, $Q$ has a straight-line program with at most $12t$ operations. The sets $O$ and $N$ are open and contain $(x_0,f(x_0),z_0)$ and $q_0$, respectively, and $\varphi$ is continuous. So there are $r_0>0$ and a closed ball $K\subseteq U_3$ about $x_0$ with the following properties: $|\varphi(x)-w_0|\le r_0/2$ on $K$, and for $x\in K$ and $|w-w_0|\le r_0$ the point $(x,y,(a,u))$ lies in $O$ and the point $(x,(a,u))$ lies in $N$.

\emph{The zero is isolated.} We claim that for $x\in K$ and $|w-w_0|\le r_0$
\[
Q(x,w)=0\quad\Longleftrightarrow\quad w=\varphi(x).
\]
If $w=\varphi(x)$, then $(x,f(x),\zeta(x))\in B\subseteq Z$, so $Q(x,w)=0$. Conversely, let $Q(x,w)=0$. Every $p_i$ vanishes at $(x,y,(a,u))$, so this point lies in $Z\cap O=B$ and is accepted. Since $x\in U$, the hypothesis gives $y=f(x)$. Then $(x,(a,u))$ is a point of $F\cap N$ whose fixed coordinates are $a$. So $(a,u)=\zeta(x)$, and $u=\upsilon(x)$.

\emph{Conclusion.} The hypotheses of \cref{thm:local} hold with $\xi=x$ as the parameter, in dimension $n$, with $\lambda=0$ and $D=d$. The theorem gives a ball $V^*$, a point $x_1\in V^*\setminus E^*$ and a circuit graph of the stated size. For suitable real constants, the first output of this graph computes polynomials of degree at most $d$ that converge coefficientwise to the Taylor polynomial of order $d$ of $f$ at $x_1$. Since $\deg f\le d$, that Taylor polynomial is $f$. By \cref{lem:closure}, the graph with suitable constants approximates $f$.
\end{proof}

\begin{remark}[several outputs]\label{rem:several}
The same proof applies to a polynomial map $f=(f_1,\dots,f_\mu)\colon\RR^n\to\RR^\mu$ and the language $y=f(x)$ with $y\in\RR^\mu$. The block $y$ becomes part of $w$, and the conclusion of \cref{thm:local} holds for every coordinate of $\varphi$. The bound for each $f_i$ is $C\bigl((d+1)^3t+(d+1)^2(\bar k+\mu+1)^2+n\bigr)$.
\end{remark}

\subsection{Thresholds}

\begin{theorem}[threshold theorem]\label{thm:threshold}
Let $f$, $d$, $U$ and the tree be as in \cref{thm:graph}, but suppose that for all $x\in U$ and $y\in\RR$
\[
\text{the tree accepts }(x,y,z)\text{ for some }z\quad\Longleftrightarrow\quad y\le f(x).
\]
Then the border complexity of $f$ is at most the bound in \cref{thm:graph}. The same holds with $y\ge f(x)$ in place of $y\le f(x)$.
\end{theorem}

\begin{proof}
The boundary points $(x,f(x))$ are accepted. Define the cell $B$, the set $F$, the fixed coordinates, $Q$, $\varphi$, $K$ and $r_0$ exactly as in the proof of \cref{thm:graph}. Let $x\in K$ and $|w-w_0|\le r_0$. If $Q(x,w)=0$, the point $(x,y,(a,u))$ lies in $B$ and is accepted, so $y\le f(x)$. If moreover $y=f(x)$, then $(x,(a,u))\in F\cap N$ and $u=\upsilon(x)$. Since $Q(x,\varphi(x))=0$, the point $\varphi(x)$ is the unique maximizer of the coordinate $y$ on the zero set of $Q(x,\cdot)$ in the ball. So \cref{thm:local} applies with $\lambda$ the unit vector of the coordinate $y$, and the proof is completed as before. For $y\ge f(x)$, replace $(y,f)$ by $(-y,-f)$.
\end{proof}

\subsection{Value functions}

The next proposition is the form of the local theorem used for universal quantifiers. It concerns the optimal value of a polynomial program and does not require the value to be a polynomial.

\begin{proposition}[value functions]\label{prop:value}
Let $Q\in\RR[\xi,s,\nu]$, with $\xi\in\RR^N$, $s\in\RR$ and $\nu\in\RR^\kappa$, be nonnegative and computed by a straight-line program with $\ell$ operations. Let $A\subseteq\RR^N$ be a nonempty open semialgebraic set, and suppose that for every $\xi\in A$ the coordinate $s$ attains a maximum $v(\xi)$ on the set $\{(s,\nu):Q(\xi,s,\nu)=0\}$. Let $D\ge1$. Then there are a dense semialgebraic set $A^\circ\subseteq A$ and finitely many circuit graphs, each with at most $C\bigl((D+1)^3\ell+(D+1)^2(\kappa+1)^2+N\bigr)$ gates, with the following property. For every $\xi_1\in A^\circ$, the function $v$ is of class $C^D$ near $\xi_1$, and its Taylor polynomial of order $D$ at $\xi_1$ is a coefficientwise limit of polynomials of degree at most $D$ computed by one of these graphs with real constants.
\end{proposition}

\begin{proof}
The function $v$ is semialgebraic by \ref{S1}, so by \ref{S5} it is continuous on an open dense subset $A_1$ of $A$. Let $U_1$ be any open ball in $A_1$, and put
\[
F=\{(\xi,\nu)\in U_1\times\RR^\kappa:\ Q(\xi,v(\xi),\nu)=0\},
\]
which projects onto $U_1$ because the maximum is attained. Apply \cref{lem:isolate} to $F$, and fix coordinates as described after that lemma, writing $\nu=(a,u)$. Put $w=(s,u)$, $\tilde Q(\xi,w)=Q(\xi,s,(a,u))$, $\varphi(\xi)=(v(\xi),\upsilon(\xi))$ and $w_0=\varphi(\xi_0)$. The map $\varphi$ is continuous near $\xi_0$. Choose $r_0>0$ and a closed ball $K\subseteq U_3$ about $\xi_0$ such that $|\varphi-w_0|\le r_0/2$ on $K$ and $(\xi,(a,u))\in N$ whenever $\xi\in K$ and $|w-w_0|\le r_0$.

Let $\xi\in K$ and $|w-w_0|\le r_0$ with $\tilde Q(\xi,w)=0$. Then $s\le v(\xi)$ by the definition of $v$. If $s=v(\xi)$, then $(\xi,(a,u))\in F\cap N$ with fixed coordinates $a$, so $u=\upsilon(\xi)$. Hence $\varphi(\xi)$ is the unique maximizer of the coordinate $s$ on the zero set of $\tilde Q(\xi,\cdot)$ in the ball. So \cref{thm:local} applies with $\lambda$ the unit vector of $s$. It gives a ball $V^*\subseteq U_1$ and a set $E^*$ of smaller dimension with the following property. At every $\xi_1\in V^*\setminus E^*$ the function $v$ is $C^D$, and its Taylor polynomial is a limit of polynomials computed by a circuit graph that depends only on the program, on $N$ and $D$, and on the set of fixed coordinates. There are finitely many such graphs.

Since the ball $U_1$ in the dense open set $A_1$ was arbitrary, the points $\xi_1$ obtained in this way are dense in $A$. For each of the finitely many graphs, consider the set of $\xi_1\in A$ near which $v$ is $C^D$ and at which its Taylor polynomial is such a limit. This set is defined by a first-order formula, so it is semialgebraic by \ref{S1}. Let $A^\circ$ be the union of these sets.
\end{proof}

The hypothesis on $A$ is necessary for the density conclusion. Take $Q=s^2$ and $A=\bigcup_{j\ge1}(2j,2j+1)\subseteq\RR$. Here $v=0$ everywhere, but a semialgebraic subset of $A$ has finitely many connected components and so meets only finitely many of these intervals.

\subsection{The permanent}

\begin{lemma}\label{lem:ryser}
The languages $\{Y=\per_m(X)\}$, $\{Y\le\per_m(X)\}$ and $\{Y\ge\per_m(X)\}$ are in $\PARR$, and $\{Y=\per_m(X)\}$ is in $\PARC$.
\end{lemma}

\begin{proof}
By Ryser's formula \cite{Rys63},
\[
\per_m(X)=\sum_{S\subseteq[m]}(-1)^{m-|S|}\prod_{i=1}^m\sum_{j\in S}X_{ij}.
\]
We use one processor for each of the $2^m$ subsets $S$ and combine the results by a binary tree of additions of depth $m$. This gives circuits with $2^m\mathrm{poly}(m)$ gates and depth $O(m)$, followed by one comparison with $Y$. Give each subset the same polynomial number of gate positions, padding unused positions with zeros, and order the addition gates by level. The gate count and index width are then computable in polynomial time from the input length, as is the description of a gate from its index. For lengths other than $m^2+1$ with $m\ge1$, use a single rejecting gate.
\end{proof}

\begin{corollary}\label{cor:np}
Let trees of depth $t_m$ with $k_m$ certificate coordinates decide $\{Y=\per_m(X)\}$, $\{Y\le\per_m(X)\}$ or $\{Y\ge\per_m(X)\}$ in the existential sense of \cref{thm:graph,thm:threshold}. Then $t_m\ge2^{\Omega((\log m)^{4/3})}$. In particular none of these languages is in $\NPR$, and $\NPR\subsetneq\PARR$.
\end{corollary}

\begin{proof}
By \cref{thm:graph,thm:threshold} with $n=m^2$, $d=m$ and $\bar k\le2t_m$, the border complexity of $\per_m$ is $O(m^3t_m+m^2t_m^2)$. By \cref{thm:lowerbound} it exceeds $2^{c(\log m)^{4/3}}$ for large $m$. A machine witnessing membership in $\NPR$ unrolls into trees of polynomial depth. The languages are in $\PARR$ by \cref{lem:ryser}, and $\NPR\subseteq\PARR$.
\end{proof}

\section{Universal certificates and the complex field}\label{sec:universal}

If a machine places the graph of a polynomial $f$ in $\coNPR$, then every point off the graph has a rejected certificate, and no point on the graph has one. The rejected certificates of the points slightly above the graph lie in finitely many cells, and no point of the graph has a certificate in any of these cells. We measure how far such a certificate lies from the boundary of its cell and from infinity. The largest such margin is the optimal value of a polynomial program, so \cref{prop:value} applies to it. The margin tends to $0$ at the graph, and its level sets are hypersurfaces that converge to the graph together with their derivatives. The Taylor polynomials of a level set are obtained from those of the margin by a Newton iteration with one unknown. This proves \cref{thm:onesided}. Passing to real and imaginary parts gives the same conclusion over $\CC$ (\cref{thm:complex}), and with \cref{thm:lowerbound} we obtain the separations of \cref{cor:conp}.

\subsection{One-sided certificates}\label{sec:universal-onesided}

Let a tree on inputs $(x,y,z)\in\RR^n\times\RR\times\RR^k$ be given, and designate some of its leaves as \emph{marked}. A triple $(x,y,z)$ is \emph{marked} if it reaches a marked leaf. By the convention of \cref{sec:trees} every rejection happens at a leaf. In particular, when the rejecting leaves are marked, a triple that is rejected through a division by zero is marked.

\begin{theorem}[one-sided certificates]\label{thm:onesided}
Let $f\in\RR[X_1,\dots,X_n]$ have degree at most $d$ with $d\ge1$, let $U\subseteq\RR^n$ be open and nonempty, and let a tree of depth $t$ on inputs $(x,y,z)\in\RR^n\times\RR\times\RR^k$, with some of its leaves marked, be given. Suppose that for every $x\in U$
\begin{enumerate}[label=\textup{(\roman*)}]
\item no triple $(x,f(x),z)$ is marked, and
\item there is $\rho>0$, depending on $x$, such that for every $y$ with $f(x)<y<f(x)+\rho$ some triple $(x,y,z)$ is marked.
\end{enumerate}
Then the border complexity of $f$ is at most $C(d+1)^6\bigl((t+1)^2+n\bigr)$, where $C$ is an absolute constant.
\end{theorem}

With the rejecting leaves marked, the theorem applies to a tree that, for $x\in U$, accepts $(x,y,z)$ for every $z$ exactly when $y=f(x)$, and to a tree that accepts $(x,y,z)$ for every $z$ exactly when $y\le f(x)$. In both cases every certificate of a point $(x,f(x))$ is accepted, and every point $(x,y)$ with $y>f(x)$ has a rejected certificate. With the accepting leaves marked, the theorem applies to a tree that accepts $(x,y,z)$ for some $z$ exactly when $y>f(x)$. The cases with $y\ge f(x)$ in place of $y\le f(x)$ and with $y<f(x)$ in place of $y>f(x)$ follow by replacing $(y,f)$ with $(-y,-f)$.

\subsection{One cell covers a one-sided neighborhood}\label{sec:universal-cell}

In this subsection and the next three we fix $f$, $d$ and a tree of depth $t$ with marked leaves as in \cref{thm:onesided}. We may restrict $U$ to an open ball contained in it.

By \cref{lem:cells}, which holds for any set of marked leaves, the set of marked triples is a finite union of cells
\[
B=Z\cap O,\qquad Z=\{p_1=\dots=p_r=0\},\qquad O=\{q_1>0,\dots,q_m>0\},
\]
where $r,m\le2t$ and, for each cell, all the $p_i$ and $q_j$ are computed by one straight-line program with at most $8t$ operations from the input coordinates and the constants on one path. For a cell $B$ let $\Pi_B\subseteq\RR^n\times\RR$ be its projection to $(x,y)$-space. It is semialgebraic by \ref{S1}.

Let $x\in U$. By \ref{S3} each set $\{y:(x,y)\in\Pi_B\}$ is a finite union of points and intervals, so it either contains an interval $(f(x),f(x)+e)$ with $e>0$ or is disjoint from such an interval. By \textup{(ii)} the union of these finitely many sets contains $(f(x),f(x)+\rho)$. Hence at least one of them contains an initial interval $(f(x),f(x)+e)$ with $e>0$. For each cell $B$ the set of $x\in U$ for which this happens is semialgebraic by \ref{S1}, and these finitely many sets cover $U$. By \ref{S4}(a) one of them has nonempty interior. We fix the corresponding cell $B$. Certificate coordinates that do not occur in the polynomials of $B$ do not affect membership in $B$. We fix them to $0$ and let $k$ denote the number of the others, which is at most $2t$ by \cref{lem:cells}. This does not change $\Pi_B$.

For $x$ in the interior of the chosen set let $e(x)$ be the supremum of the numbers $e\in(0,1]$ with $\{x\}\times(f(x),f(x)+e)\subseteq\Pi_B$. Then $\{x\}\times(f(x),f(x)+e(x))\subseteq\Pi_B$, and $e$ is a positive semialgebraic function. By \ref{S5} it is continuous on an open dense set, so it is bounded below by some $e_0>0$ on an open ball $U_1$. Put
\[
A=\{(x,y):\ x\in U_1,\ f(x)<y<f(x)+e_0\}.
\]
This is a nonempty open semialgebraic subset of $\RR^{n+1}$ with $A\subseteq\Pi_B$. Since $B$ consists of marked triples, it follows from \textup{(i)} that no point $(x,f(x))$ with $x\in U$ lies in $\Pi_B$.

\subsection{The margin of a certificate}\label{sec:universal-margin}

A certificate in $B$ may tend to infinity, and the strict inequalities $q_j>0$ that it satisfies may approach equality, as $y$ decreases to $f(x)$. The margin measures both effects.

Substitute $z=\tilde u/u_0$, with new variables $u_0\in\RR$ and $\tilde u\in\RR^k$, in the program of $B$, and keep numerators as in \cref{sec:cells}. More precisely, we represent each value $V$ of the program by a pair $(P,R)$ of polynomials in $(x,y,u_0,\tilde u)$ such that $R=u_0^a$ for some integer $a\ge0$ and $V(x,y,\tilde u/u_0)=P/R$ whenever $u_0\ne0$. The input coordinates $x_i$ and $y$ and the constants $c$ are represented by $(x_i,1)$, $(y,1)$ and $(c,1)$, a certificate coordinate $z_i$ by $(\tilde u_i,u_0)$, and
\[
(P_1,R_1)\pm(P_2,R_2)=(P_1R_2\pm P_2R_1,\ R_1R_2),\qquad(P_1,R_1)\cdot(P_2,R_2)=(P_1P_2,\ R_1R_2).
\]
Each operation of the program is replaced by at most four operations on such pairs. We obtain polynomials $p_i^\sharp$ and $q_j^\sharp$ in $(x,y,u_0,\tilde u)$, computed together by one straight-line program with at most $32t$ operations, and integers $a_i,b_j\ge0$ such that
\[
p_i\bigl(x,y,\tilde u/u_0\bigr)=\frac{p_i^\sharp(x,y,u_0,\tilde u)}{u_0^{a_i}},\qquad q_j\bigl(x,y,\tilde u/u_0\bigr)=\frac{q_j^\sharp(x,y,u_0,\tilde u)}{u_0^{b_j}}\qquad\text{whenever }u_0\ne0 .
\]
The exponents $a_i$ and $b_j$ may be exponentially large in $t$. They are never written out, because the program computes the powers of $u_0$ as polynomials and forms sums as $P_1R_2\pm P_2R_1$.

Consider the system
\begin{equation}\label{eq:margin}
u_0^2+|\tilde u|^2=1,\qquad p_i^\sharp=0,\qquad u_0-s=\sigma_0^2,\qquad q_j^\sharp-s=\sigma_j^2\qquad(1\le i\le r,\ 1\le j\le m)
\end{equation}
in the unknowns $s\in\RR$ and $\nu=(u_0,\tilde u,\sigma_0,\dots,\sigma_m)\in\RR^\kappa$, where $\kappa=k+m+2\le4t+2$, with parameters $\xi=(x,y)\in\RR^{n+1}$. Let
\[
Q=\bigl(u_0^2+|\tilde u|^2-1\bigr)^2+\sum_{i=1}^r\bigl(p_i^\sharp\bigr)^2+\bigl(u_0-s-\sigma_0^2\bigr)^2+\sum_{j=1}^m\bigl(q_j^\sharp-s-\sigma_j^2\bigr)^2\ \in\RR[\xi,s,\nu]
\]
be the sum of the squares of its equations. Then $Q\ge0$, the zero set of $Q(\xi,\cdot)$ is the set of solutions of \eqref{eq:margin} at $\xi$, and $Q$ has a straight-line program with $\ell\le50t+8$ operations: at most $32t$ for the $p_i^\sharp$ and $q_j^\sharp$, and at most $2k+2r+5m+8\le18t+8$ for the equations, their squares and their sum.

\begin{lemma}[margin]\label{lem:margin}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A point $(x,y)\in\RR^{n+1}$ lies in $\Pi_B$ exactly when \eqref{eq:margin} has a solution with $s>0$.
\item For $(x,y)\in A$ the coordinate $s$ attains a maximum $v(x,y)$ on the set of solutions of \eqref{eq:margin}, and $0<v(x,y)\le1$.
\item For every $x\in U_1$, $v(x,y)\to0$ as $y$ decreases to $f(x)$.
\end{enumerate}
\end{lemma}

We call the function $v\colon A\to(0,1]$ the \emph{margin}.

\begin{proof}
(a) Let $(s,\nu)$ be a solution with $s>0$. Then $u_0=s+\sigma_0^2\ge s>0$, $q_j^\sharp=s+\sigma_j^2\ge s>0$ and $p_i^\sharp=0$. So $z=\tilde u/u_0$ satisfies $p_i(x,y,z)=0$ and $q_j(x,y,z)>0$ for all $i$ and $j$, that is, $(x,y,z)\in B$. Conversely, let $(x,y,z)\in B$ and put $(u_0,\tilde u)=(1,z)/\sqrt{1+|z|^2}$. Then $u_0>0$ and $\tilde u/u_0=z$, so $p_i^\sharp=u_0^{a_i}p_i(x,y,z)=0$ and $q_j^\sharp=u_0^{b_j}q_j(x,y,z)>0$. With $s=\min(u_0,q_1^\sharp,\dots,q_m^\sharp)>0$, $\sigma_0=(u_0-s)^{1/2}$ and $\sigma_j=(q_j^\sharp-s)^{1/2}$ this is a solution of \eqref{eq:margin}.

(b) Let $(x,y)\in A$. The solutions of \eqref{eq:margin} with $s\ge0$ form a closed set. It is bounded: $(u_0,\tilde u)$ lies on the unit sphere, $0\le s\le s+\sigma_0^2=u_0\le1$, so that $\sigma_0^2\le1$, and $\sigma_j^2\le q_j^\sharp(x,y,u_0,\tilde u)$, which is bounded on the unit sphere. So this set is compact. Since $A\subseteq\Pi_B$, by (a) it contains a solution with $s>0$. Hence $s$ attains on it a maximum $v(x,y)>0$, which is also the maximum of $s$ on all solutions, and $v(x,y)\le u_0\le1$.

(c) Let $x\in U_1$. The function $y\mapsto v(x,y)$ on $(f(x),f(x)+e_0)$ is semialgebraic by \ref{S1} and bounded, so by \ref{S3} it has a limit $\gamma\in[0,1]$ as $y$ decreases to $f(x)$. Take $y_l$ decreasing to $f(x)$ and solutions $(v(x,y_l),\nu_l)$ of \eqref{eq:margin} at $(x,y_l)$. As in (b) they lie in a compact set, since each $q_j^\sharp(x,\cdot,\cdot)$ is bounded on the compact set $[f(x),f(x)+e_0]\times\{u_0^2+|\tilde u|^2=1\}$. A limit point is a solution of \eqref{eq:margin} at $(x,f(x))$ with $s=\gamma$. If $\gamma>0$, then $(x,f(x))\in\Pi_B$ by (a), which contradicts \textup{(i)}. So $\gamma=0$.
\end{proof}

\subsection{Level sets of the margin}\label{sec:universal-levels}

Let $x\in U_1$. By \cref{lem:margin} the function $y\mapsto v(x,y)$ on $(f(x),f(x)+e_0)$ is positive and semialgebraic, and it tends to $0$ as $y$ decreases to $f(x)$. By the monotonicity theorem \ref{S3}, applied to $h\mapsto v(x,f(x)+h)$, it is continuous and either constant or strictly monotone on some interval $(f(x),f(x)+e)$ with $e>0$. A positive constant does not tend to $0$, and neither does a positive strictly decreasing function. So $v(x,\cdot)$ is continuous and strictly increasing on such an interval. Let $e_1(x)$ be the supremum of the numbers $e\le e_0$ for which this holds. Then it holds on $(f(x),f(x)+e_1(x))$, and $e_1$ is a positive semialgebraic function on $U_1$ by \ref{S1}. By \ref{S5} there are an open ball $U_2\subseteq U_1$ and $e_2>0$ with $e_1\ge e_2$ on $U_2$. The supremum of $v(x,\cdot)$ on $(f(x),f(x)+e_2)$ is again a positive semialgebraic function of $x\in U_2$, so by \ref{S5} it is at least some $\delta_0>0$ on an open ball $U_3\subseteq U_2$.

For $x\in U_3$ and $0<\delta<\delta_0$ let $f_\delta(x)$ be the unique $y\in(f(x),f(x)+e_2)$ with $v(x,y)=\delta$. It exists by the intermediate value theorem, since $v(x,\cdot)$ is continuous and strictly increasing on this interval, with infimum $0$ and supremum at least $\delta_0$. The map $(x,\delta)\mapsto f_\delta(x)$ is semialgebraic by \ref{S1}. Since $\delta\mapsto f_\delta(x)$ is the inverse of a continuous strictly increasing function, $f_\delta(x)$ decreases to $f(x)$ as $\delta$ decreases to $0$. Thus the level sets of the margin converge pointwise to the graph of $f$.

\Cref{lem:derivatives} and \cref{cor:derivatives} require only pointwise convergence. Apply \cref{cor:derivatives} with $V=U_3$, $W(x,\delta)=f_\delta(x)$, $\varphi=f$ and $D=d$, with $x$ in the role of $\xi$ and $\delta$ in the role of $\eps$. It gives an open ball $V^*\subseteq U_3$ and $\delta_1\in(0,\delta_0)$ such that $(x,\delta)\mapsto f_\delta(x)$ is of class $C^1$ on $V^*\times(0,\delta_1)$ and has continuous $x$-derivatives of all orders up to $d$ there, and
\begin{equation}\label{eq:levelconv}
\sup_{x\in V^*}\bigl|\partial^\alpha f_\delta(x)-\partial^\alpha f(x)\bigr|\longrightarrow0\qquad(\delta\to0,\ |\alpha|\le d).
\end{equation}

\subsection{From the margin to the polynomial}\label{sec:universal-assembly}

\begin{proof}[Proof of \cref{thm:onesided}]
\emph{The margin as a value function.} Apply \cref{prop:value} to $Q$ on the open set $A$, with $\xi=(x,y)$, $N=n+1$, $\kappa=k+m+2$ and $D=d$. Its hypotheses hold: $Q$ is nonnegative and has a straight-line program with $\ell\le50t+8$ operations, and by \cref{lem:margin}(b), for every $\xi\in A$ the coordinate $s$ attains the maximum $v(\xi)$ on the set $\{(s,\nu):Q(\xi,s,\nu)=0\}$. The proposition gives a dense semialgebraic set $A^\circ\subseteq A$ and finitely many circuit graphs, each with at most
\[
L_A=C\bigl((d+1)^3(50t+8)+(d+1)^2(4t+3)^2+n+1\bigr)
\]
gates, such that for every $\xi_1\in A^\circ$ the margin $v$ is of class $C^d$ near $\xi_1$ and its Taylor polynomial of order $d$ at $\xi_1$ is a coefficientwise limit of polynomials of degree at most $d$ computed by one of these graphs with real constants.

\emph{Nondegenerate points.} Let $A'=\{(x,y):\ x\in V^*,\ f(x)<y<f(x)+e_2\}$, an open subset of $A$, and let $G$ be the set of $\xi\in A'\cap A^\circ$ with $\partial v/\partial y(\xi)\ne0$. It is semialgebraic by \ref{S1}. The set $A'\setminus A^\circ$ has empty interior, because $A^\circ$ is dense in $A$. The set of $\xi\in A'\cap A^\circ$ with $\partial v/\partial y(\xi)=0$ also has empty interior: on a ball inside it $v$ would be of class $C^1$ with $\partial v/\partial y=0$, hence constant on the segments in the ball parallel to the $y$-axis, whereas $v(x,\cdot)$ is strictly increasing on $(f(x),f(x)+e_2)$ for $x\in V^*$. By \ref{S4}(a), $\dim(A'\setminus G)\le n$.

\emph{Finitely many exceptional levels.} For $0<\delta<\delta_1$ put $H_\delta=\{(x,f_\delta(x)):\ x\in V^*\}$. Since $v(x,\cdot)$ is strictly increasing on $(f(x),f(x)+e_2)$ for $x\in V^*$, the set $H_\delta$ consists of the points of $A'$ at which $v=\delta$. So the $H_\delta$ are pairwise disjoint level sets of $v$. Let $\Delta$ be the set of $\delta\in(0,\delta_1)$ for which $H_\delta\setminus G$ has dimension $n$. It is semialgebraic by \ref{S1}, because dimension is definable in semialgebraic families. The map $\Phi(x,\delta)=(x,f_\delta(x))$ is continuous and injective on $V^*\times(0,\delta_1)$, with inverse $(x,y)\mapsto(x,v(x,y))$ on its image. Pull $A'\setminus G$ back along $\Phi$. The fiber of $\Phi^{-1}(A'\setminus G)$ over $\delta$ is $\{x\in V^*:(x,f_\delta(x))\notin G\}$, which is the image of $H_\delta\setminus G$ under the projection $(x,y)\mapsto x$, and this projection is injective on $H_\delta$. By \ref{S8} the fiber has the same dimension as $H_\delta\setminus G$. If $\Delta$ were infinite, it would contain an interval by \ref{S3}, and $\Phi^{-1}(A'\setminus G)$ would have dimension $n+1$ by \ref{S4}(c). But $\Phi$ maps this set bijectively onto a subset of $A'\setminus G$, so by \ref{S8} its dimension is at most $\dim(A'\setminus G)\le n$. Hence $\Delta$ is finite. For $\delta\in(0,\delta_1)\setminus\Delta$ the set $\{x\in V^*:(x,f_\delta(x))\notin G\}$ has dimension less than $n$, hence empty interior by \ref{S4}(a), and so the points $x\in V^*$ with $(x,f_\delta(x))\in G$ are dense in $V^*$.

\emph{A level set near the graph.} Fix $\eta>0$. Since $\Delta$ is finite, \eqref{eq:levelconv} gives $\delta\in(0,\delta_1)\setminus\Delta$ with $|\partial^\alpha f_\delta-\partial^\alpha f|\le\eta$ on $V^*$ for all $|\alpha|\le d$. Choose $x_1\in V^*$ with $\xi_1=(x_1,y_1)\in G$, where $y_1=f_\delta(x_1)$. Near $\xi_1$ the margin $v$ is of class $C^d$ with $\partial v/\partial y(\xi_1)\ne0$, and $v(x,f_\delta(x))=\delta$ for $x\in V^*$, with $f_\delta$ continuous. By the implicit function theorem the equation $v(x,y)=\delta$ has near $\xi_1$ a unique continuous solution $y$ as a function of $x$ through $\xi_1$, and this solution is of class $C^d$. So $f_\delta$ is of class $C^d$ near $x_1$. Let $P$ be the Taylor polynomial of order $d$ of $v$ at $\xi_1$, and let $g$ be that of $f_\delta$ at $x_1$. Then $g$ depends only on $P$: it is the unique polynomial of degree at most $d$ with $g(x_1)=y_1$ and
\begin{equation}\label{eq:taylorlevel}
P\bigl(x,g(x)\bigr)\equiv\delta\qquad\text{modulo terms of order above $d$ in $x-x_1$.}
\end{equation}
Indeed, by the chain rule the Taylor polynomial of order $d$ at $x_1$ of the constant function $x\mapsto v(x,f_\delta(x))$ is obtained by truncating $P(x,g(x))$ at order $d$, so $g$ satisfies \eqref{eq:taylorlevel}. If a polynomial $g'\ne g$ of degree at most $d$ with $g'(x_1)=y_1$ also satisfies it, let $h_j$ be the nonzero homogeneous part of lowest order $j$ of $g'-g$ in $x-x_1$, so that $1\le j\le d$. The part of order $j$ of $P(x,g'(x))-P(x,g(x))$ is $\partial P/\partial y(\xi_1)\,h_j$, which is nonzero because $\partial P/\partial y(\xi_1)=\partial v/\partial y(\xi_1)\ne0$. This contradicts \eqref{eq:taylorlevel} for $g$ and $g'$.

Written in powers of $x-x_1$, the coefficients of $g$ are the numbers $\partial^\alpha f_\delta(x_1)/\alpha!$ and, since $\deg f\le d$, those of $f$ are the numbers $\partial^\alpha f(x_1)/\alpha!$, for $|\alpha|\le d$. They differ by at most $\eta$. Expanding the powers of $x-x_1$ and using that $V^*$ is bounded, we obtain a constant $C_1$, depending on $n$, $d$ and $V^*$ but not on $\eta$, such that every coefficient of $g-f$ is at most $C_1\eta$ in absolute value.

\emph{The circuit.} Let $\Rtrunc=\RR[\chi][\tau]/(\tau^{d+1})$, with $\chi=(\chi_1,\dots,\chi_n)$, be the ring of \cref{lem:newton} with $D=d$, where $\chi=x-x_1$ plays the role of the increment. Put $b=\bigl(\partial P/\partial y(\xi_1)\bigr)^{-1}$, $Y^{(0)}=y_1$ and
\[
Y^{(j+1)}=Y^{(j)}-b\,\bigl(P(x_1+\tau\chi,\,Y^{(j)})-\delta\bigr)\qquad(0\le j<d).
\]
This is the iteration of \cref{lem:newton} with one unknown, for $E(x,y)=P(x,y)-\delta$, the point $x_1$ in place of $\xi_1$, $w_1=y_1$ and the $1\times1$ matrix $b$ in the role of the matrix called $A$ there. We have $E(x_1,y_1)=v(\xi_1)-\delta=0$, and $b$ is the inverse of $\partial E/\partial y(x_1,y_1)$. Let $\omega$ be the analytic function near $x_1$ with $\omega(x_1)=y_1$ and $P(x,\omega(x))=\delta$. By the chain rule its Taylor polynomial of order $d$ at $x_1$ satisfies \eqref{eq:taylorlevel}, so it equals $g$. By \cref{lem:newton}(b), $g$ is the sum of the $d+1$ coefficients of $Y^{(d)}$ with $\chi=x-x_1$ substituted; that is, $Y^{(d)}$ is the expansion of $g(x_1+\tau\chi)$.

Let $\Gamma$ be one of the circuit graphs given by \cref{prop:value}, and let $\Psi$ be a polynomial of degree at most $d$ that $\Gamma$ computes with real constants. Replace $P$ in the iteration by $\Psi$, evaluated gate by gate in $\Rtrunc$ with $x_1+\tau\chi$ and $Y^{(j)}$ fed into the variable gates of $\Gamma$, and take the sum of the coefficients of the result. This defines a composite circuit graph that depends only on $\Gamma$, $n$ and $d$. It has at most $d(d+1)(d+2)L_A+O(d^2+n)$ gates: each of the $d$ steps evaluates $\Gamma$ in $\Rtrunc$ at a cost of at most $(d+1)(d+2)$ gates per gate of $\Gamma$, the subtraction of $\delta$, the multiplication by $b$ and the subtraction from $Y^{(j)}$ cost $O(d)$ gates, and forming $\chi$ and the final sum costs $O(n+d)$ gates. Its constants are those of $\Psi$ together with $x_1$, $y_1$, $\delta$ and $b$. By \cref{lem:newton}(a), applied with $E=\Psi-\delta$, the output has degree at most $d$, and, since $\Psi$ has degree at most $d$ and evaluating a circuit in $\Rtrunc$ evaluates the polynomial it computes, the coefficients of the output are fixed polynomial functions of the coefficients of $\Psi$ and of $x_1,y_1,\delta,b$. At the coefficients of $P$ these functions give the coefficients of $g$. By the choice of $\xi_1\in A^\circ$, $P$ is a coefficientwise limit of polynomials $\Psi$ of degree at most $d$ computed by one graph $\Gamma$ with real constants. By continuity, $g$ is a coefficientwise limit of outputs of the corresponding composite graph with real constants. So one such output has all its coefficients within $C_1\eta$ of those of $g$, and hence within $2C_1\eta$ of those of $f$.

\emph{Conclusion.} For every $\eta>0$ one of finitely many composite graphs computes, with real constants, a polynomial whose coefficients are within $2C_1\eta$ of those of $f$. By \cref{lem:closure} one of these graphs approximates $f$. Since $L_A\le C'(d+1)^3\bigl((t+1)^2+n\bigr)$ and $d(d+1)(d+2)\le(d+1)^3$, its size is at most $C''(d+1)^6\bigl((t+1)^2+n\bigr)$ for absolute constants $C'$ and $C''$.
\end{proof}

\subsection{The complex field}\label{sec:universal-complex}

A \emph{complex tree} is defined as in \cref{def:tree}, with complex inputs and complex constants and with tests $v=0$ only. As over $\RR$, an input that reaches a division by zero is rejected, and every rejection happens at a leaf. A machine over $\CC$ that runs in time $T$ unrolls into a complex tree of depth $O(T)$.

\begin{theorem}[complex field]\label{thm:complex}
Let $f\in\RR[X_1,\dots,X_n]$ have degree at most $d$ with $d\ge1$. Suppose that a complex tree of depth $t$ on inputs $(x,y,z)\in\CC^n\times\CC\times\CC^k$ satisfies one of the following for all $(x,y)\in\CC^n\times\CC$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the tree accepts $(x,y,z)$ for some $z\in\CC^k$ exactly when $y=f(x)$;
\item the tree accepts $(x,y,z)$ for every $z\in\CC^k$ exactly when $y=f(x)$.
\end{enumerate}
Then the border complexity of $f$ is at most $C(d+1)^6\bigl((t+1)^2+n\bigr)$, where $C$ is an absolute constant. In particular a circuit over $\Leps\subseteq\CC((\eps))$ of this size approximates $f$.
\end{theorem}

\begin{proof}
Write every complex number as the pair of its real and imaginary parts. A complex addition, subtraction or multiplication costs a bounded number of real operations. A complex division $v_1/v_2$ costs a bounded number of real operations, among them divisions by $(\operatorname{Re}v_2)^2+(\operatorname{Im}v_2)^2$, which vanishes exactly when $v_2=0$. A test $v=0$ becomes the two real tests $\operatorname{Re}v=0$ and $\operatorname{Im}v=0$, and a complex constant becomes two real constants. This turns the complex tree into a real tree of depth at most $c_0t$, for an absolute constant $c_0$, that accepts a real input exactly when the complex tree accepts the corresponding complex input; its $2k$ certificate coordinates are the real and imaginary parts of $z$. Replace the inputs $\operatorname{Im}x$ and $\operatorname{Im}y$ by the constant $0$. This gives a real tree $T'$ of depth at most $c_0t$ on inputs $(x,y,z')\in\RR^n\times\RR\times\RR^{2k}$. Since $f$ has real coefficients, for real $x$ and $y$ the complex equation $y=f(x)$ is the real one.

In case (a), for all $x\in\RR^n$ and $y\in\RR$ the tree $T'$ accepts $(x,y,z')$ for some $z'$ exactly when $y=f(x)$. So \cref{thm:graph} applies with $U=\RR^n$ and $k'\le2c_0t$, and it shows that the border complexity of $f$ is at most $C\bigl((d+1)^3c_0t+(d+1)^2(2c_0t+2)^2+n\bigr)$. In case (b), mark the rejecting leaves of $T'$. For real $x$ no triple $(x,f(x),z')$ is marked, because every certificate of $(x,f(x))$ is accepted, and for every real $y\ne f(x)$ some triple $(x,y,z')$ is marked. So \cref{thm:onesided} applies with $U=\RR^n$, and it shows that the border complexity of $f$ is at most $C(d+1)^6\bigl((c_0t+1)^2+n\bigr)$. Both bounds are at most a constant multiple of $(d+1)^6\bigl((t+1)^2+n\bigr)$.
\end{proof}

\begin{remark}[complex coefficients]\label{rem:complexcoef}
Let $f$ have complex coefficients, and write $f=f_1+if_2$ with $f_1,f_2\in\RR[X_1,\dots,X_n]$. In case (a) of \cref{thm:complex} the argument still applies if both the real and the imaginary part of $y$ are kept as inputs: the real tree then decides, in the existential sense, the graph of the polynomial map $(f_1,f_2)\colon\RR^n\to\RR^2$, and \cref{rem:several} with $\mu=2$ bounds the border complexity of $f_1$ and of $f_2$. In case (b) the argument does not apply: the graph of $f$ over $\RR^n$ then has real codimension two, and \cref{thm:onesided} requires a hypersurface with two sides.
\end{remark}

\subsection{The separations}\label{sec:universal-separations}

A tree \emph{decides} a language $L$ on inputs $(X,Y)$ \emph{in the universal sense} if $(X,Y)\in L$ exactly when the tree accepts $(X,Y,z)$ for every $z$, and \emph{in the existential sense} if $(X,Y)\in L$ exactly when it accepts $(X,Y,z)$ for some $z$, as in \cref{thm:graph}.

\begin{corollary}\label{cor:conp}
Suppose that for every $m$ a tree of depth $t_m$ decides one of the languages $\{Y=\per_m(X)\}$, $\{Y\le\per_m(X)\}$ and $\{Y\ge\per_m(X)\}$ in the universal sense, or one of the languages $\{Y<\per_m(X)\}$ and $\{Y>\per_m(X)\}$ in the existential sense, or that a complex tree of depth $t_m$ decides $\{Y=\per_m(X)\}\subseteq\CC^{m^2+1}$ in the existential or in the universal sense. Then $t_m\ge2^{\Omega((\log m)^{4/3})}$. In particular:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the graph $\{Y=\per_m(X)\}$ and the thresholds $\{Y\le\per_m(X)\}$ and $\{Y\ge\per_m(X)\}$ of the real permanent are in neither $\NPR$ nor $\coNPR$, and the languages $\{Y<\per_m(X)\}$ and $\{Y>\per_m(X)\}$ are not in $\NPR$;
\item the graph of the complex permanent is in neither $\NPC$ nor $\coNPC$;
\item $\NPR\cup\coNPR\subsetneq\PARR$ and $\NPC\cup\coNPC\subsetneq\PARC$.
\end{enumerate}
\end{corollary}

\begin{proof}
Let $n=m^2$, $d=m$ and $U=\RR^{m^2}$. For a real tree in the universal sense, mark its rejecting leaves; for a real tree in the existential sense, mark its accepting leaves. As explained after \cref{thm:onesided}, the hypotheses of that theorem then hold with $f=\per_m$ for $\{Y=\per_m(X)\}$, $\{Y\le\per_m(X)\}$ and $\{Y>\per_m(X)\}$, and, after $Y$ is replaced by $-Y$, which adds one node to the depth, with $f=-\per_m$ for $\{Y\ge\per_m(X)\}$ and $\{Y<\per_m(X)\}$. A circuit that approximates $-\per_m$ gives one that approximates $\per_m$ with two more gates. For a complex tree, \cref{thm:complex} applies with $f=\per_m$, since the permanent has real coefficients. In every case the border complexity of $\per_m$ is $O\bigl(m^6(t_m+m)^2\bigr)$. By \cref{thm:lowerbound} it exceeds $2^{c(\log m)^{4/3}}$ for $m\ge m_0$. Hence $t_m\ge2^{\Omega((\log m)^{4/3})}$.

(a) A polynomial-time machine unrolls into trees of polynomial depth. If the graph or one of the two thresholds were in $\coNPR$, its complement would be in $\NPR$, and a machine for the complement would unroll into trees of polynomial depth that accept $(X,Y,z)$ for some $z$ exactly when $(X,Y)$ is not in the language. Exchanging their accepting and rejecting leaves, which is possible because every rejection happens at a leaf, gives trees of the same depth that decide the language in the universal sense. This contradicts the bound. A machine that places $\{Y<\per_m(X)\}$ or $\{Y>\per_m(X)\}$ in $\NPR$ unrolls into trees of polynomial depth that decide it in the existential sense, which again contradicts the bound; these two languages are the complements of the thresholds $\{Y\ge\per_m(X)\}$ and $\{Y\le\per_m(X)\}$. The graph and the thresholds are not in $\NPR$ by \cref{cor:np}, which follows from \cref{thm:graph,thm:threshold}.

(b) A machine that places the graph of the complex permanent in $\NPC$ unrolls into complex trees of polynomial depth that decide it in the existential sense. If the graph were in $\coNPC$, exchanging the accepting and rejecting leaves of the complex trees for its complement would give complex trees of polynomial depth that decide it in the universal sense. Both contradict the bound.

(c) By \cref{lem:ryser} the graph and the thresholds of the real permanent are in $\PARR$, and the graph of the complex permanent is in $\PARC$. We have $\NPR\subseteq\PARR$ by \cref{sec:trees}, and the inclusions $\coNPR\subseteq\PARR$ and $\NPC\subseteq\PARC$ are standard \cite{BCSS98}. Since $\PARC$ is closed under complements, also $\coNPC\subseteq\PARC$. So $\NPR\cup\coNPR\subseteq\PARR$ and $\NPC\cup\coNPC\subseteq\PARC$, and by (a) and (b) the graph of the permanent shows that both inclusions are strict.
\end{proof}

\section{An existential and a universal block}\label{sec:second}

\begin{theorem}\label{thm:second}
Let $f\in\RR[X_1,\dots,X_n]$ have degree at most $d$ with $d\ge1$, and let $U\subseteq\RR^n$ be open and nonempty. Suppose that a tree of depth $t$ on inputs $(x,y,z,u)\in\RR^n\times\RR\times\RR^k\times\RR^l$ satisfies, for all $x\in U$ and $y\in\RR$,
\[
\text{there is }z\text{ such that the tree accepts }(x,y,z,u)\text{ for all }u\quad\Longleftrightarrow\quad y=f(x).
\]
Then the border complexity of $f$ is at most a polynomial in $t$, $k$, $l$, $d$ and $n$.
\end{theorem}

The length of the existential block matters even for the permanent. In the tree model, $z$ can list the values of all $S=2^m\mathrm{poly}(m)$ gates of the Ryser circuit in \cref{lem:ryser}. The verifier checks that the claimed output equals $Y$, then uses the signs of $\lceil\log_2 S\rceil$ universal coordinates to select a gate. For an arithmetic gate it applies the operation to the claimed predecessor values and checks the result against the claimed gate value. For an input or constant gate it checks the value directly. Unused indices impose no further condition. All checks pass for every index exactly when $z$ is a correct evaluation with output $Y$. This gives depth $O(m)$ with an exponentially long existential certificate.

Once a certificate $z$ for which every $u$ is accepted has been isolated, the points $(x,y,z)$ at which every $u$ is accepted form a graph $\Gamma$ of lower dimension, and every other nearby point has a rejecting $u$. Rejection is the existential condition, so no tested polynomial need vanish on $\Gamma$. The largest margin $v$ of a rejecting certificate is positive off $\Gamma$ and zero on it. However, $v$ is defined as a maximum. It need not be differentiable at the points of $\Gamma$, and it can be discontinuous on sets of lower dimension, so it can take small values far from $\Gamma$. We therefore replace $v$ by an envelope that is the value of a single polynomial program, is continuously differentiable, and vanishes exactly on $\Gamma$.

Throughout the section the hypotheses of \cref{thm:second} are in force, and we restrict $U$ to an open ball contained in it.

\subsection{Isolating a certificate}

Let $\mathcal T$ be the set of $(x,y,z)$ with $x\in U$ at which every $u$ is accepted. It is semialgebraic by \ref{S1}, and by hypothesis its projection to $(x,y)$ is the graph of $f$ over $U$. Put $F=\{(x,z)\in U\times\RR^k:(x,f(x),z)\in\mathcal T\}$, which projects onto $U$. Apply \cref{lem:isolate} to $F$ over a ball in $U$ and fix coordinates. We write $z=(z^\flat,z')$, where $z^\flat$ is the vector of fixed values and $z'\in\RR^{k'}$, and $\zeta(x)=(z^\flat,\zeta'(x))$. Put
\[
w=(y,z')\in\RR^\kappa,\qquad\kappa=1+k',\qquad\varphi(x)=\bigl(f(x),\zeta'(x)\bigr),\qquad w_0=\varphi(x_0).
\]

\begin{lemma}\label{lem:goodz}
There are $r_0>0$ and a closed ball $K$ of positive radius about $x_0$, inside the ball $U_3$ of \cref{lem:isolate}, such that $|\varphi(x)-w_0|\le r_0/2$ on $K$ and, for $x\in K$ and $w$ in the closed ball $\bar B$ of radius $r_0$ about $w_0$,
\[
\text{some }u\text{ is rejected at }(x,y,(z^\flat,z'))\quad\Longleftrightarrow\quad w\ne\varphi(x).
\]
\end{lemma}

\begin{proof}
Choose $K$ and $r_0$ such that the bound on $\varphi$ holds and $(x,(z^\flat,z'))$ lies in the neighborhood of $q_0$ given by \cref{lem:isolate} whenever $x\in K$ and $w\in\bar B$. If no $u$ is rejected at $(x,y,(z^\flat,z'))$, this point lies in $\mathcal T$, and $y=f(x)$ by the hypothesis. Hence $(x,(z^\flat,z'))$ is a point of $F$ in that neighborhood with fixed coordinates $z^\flat$, and therefore $z'=\zeta'(x)$. Conversely, the point $(x,f(x),\zeta(x))$ lies in $\mathcal T$.
\end{proof}

Let $\Gamma=\{(x,\varphi(x)):x\in K\}$. From now on the fixed coordinates are constants, and we regard the tree as a tree on inputs $(x,w,u)$.

\subsection{The margin and a power of it}

Apply \cref{lem:cells} with the rejecting leaves marked. For each cell consider the margin system \eqref{eq:margin} of \cref{sec:universal}, with parameters $(x,w)$ in place of $(x,y)$ and unknowns $(\nu,s)$. The proof of \cref{lem:margin}(a) applies to any cell and any parameters, so this system has a solution with $s>0$ exactly when $(x,w)$ has a rejecting certificate in that cell. The system of a cell involves only the coordinates of $u$ that occur in the cell, and there are at most $2t$ of them. Embed the unknowns $\nu$ of the different cells in a common space, with the additional coordinates set to $0$. Let $\mathcal Y$ be the set of all $(x,w,\nu,s)$ with $x\in K$, $w\in\bar B$ and $s\ge0$ that solve the system of some cell. It is closed, and its fibers over $(x,w)$ are compact and uniformly bounded: $\nu$ consists of a point of the unit sphere and of slack variables whose squares are bounded on $K\times\bar B$, and $0\le s\le1$. Define
\[
v(x,w)=\max\{s:(x,w,\nu,s)\in\mathcal Y\}.
\]

\begin{lemma}\label{lem:flatten}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The fiber of $\mathcal Y$ over every $(x,w)\in K\times\bar B$ is nonempty, $0\le v\le1$, and $v(x,w)=0$ exactly when $w=\varphi(x)$.
\item $v$ is upper semicontinuous.
\item There are an integer $N\ge1$ and a real $a>0$ such that
\[
v(x,w)^N\le a\,|w-\varphi(x)|^2\qquad\text{for all }x\in K,\ w\in\bar B .
\]
\item The integer $N$ can be chosen with $\log N$ bounded by a polynomial in $t$, $n$, $k$ and $l$.
\end{enumerate}
\end{lemma}

\begin{proof}
(b) Let $(x_j,w_j)\to(x,w)$ with $v(x_j,w_j)\to\lambda$. Take solutions with $s=v(x_j,w_j)$ and pass to a convergent subsequence of solutions of the system of a single cell. The limit solves that cell's system at $(x,w)$ with $s=\lambda$, so $v(x,w)\ge\lambda$.

(a) Off $\Gamma$ a rejecting certificate exists by \cref{lem:goodz}, so $v>0$. On $\Gamma$ there is no rejecting certificate, hence no solution with $s>0$. Since $\varphi(x)$ is an interior point of $\bar B$, there are $w_j\to\varphi(x)$ with $w_j\ne\varphi(x)$, and a limit of solutions at the points $(x,w_j)$ is a solution at $(x,\varphi(x))$, necessarily with $s=0$. So the fiber is nonempty and $v=0$ there.

(c) Let $g(\sigma)$ be the supremum of $v(x,w)$ over $x\in K$ and $w\in\bar B$ with $|w-\varphi(x)|\le\sigma$. It is semialgebraic and nondecreasing. For every $\sigma>0$ there are points off $\Gamma$ within this distance, so $g(\sigma)>0$ by (a). If $g(\sigma)\ge\lambda>0$ for all $\sigma>0$, a limit point of approximate maximizers would lie on $\Gamma$ and have $v\ge\lambda$ by (b), contrary to (a). So $g(\sigma)\to0$ as $\sigma\to0$, and by \ref{S7} there are $L$ and a rational $\gamma>0$, the leading exponent of $g$, with $g(\sigma)\le L\sigma^\gamma$ for small $\sigma$. Since $v\le1$, the bound $v(x,w)\le L'|w-\varphi(x)|^\gamma$ holds on all of $K\times\bar B$ for a larger $L'$. Take $N\ge2/\gamma$ and $a=L'^N(2r_0)^{N\gamma-2}$.

(d) For $\sigma\ge0$, $g(\sigma)$ is the largest $s$ for which
\[
\exists x,w,w',\nu\quad (x,w,\nu,s)\in\mathcal Y,\quad w'\in\bar B,\quad
|w-w'|^2\le\sigma^2,\quad \forall u\ \text{the tree accepts }(x,w',u).
\]
Indeed, \cref{lem:goodz} forces $w'=\varphi(x)$, and compactness gives attainment. This describes the graph of $g$ by feasibility at $s$ and the absence of a feasible $s'>s$. In each copy, the disjunction of cell systems uses the same tuple of unknowns for all cells. The universal test uses the complement of the union of rejecting cells. Thus no equation involving $f$ is needed. There are at most $2^t$ paths and at most $2^t$ choices of active tests per path. By \cref{lem:cells} and \eqref{eq:margin} the formula has a bounded number of quantifier blocks, $O(n+k+l+t+1)$ variables and $2^{O(t+1)}$ polynomials of degree at most $2^{O(t+1)}$.

By effective quantifier elimination \cite[Theorem~14.16]{BPR06}, a quantifier-free description uses at most $2^q$ polynomials of degree at most $2^q$, with $q$ polynomial in $t,n,k,l$. Replace tests on identically zero polynomials by their truth values. At each graph point some remaining polynomial vanishes, since otherwise the formula would hold on an open neighborhood. Those depending on $\sigma$ alone have only finitely many roots. The product $P$ of the polynomials of positive degree in the second variable therefore satisfies $P(\sigma,g(\sigma))=0$ for all sufficiently small $\sigma>0$. On substituting $g(\sigma)\sim b\sigma^\gamma$ with $b>0$, at least two distinct monomials $\sigma^i s^j$ must attain the least $i+\gamma j$ for their leading terms to cancel. Thus $\gamma$ is a positive ratio of exponent differences and $\gamma\ge1/\deg P\ge2^{-2q}$. Taking $N=\lceil2/\gamma\rceil$ gives $\log N\le2q+2$.
\end{proof}

Put $\hat v=v^N$. We will use the power bound in \cref{lem:flatten}(c) to identify the zero set of the envelope. The function $v$ may be discontinuous, and its small values may occur far from $\Gamma$.

\subsection{The envelope}

Fix $x\in K$. An \emph{atom} is a point $(\omega,\nu,s)$ with $(x,\omega,\nu,s)\in\mathcal Y$. Let $r=\kappa+3$. For $c\in\RR^\kappa$ let $e(x;c)$ be the maximum, over weights $\lambda_1,\dots,\lambda_r\ge0$ with $\sum_i\lambda_i=1$ and atoms $(\omega_i,\nu_i,s_i)$, of
\begin{equation}\label{eq:J}
J=\sum_i\lambda_is_i^N-a\sum_i\lambda_i|\omega_i-\bar\omega|^2-2a\,|c-\bar\omega|^2,\qquad\bar\omega=\sum_i\lambda_i\omega_i .
\end{equation}
The maximum exists because the weights and atoms range over a compact set. In terms of the moment vector $m=\sum_i\lambda_i\bigl(s_i^N,|\omega_i|^2,\omega_i\bigr)=(m_0,m_2,m_1)\in\RR^{\kappa+2}$,
\[
J=j(c;m)=m_0-a\,m_2-a\,|m_1|^2+4a\langle c,m_1\rangle-2a\,|c|^2 ,
\]
because $\sum_i\lambda_i|\omega_i-\bar\omega|^2=m_2-|m_1|^2$. By Carath\'eodory's theorem the moment vectors obtained with $r$ atoms are exactly the points of the convex hull $M_x$ of the compact set of vectors $(s^N,|\omega|^2,\omega)$ of single atoms. So $e(x;c)=\max_{m\in M_x}j(c;m)$, where $M_x$ is compact and convex and $j$ is concave in $m$ and strictly concave in $m_1$. In terms of measures, $e(x;c)$ is the largest value of $\int\hat v\,d\mu-a\Var(\mu)-2a|c-\operatorname{mean}(\mu)|^2$ over probability measures $\mu$ on $\bar B$. It is a regularization of $\hat v$ of the kind studied by Lasry and Lions \cite{LL86}.

\begin{lemma}\label{lem:envelope}
For every $x\in K$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $e(x;\cdot)$ is continuously differentiable on $\RR^\kappa$, with $\nabla_ce(x;c)=4a\,(m_1^*-c)$, where $m_1^*$ is the component $m_1$ common to all maximizers. On $\bar B$ it is Lipschitz with constant $8ar_0$.
\item $e(x;c)\ge v(x,c)^N$ for $c\in\bar B$.
\item $e(x;\varphi(x))=0$.
\end{enumerate}
Hence on $\bar B$ the function $e(x;\cdot)$ is nonnegative and vanishes exactly at $\varphi(x)$.
\end{lemma}

\begin{proof}
(a) The function $e(x;c)+2a|c|^2=\max_{m\in M_x}\bigl[m_0-am_2-a|m_1|^2+4a\langle c,m_1\rangle\bigr]$ is a maximum of affine functions of $c$ over a compact set, so it is convex. By strict concavity, two maximizers with different $m_1$ would have a midpoint in $M_x$ with a larger value. So all maximizers have the same component $m_1^*$. The subdifferential of a maximum of affine functions over a compact set is the convex hull of the gradients $4am_1$ at the maximizers, which here is a single point. A convex function with a single subgradient at every point is continuously differentiable. Since $m_1^*\in\bar B$, the gradient has norm at most $8ar_0$ on $\bar B$.

(b) Take a single atom at $\omega=c$ with $s=v(x,c)$. Then $\bar\omega=c$ and $J=v(x,c)^N$.

(c) Write $\varphi=\varphi(x)$. By \cref{lem:flatten}(c), $s_i^N\le v(x,\omega_i)^N\le a|\omega_i-\varphi|^2$, and $\sum_i\lambda_i|\omega_i-\varphi|^2=\sum_i\lambda_i|\omega_i-\bar\omega|^2+|\bar\omega-\varphi|^2$. So at $c=\varphi$
\[
J\le a\,|\bar\omega-\varphi|^2-2a\,|\varphi-\bar\omega|^2\le0 ,
\]
and $e(x;\varphi)\ge0$ by (b). The last assertion follows from (b), (c) and \cref{lem:flatten}(a).
\end{proof}

Part (c) uses the power $N$. Without that bound, $e(x;\varphi(x))$ can be positive, and the minimizers of $e$ could move away from the graph toward the points where $v$ is discontinuous.

\begin{lemma}\label{lem:continuity}
There is a closed ball $K'\subseteq K$ of positive radius such that $e$ is continuous on $K'\times\bar B$. Consequently, for every $\eta>0$ there is $\mu(\eta)>0$ such that
\[
e(x;c)\ge\mu(\eta)\qquad(x\in K',\ c\in\bar B,\ |c-\varphi(x)|\ge\eta).
\]
\end{lemma}

\begin{proof}
The function $e$ is semialgebraic by \ref{S1}. By \ref{S5}, applied on the open set $\interior K\times\interior\bar B$, the set of its points of discontinuity there has dimension at most $n+\kappa-1$. Suppose $e$ is discontinuous at $(x^\circ,c^\circ)$ with $x^\circ\in\interior K$ and $c^\circ\in\bar B$: there are $(x_j,c_j)\to(x^\circ,c^\circ)$ with $|e(x_j;c_j)-e(x^\circ;c^\circ)|\ge\eta$. By the Lipschitz bound of \cref{lem:envelope}(a), which is uniform in $x$, we get $|e(x_j;c)-e(x^\circ;c)|\ge\eta/4$ for all large $j$ and all $c\in\bar B$ within $\eta/(32ar_0)$ of $c^\circ$. So $e$ is discontinuous at $(x^\circ,c)$ for all those $c$, which include an open subset of $\interior\bar B$. If the set of such $x^\circ$ had dimension $n$, the set of points of discontinuity would have dimension $n+\kappa$ by \ref{S4}(c). So it has smaller dimension, and $K'$ can be chosen disjoint from its closure. If there are pairs at distance at least $\eta$, take the minimum over them, which is positive by compactness and \cref{lem:envelope}. Otherwise take $\mu(\eta)=1$.
\end{proof}

\subsection{The envelope is a value function}

\begin{lemma}\label{lem:envelopevalue}
Let $\mathcal O=\interior K'\times\interior\bar B$. For every $D\ge1$ there are finitely many circuit graphs, each with at most
\[
s_e(D)=C\bigl((D+1)^3\kappa\,(t+\kappa+\log N)+(D+1)^2\kappa^2(t+\kappa)^2+n\bigr)
\]
gates, and a dense semialgebraic set $\mathcal O^\circ\subseteq\mathcal O$, such that at every $\xi_1\in\mathcal O^\circ$ the function $e$ is of class $C^D$ near $\xi_1$ and its Taylor polynomial of order $D$ at $\xi_1$ is a coefficientwise limit of polynomials of degree at most $D$ computed by one of these graphs with real constants.
\end{lemma}

\begin{proof}
Assign a rejecting cell to each of the $r$ atoms. For one assignment the constraints on the weights and atoms form one polynomial system with parameters $\xi=(x,c)$: the margin system \eqref{eq:margin} of the assigned cell for each atom, with $(x,\omega_i)$ in place of $(x,y)$; the equation $s_i=\theta_i^2$, which enforces $s_i\ge0$; the equation $|\omega_i-w_0|^2+\rho_i^2=r_0^2$, which keeps $\omega_i$ in $\bar B$; the equations $\lambda_i=\beta_i^2$ and $\sum_i\beta_i^2=1$; and $T=J$ for a new variable $T$, with $J$ as in \eqref{eq:J}. Let $Q$ be the sum of the squares of these equations. It has a straight-line program with $O(\kappa(t+\kappa+\log N))$ operations, where $s_i^N$ is computed by repeated squaring, and $O(\kappa(t+\kappa))$ unknowns. Its zero set over each $\xi$ is compact, since $0\le s_i\le1$ and the slack variables are bounded. The function $e$ is the largest, over the finitely many assignments, of the maxima of $T$ on these zero sets.

The sets on which a given assignment attains $e$ are semialgebraic and cover $\mathcal O$, so the union of their interiors is dense by \ref{S4}(a). On each interior the maximum of $T$ for that assignment is attained and equals $e$, and \cref{prop:value} applies with the coordinate $T$ in the role of $s$. The union of the dense sets and the finitely many graphs so obtained have the stated properties.
\end{proof}

Let $\mathcal P_D$ be the closure, coefficientwise, of the set of polynomials of degree at most $D$ computed by the graphs of \cref{lem:envelopevalue} with real constants.

\subsection{A generic linear term}

By \ref{S8} there is an open dense semialgebraic set $\mathrm{Reg}\subseteq\mathcal O$ on which $e$ is Nash in $(x,c)$; put $\mathrm{Sing}=\mathcal O\setminus\mathrm{Reg}$, of dimension at most $n+\kappa-1$. Consider the semialgebraic map $G(x,c)=(x,\nabla_ce(x;c))$ on $\mathcal O$, which is defined at every point by \cref{lem:envelope}(a). Let $\mathrm{Bad}\subseteq\RR^n\times\RR^\kappa$ be the union of $G(\mathrm{Sing})$ and of the set of critical values of $G$ on $\mathrm{Reg}$. By \ref{S8} and \ref{S6}, $\dim\mathrm{Bad}\le n+\kappa-1$.

\begin{lemma}\label{lem:tilt}
There are $\hat a\in\RR^\kappa$, a ball $V\subseteq\interior K'$ and $\vartheta_1>0$ such that for $x\in V$ and $0<\vartheta<\vartheta_1$ every $c\in\interior\bar B$ with $\nabla_ce(x;c)=\vartheta\hat a$ has $(x,c)\in\mathrm{Reg}$ and $\nabla_c^2e(x;c)$ invertible.
\end{lemma}

\begin{proof}
Under the semialgebraic bijection $(x,\vartheta,\hat a)\mapsto(x,\vartheta,\vartheta\hat a)$, the set of $(x,\vartheta,\hat a)$ with $\vartheta>0$ and $(x,\vartheta\hat a)\in\mathrm{Bad}$ corresponds to $\{(x,\vartheta,b):\vartheta>0,\ (x,b)\in\mathrm{Bad}\}$, which has dimension at most $n+\kappa$. By \ref{S4}(c) some $\hat a$ has a fiber of dimension at most $n$ in $(x,\vartheta)$-space. As in the first step of the proof of \cref{lem:derivatives}, there is a box $V\times(0,\vartheta_1)$ that is disjoint from this fiber. For $(x,\vartheta)$ in the box, $(x,\vartheta\hat a)\notin\mathrm{Bad}$: no point of $\mathrm{Sing}$ over $x$ has gradient $\vartheta\hat a$, and $\vartheta\hat a$ is a regular value of $\nabla_ce(x;\cdot)$ on $\mathrm{Reg}$.
\end{proof}

Fix $\hat a$, $V$ and $\vartheta_1$ as in the lemma. For $x\in K'$ and $\vartheta>0$ let $\bar c$ minimize $e(x;c)-\vartheta\langle\hat a,c\rangle$ over $c\in\bar B$. Comparison with the value at $c=\varphi(x)$, where $e=0$, gives
\[
e(x;\bar c)\le\vartheta\langle\hat a,\bar c-\varphi(x)\rangle\le2r_0|\hat a|\,\vartheta .
\]
By \cref{lem:continuity}, $|\bar c-\varphi(x)|<\eta$ as soon as $2r_0|\hat a|\vartheta<\mu(\eta)$. So the minimizers converge to $\varphi$ uniformly on $K'$ as $\vartheta\to0$. Decrease $\vartheta_1$ so that for $\vartheta<\vartheta_1$ they are interior points of the ball. Then $\nabla_ce(x;\bar c)=\vartheta\hat a$.

By \ref{S2} choose a semialgebraic map $\Theta\colon V\times(0,\vartheta_1)\to\bar B$ such that each value $\Theta(x,\vartheta)$ is a minimizer of this kind. By \cref{cor:derivatives} there are a ball $V^*\subseteq V$ and $\vartheta^*\in(0,\vartheta_1)$ such that $\Theta$ is $C^1$ on $V^*\times(0,\vartheta^*)$ and the $x$-derivatives up to order $d$ of its first coordinate converge to those of $f$, uniformly on $V^*$.

\subsection{Proof of \texorpdfstring{\cref{thm:second}}{the theorem}}

Fix $\eta>0$. Choose $\vartheta<\vartheta^*$ such that the derivatives up to order $d$ of the first coordinate of $\Theta(\cdot,\vartheta)$ are within $\eta$ of those of $f$ on $V^*$. Take $x_1\in V^*$ and put $c_1=\Theta(x_1,\vartheta)$ and $\xi_1=(x_1,c_1)$. By \cref{lem:tilt}, $\xi_1\in\mathrm{Reg}$ and $H=\nabla_c^2e(\xi_1)$ is invertible. By the implicit function theorem there is an analytic map $\psi$ near $x_1$ with $\psi(x_1)=c_1$ and $\nabla_ce(x;\psi(x))=\vartheta\hat a$, and $\Theta(\cdot,\vartheta)$, a continuous solution through $\xi_1$, agrees with it near $x_1$. So the Taylor polynomial $h$ of order $d$ at $x_1$ of the first coordinate of $\psi$ has all coefficients within $C_1\eta$ of those of $f$, where $C_1$ depends only on $n$, $d$ and $V^*$.

Let $P$ be the Taylor polynomial of $e$ of order $d+1$ at $\xi_1$. Since $e$ is Nash near $\xi_1$, its Taylor polynomials of order $d+1$ depend continuously on the base point there, and $\mathcal O^\circ$ is dense, so $P\in\mathcal P_{d+1}$ by \cref{lem:envelopevalue}. The Taylor polynomial of order $d$ of $\psi$ at $x_1$ depends only on $P$. Indeed $\nabla_cP(\xi_1)=\vartheta\hat a$ and $\nabla_c^2P(\xi_1)=H$, so there is an analytic map $\omega$ near $x_1$ with $\omega(x_1)=c_1$ and $\nabla_cP(x,\omega(x))=\vartheta\hat a$. Since $e-P$ vanishes to order $d+2$ at $\xi_1$, the difference $\nabla_ce-\nabla_cP$ vanishes to order $d+1$, and so does $\nabla_cP(x,\psi(x))-\vartheta\hat a$ at $x_1$. If $\psi-\omega$ had a nonzero homogeneous part of lowest degree $j\le d$ at $x_1$, then $\nabla_cP(x,\psi(x))-\nabla_cP(x,\omega(x))$ would have as its lowest part the image of that part under $H$, of degree $j$, which is impossible. So $\psi$ and $\omega$ have the same Taylor polynomial of order $d$ at $x_1$. That of $\omega$ is obtained from \cref{lem:newton}, with $\xi=x$, $w=c$, $D=d$,
\[
E(x,c)=\nabla_cP(x,c)-\vartheta\hat a
\]
and $A=H^{-1}$. Replace $P$ by the output $\Psi$ of one of the circuit graphs of \cref{lem:envelopevalue} for $D=d+1$, with its gradient in $c$ obtained from the circuit by \cref{thm:baurstrassen}. By \cref{lem:newton}(a) this defines a composite circuit graph with $O\bigl(d^3(s_e(d+1)+\kappa^2)+n\bigr)$ gates, whose output has degree at most $d$ and is a polynomial function of the coefficients of $\Psi$ and of $x_1$, $c_1$, $\vartheta\hat a$ and $H^{-1}$. By continuity, $h$ is a coefficientwise limit of outputs of one of the finitely many composite graphs.

So for every $\eta>0$ one of finitely many circuit graphs computes, with real constants, a polynomial of degree at most $d$ within $2C_1\eta$ of $f$. By \cref{lem:closure} one of them approximates $f$. Its size is polynomial in $t$, $k$, $d$, $n$ and $\log N$, since $\kappa\le k+1$, and $\log N$ is polynomial in $t$, $n$, $k$ and $l$ by \cref{lem:flatten}(d). \qed

\begin{corollary}\label{cor:second}
Let trees of depth $t_m$, with $k_m$ and $l_m$ coordinates in $z$ and $u$, decide one of $Y=\per_m(X)$, $Y\le\per_m(X)$ and $Y\ge\per_m(X)$ with quantifiers $\exists z\,\forall u$. Then $t_m+k_m+l_m\ge2^{\Omega((\log m)^{4/3})}$. The graph and both closed thresholds lie in $\PARR\setminus\Sigma_2^{\RR}$, and $\Sigma_2^{\RR}\subsetneq\PARR$.
\end{corollary}

\begin{proof}
For the graph, \cref{thm:second} with $n=m^2$ and $d=m$ bounds the border complexity of $\per_m$ by a polynomial in $m,t_m,k_m,l_m$. By \cref{thm:lowerbound} it exceeds $2^{c(\log m)^{4/3}}$, which gives the stated lower bound.

Let $X'$ be obtained by negating the first row of $X$. Every monomial of the permanent uses exactly one entry from that row, so $\per_m(X')=-\per_m(X)$. Thus $(X,Y)\mapsto(X',-Y)$ interchanges the closed thresholds. Given a verifier $T$ for either threshold, the graph is defined by
\[
\exists z_1,z_2\ \forall u_1,u_2\quad
  T(X,Y,z_1,u_1)\ \land\ T(X',-Y,z_2,u_2),
\]
where $T$ denotes acceptance. The two independent pairs of blocks verify the two inequalities, whose conjunction is equality. The resulting tree has depth at most $2t_m+m+1$ and block lengths $2k_m,2l_m$. The graph bound therefore gives the same asymptotic lower bound for each threshold, since $m=2^{O(\log m)}$.

A $\Sigma_2^{\RR}$ machine unrolls into trees with polynomial $t_m,k_m,l_m$. All three languages belong to $\PARR$ by \cref{lem:ryser}, and $\Sigma_2^{\RR}\subseteq\PARR$.
\end{proof}

\section{Interaction}\label{sec:interaction}

This section treats interactive proofs in which the verifier is a real machine and the randomness is discrete.
When the prover's messages are Boolean, a verifier for the graph of the permanent needs time $2^{\Omega((\log m)^{4/3})}$, for any number of rounds.
This separates the resulting class from $\PARR$.
When the prover's messages are real and the coins are public, a constant number of rounds gives exactly $\NPR$, and a verifier for the graph of the permanent with polynomial time and communication needs $\Omega(\log\log m)$ rounds.

\subsection{Boolean messages}

\begin{definition}\label{def:bip}
A \emph{verifier tree} on inputs $w\in\RR^N$ is a tree as in \cref{def:tree} with three further kinds of nodes, none of which computes a value.
A \emph{coin node} has two children.
A \emph{send node} is labeled by a bit, which the verifier sends to the prover, and has one child.
A \emph{receive node} has two children, and the path continues with the child given by a bit that the verifier receives from the prover.
The \emph{transcript} of an initial segment of a path is the sequence of bits sent and received on it, in order, each marked with its direction.
A \emph{prover} is a map $\mathcal P$ that assigns a bit $\mathcal P(w,s)$ to every input $w$ and every transcript $s$.
Let $t$ be the depth of the tree and let $r\in\{0,1\}^t$ be a coin tape.
Given $w$, $\mathcal P$ and $r$, the verifier follows a path from the root.
At computation and test nodes the path proceeds as in \cref{def:tree}.
At the $j$-th coin node on the path it continues with the branch $r_j$.
At a receive node it continues with the branch $\mathcal P(w,s)$, where $s$ is the transcript of the path up to that node.
The \emph{acceptance probability} of $\mathcal P$ at $w$ is the probability that this path ends at an accepting leaf when $r$ is uniform in $\{0,1\}^t$.
A \emph{Boolean-message protocol} is given by a verifier tree.
It \emph{decides} a language $L$ on a set $W\subseteq\RR^N$ if for every $w\in W\cap L$ some prover has acceptance probability at least $2/3$ at $w$, and for every $w\in W\setminus L$ every prover has acceptance probability at most $1/3$ at $w$.
\end{definition}

The prover is computationally unbounded, and it may depend on the input in an arbitrary way.
The prover's reply depends on the input and on the transcript, and not on the coin tape, so the coins are private.
A randomized prover is a probability distribution over provers.
Its acceptance probability is the corresponding average of the acceptance probabilities of these provers.
So allowing randomized provers changes neither condition in \cref{def:bip}.

A \emph{verifier} is a machine with additional instructions to flip a coin, to send a bit and to receive a bit.
Suppose that it runs in time $t$ on inputs of size $N$, for every coin sequence and every sequence of received bits.
Then on these inputs it unrolls into a verifier tree of depth $O(t)$ whose constants are the constants of the machine.
When the machine sends a computed value $v\in\{0,1\}$, the tree tests $v=0$ and continues with a send node labeled $0$ or $1$.
This at most doubles the depth.
The class $\BIPR$ of Ivanov and de~Rougemont \cite{IdR99} consists of the languages $L\subseteq\RR^\infty$ for which some verifier running in polynomial time decides $L$ on all of $\RR^N$, for every $N$.
The number of rounds is bounded only by the running time.
Ivanov and de~Rougemont proved
\[
\BIPR\subseteq\PARR
\]
in the Blum--Shub--Smale model with multiplication that is used throughout this paper \cite{IdR99}.

\begin{lemma}[boundary test]\label{lem:boolean}
Let $f\in\RR[X_1,\dots,X_n]$, let $U\subseteq\RR^n$ be open and nonempty, and let $W\subseteq\RR^n\times\RR$ be an open set that contains $(x,f(x))$ for every $x\in U$.
Suppose that a Boolean-message protocol whose verifier tree has depth $t$ decides on $W$ the language $\{Y=f(X)\}$, or the language $\{Y\le f(X)\}$.
Then some nonzero multiple of $Y-f(X)$ in $\RR[X,Y]$ has a straight-line program with at most $4t$ operations.
In particular, if the verifier runs in time $t$, this program has $O(t)$ operations.
\end{lemma}

\begin{proof}
\emph{A generic point.}
Let $k_0\subseteq\RR$ be the field generated by the constants of the verifier tree and the coefficients of $f$.
It is countable.
The points of $\RR^n$ whose coordinates are algebraically dependent over $k_0$ form the union of the zero sets of the countably many nonzero polynomials in $k_0[X]$.
Each of these zero sets is closed with empty interior, so by the Baire category theorem the union contains no nonempty open set.
Fix $x\in U$ outside the union, and put $w_0=(x,f(x))$.

\emph{Paths.}
For a coin tape $r\in\{0,1\}^t$ and a sequence of replies $b\in\{0,1\}^t$, let $T_{r,b}$ be the tree in the sense of \cref{def:tree} obtained from the verifier tree as follows.
On every path, continue with the branch $r_j$ at the $j$-th coin node and with the branch $b_j$ at the $j$-th receive node, and contract the send nodes.
The depth of this tree is at most $t$, and each of its paths still has a transcript.
Let $\pi_{r,b}$ be the path of $T_{r,b}$ that $w_0$ follows.
Represent the values computed on it as fractions $P/D$ of polynomials in $(X,Y)$ as in \cref{sec:cells}.
At a test node of $\pi_{r,b}$, the numerator $P$ of the tested value is called the \emph{tested numerator}.
Since $w_0$ follows $\pi_{r,b}$, every denominator on it is nonzero at $w_0$.
So the polynomial $S=PD$ of condition \textup{(b)} of \cref{sec:cells} vanishes at $w_0$ exactly when $P$ does, and it is the zero polynomial exactly when $P$ is.

\emph{A nonzero tested numerator that vanishes at $w_0$.}
We claim that for some pair $(r,b)$ some tested numerator on $\pi_{r,b}$ is a nonzero polynomial that vanishes at $w_0$.
Suppose not, and consider one of the finitely many pairs $(r,b)$.
At every division on $\pi_{r,b}$ the numerator $P_2$ of the divisor is nonzero at $w_0$.
At every test on $\pi_{r,b}$, either the tested numerator is nonzero at $w_0$, and then so is $S$, or the tested numerator is the zero polynomial, and then so is $S$.
A polynomial that is nonzero at $w_0$ keeps its sign on a neighborhood of $w_0$, and the zero polynomial vanishes everywhere.
By conditions \textup{(a)}--\textup{(c)} of \cref{sec:cells}, every point of some neighborhood of $w_0$ follows $\pi_{r,b}$ in $T_{r,b}$.
Let $V_0$ be the intersection of these neighborhoods over all pairs $(r,b)$.
At every point of $V_0$, for each coin tape and each sequence of replies, the verifier sends the same bits and gives the same result as at $w_0$.

\emph{Fixing the replies of the prover.}
Since $w_0\in W$ belongs to the language, we can fix a prover $\mathcal P$ with acceptance probability at least $2/3$ at $w_0$.
Let $\mathcal P'(w,s)=\mathcal P(w_0,s)$ for every input $w$ and every transcript $s$.
The reply of this prover depends only on the transcript, and not on the input or on the coin tape.
So the prover is given by the table of the replies of $\mathcal P$ at $w_0$ to the finitely many transcripts of this input size.
Let $w\in V_0$ and $r\in\{0,1\}^t$.
Let $b\in\{0,1\}^t$ consist of the replies of $\mathcal P$ in the interaction at $w_0$ with coin tape $r$, followed by zeros.
That interaction follows the path of the verifier tree that corresponds to $\pi_{r,b}$.
By induction along this path, the interaction of $\mathcal P'$ at $w$ with coin tape $r$ follows the same path.
At computation and test nodes this holds because $w$ follows $\pi_{r,b}$ in $T_{r,b}$.
At coin nodes it holds because the coin tape is the same.
At a receive node the transcript up to that node is the same as at $w_0$, so $\mathcal P'$ sends the bit that $\mathcal P$ sent at $w_0$.
Hence the interaction ends at the same leaf as at $w_0$.
So the acceptance probability of $\mathcal P'$ at $w$ equals that of $\mathcal P$ at $w_0$, which is at least $2/3$.
The set $V_0\cap W$ is a neighborhood of $w_0=(x,f(x))$, so it contains a point $w=(x,y')$ with $y'>f(x)$.
This point lies outside both languages, so every prover has acceptance probability at most $1/3$ at $w$.
This contradiction proves the claim.

\emph{Division by the graph equation.}
Let $P\in\RR[X,Y]$ be a nonzero tested numerator with $P(x,f(x))=0$.
It is formed from the input coordinates and the constants of the verifier tree by additions, subtractions and multiplications.
So its coefficients lie in $k_0$, and so do those of $g=P(X,f(X))\in k_0[X]$.
Since $g(x)=0$ and the coordinates of $x$ are algebraically independent over $k_0$, the polynomial $g$ is zero.
Division by $Y-f(X)$, which is monic in $Y$, gives $P=(Y-f(X))G+R$ in $\RR[X][Y]$ with $R\in\RR[X]$.
The substitution $Y=f(X)$ gives $R=g=0$.
So $P=(Y-f(X))\,G$, and $G\ne0$ because $P\ne0$.
By \cref{sec:cells}, the numerators and denominators along $\pi_{r,b}$ up to the test are computed by one straight-line program with at most $4$ operations per computation node.
So this program has at most $4t$ operations, and its constants are constants of the verifier tree.
It computes $P$.
A verifier running in time $t$ unrolls into a verifier tree of depth $O(t)$, which gives the last assertion.
\end{proof}

The number of pairs $(r,b)$ may be exponential in $t$.
This does not affect the bound, because only one numerator is used.
The restriction to Boolean messages is used in the step that shows that the paths are locally constant.
If a prover sends real numbers that vary with $x$, then the set of its possible messages is already infinite at a fixed input size.

\begin{theorem}\label{thm:bip}
For every $m$ let a Boolean-message protocol whose verifier tree has depth $t_m$ decide $\{Y=\per_m(X)\}$ on $\RR^{m^2}\times\RR$.
Then $t_m\ge2^{\Omega((\log m)^{4/3})}$.
Hence every Boolean-message protocol for $\{Y=\per_m(X)\}$ has verifier time $2^{\Omega((\log m)^{4/3})}$, the language $\{Y=\per_m(X)\}$ is not in $\BIPR$, and
\[
\BIPR\subsetneq\PARR .
\]
\end{theorem}

In the theorem the coins may be private, the number of rounds is arbitrary, the prover is computationally unbounded, and the verifier may use arbitrary real constants.
By \cref{lem:boolean} it suffices that the protocol decide the language on a neighborhood of the graph of $\per_m$ over a nonempty open set.

\begin{proof}
Apply \cref{lem:boolean} with $n=m^2$, $f=\per_m$, $U=\RR^{m^2}$ and $W=\RR^{m^2}\times\RR$.
Some nonzero multiple of $Y-\per_m(X)$ has a straight-line program with at most $4t_m$ operations.
The permanent has degree $m\ge1$ in $m^2$ variables, so by \cref{thm:burgisser} its border complexity is at most $Cm^3(4t_m+m^2+1)$.
By \cref{thm:lowerbound} its border complexity exceeds $2^{c(\log m)^{4/3}}$ for $m\ge m_0$.
Since $m^{O(1)}=2^{O(\log m)}$, the two bounds together give $t_m\ge2^{\Omega((\log m)^{4/3})}$.
A verifier running in time $T$ unrolls into verifier trees of depth $O(T)$, so its running time is $2^{\Omega((\log m)^{4/3})}$ as well.
In particular no verifier running in polynomial time decides $\{Y=\per_m(X)\}$, and the language is not in $\BIPR$.
It is in $\PARR$ by \cref{lem:ryser}.
Together with the inclusion $\BIPR\subseteq\PARR$ of \cite{IdR99}, this proves $\BIPR\subsetneq\PARR$.
\end{proof}

\begin{remark}[other discrete resources]\label{rem:discrete}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The proof of \cref{lem:boolean} applies when the prover's messages are taken from a fixed countable set $\mathcal M\subseteq\RR$ instead of $\{0,1\}$, and the verifier's messages are still bits.
The generic point $x$ can then be chosen with coordinates algebraically independent over the field generated by the constants of the verifier, the coefficients of $f$ and the elements of $\mathcal M$.
This field is still countable.
In this case there are infinitely many sequences of replies.
But the argument uses only the finitely many paths that are followed at $w_0$ with the prover fixed as in the proof, one for each coin tape.
The tested numerators on these paths have coefficients in that field, and their programs use the received messages as constants.
\item The proof also applies to any purely discrete resource, for instance Boolean nondeterminism, Boolean alternation, or several provers with Boolean messages.
The argument uses only the following fact.
Unless some tested numerator is a nonzero polynomial that vanishes at the generic point $w_0$, the finitely many paths given by the choices of the discrete data are followed on a whole neighborhood of $w_0$.
Then the outcome of each choice is locally constant, and so is every acceptance condition formed from these outcomes, including the acceptance probability of strategies fixed as in the proof.
But $w_0$ is accepted, and every neighborhood of $w_0$ contains rejected inputs.
\end{enumerate}
\end{remark}

\subsection{Constant-round Arthur--Merlin proofs}

\begin{definition}\label{def:am}
Let $c,\rho,\mu\ge1$. We may pad empty strings or messages with an unused coordinate.
A \emph{$c$-round public-coin protocol} on inputs $x\in\RR^n$ runs as follows.
In round $i=1,\dots,c$, Arthur sends a string $r_i\in\{0,1\}^\rho$ of fair coin flips, and Merlin answers with $z_i\in\RR^\mu$.
Then a tree $V$ of depth $t$, the \emph{verifier}, accepts or rejects $(x,r_1,z_1,\dots,r_c,z_c)$.
For a history $h=(r_1,z_1,\dots,r_{i-1},z_{i-1})$ of the first $i-1$ rounds put $\val_{c+1}(x,h)=1$ if $V$ accepts $(x,h)$ and $\val_{c+1}(x,h)=0$ otherwise, and
\begin{equation}\label{eq:amval}
\val_i(x,h)=\EE_{r_i}\ \sup_{z_i\in\RR^\mu}\ \val_{i+1}(x,h,r_i,z_i)\qquad(i=c,\dots,1),
\end{equation}
where $r_i$ is uniform in $\{0,1\}^\rho$.
The protocol \emph{decides} $L\subseteq\RR^n$ if $\val_1(x)\ge2/3$ for $x\in L$ and $\val_1(x)\le1/3$ for $x\notin L$.
\end{definition}

By downward induction on $i$, every $\val_i$ takes values in the finite set $2^{-\rho(c+1-i)}\ZZ\cap[0,1]$.
So the suprema are attained, and $\val_1(x)$ is the largest acceptance probability over all strategies of Merlin.
The coins are public: Merlin's answer $z_i$ may depend on $x$ and on all messages sent before it.
A protocol in which Merlin sends the first message is the case in which $V$ does not depend on $r_1$.

A language $L\subseteq\RR^\infty$ is in $\AMR[c]$ if there are a machine running in polynomial time and polynomial bounds on $\rho$ and $\mu$ in terms of the input size $n$ with the following property.
For every $n$, the $c$-round protocol whose verifier $V$ is the unrolling of the machine on inputs $(x,r_1,z_1,\dots,r_c,z_c)$ with $x\in\RR^n$ decides $L\cap\RR^n$.
Put $\AMR[O(1)]=\bigcup_{c\ge1}\AMR[c]$, and let $\AMR[\mathrm{poly}]$ be the class defined in the same way with a number of rounds bounded by a polynomial in $n$.
We write $\IPR$ for the class of real interactive proofs of Baartse and Meer \cite{BM16}.

\begin{theorem}\label{thm:am}
For every constant $c\ge1$,
\[
\AMR[c]=\NPR .
\]
Hence
\[
\AMR[O(1)]=\NPR\subsetneq\AMR[\mathrm{poly}]=\IPR .
\]
\end{theorem}

The equality for fixed $c$ follows from \cref{lem:coins} below. For the strict inclusion we use $\NPR\subseteq\PARR\subsetneq\IPR$ \cite[Theorem~14]{BM16} and the public-coin simulation that follows. Neither step uses \cref{thm:lowerbound}.

\paragraph{\textit{Public simulation of private coins.}}
Baartse and Meer state $\AMR[\mathrm{poly}]=\IPR$ in \cite[Proposition~6]{BM16}. We give the argument here to specify how one reply is enforced on all private tapes with the same visible history, and how to sample using a bounded number of fair bits. We allow a private verifier to send and receive individual reals, with the transcript convention of \cref{def:bip}. The inclusion $\AMR[\mathrm{poly}]\subseteq\IPR$ follows by sending the coin flips to the prover. For each fixed input a deterministic strategy reaches only finitely many histories, one path per tape. Its answers there can also be implemented by a finite table of real constants.

We use a consequence of the constructions in \cite[proofs of Theorems~11 and~14]{BM16}. A predicate in $\PARR$ has a polynomial-round public-coin protocol with error at most $1/100$. Indeed, their deterministic oracle simulation asks for signs of polynomial values. Merlin supplies each claimed value, and the verifier checks it by the polynomial evaluation protocol of their Theorem~11. In that protocol Merlin commits to a univariate polynomial before the next fresh random evaluation point is chosen, as in \cite{Sha92}. The verifier's challenges can be sent as the bits selecting those points. Both parties can reconstruct every query and check from the input and the transcript. Taking points from a sufficiently large power-of-two set makes the sum of the degree bounds divided by the set size at most $1/100$ over all checks. This gives the stated error by a union bound, also for adaptively chosen queries.

Fix an input $x$. Choose a polynomial time bound $b\ge1$ for the private verifier and supply a full tape of $b$ bits, ignoring unused bits. Record $b$ visible events, padding after termination with a fixed end symbol that does not reveal the decision. An event is a real sent by the verifier, a request for a reply, or the end symbol, with distinct tags. Internal computation times and coin flips are hidden. At a request the prover gives one real answer. At other events there is no choice of answer.

After any visible history, encode each possible next event by the lexicographically first full tape consistent with the history that generates this event. Thus each event has a unique $b$-bit code. Consider a tree with the following integer values.
\begin{enumerate}[leftmargin=2em,itemsep=1pt]
\item For each successive event, branch on the $b$ bits of its code, taking the \emph{sum} of the two child values at each bit. After a code take the \emph{maximum} over the reply, using a fixed dummy reply for events other than requests. Invalid codes have value zero.
\item After the events, branch by sums on $b$ further bits specifying the actual private tape. The leaf value is one if this tape produces precisely the encoded events with the given replies, all codes are canonical, and the verifier accepts. It is zero otherwise.
\end{enumerate}
Equivalently one can allow arbitrary replies at every maximum and ignore dummy replies. All validity checks can be deferred to the leaf. The tree has polynomial depth $D$. For a fixed strategy, each accepting private tape contributes exactly once, since its events determine all their codes. Conversely, two tapes producing the same visible history reach the same reply node, since every event code is determined by that history. Choices at these nodes therefore give a strategy on visible histories, with arbitrary extensions off the reached histories. The sum nodes combine disjoint sets of tapes, and the maximum nodes select one reply for a whole set. Thus by induction the root value $S$ is the maximum number of accepting tapes of a single strategy. In particular the root acceptance probability of the private protocol is $S/2^b$. The maxima exist since the attainable counts belong to $\{0,\ldots,2^b\}$.

The leaf predicate is in $\coNPR\subseteq\PARR$. Given the input, all codes, replies and actual tape, a polynomial-time machine simulates the actual tape to recover the events and checks acceptance. For each event it also simulates the proposed code tape to check that it reproduces the prefix through that event, using the given replies. A failure of any of these checks is deterministic. Otherwise the only reason for a zero leaf is a smaller tape reproducing some prefix. The event index and the smaller tape, with their binary digits checked, are a polynomial-length certificate of this failure. This proves the inclusion with a fixed polynomial padding of the leaf record.

Arthur now checks a claim $R$ at the root with $3R\ge2\cdot2^b$. All counts are required to be integers in $[0,2^b]$, sent in binary with each bit checked. At a sum node Merlin gives two such claims $R_0,R_1$ with $R_0+R_1=R$. Ideally Arthur chooses child $i$ with probability $R_i/R$ and continues with claim $R_i$. Only positive claims are followed. At a maximum Merlin gives a reply and the claim stays unchanged. At a leaf Arthur requires claim one and tests the leaf predicate.

With exact sampling and an exact leaf test the honest strategy succeeds with certainty on yes inputs. At a node of true value $s$ and positive claim $R$, the chance of success is at most $s/R$, even conditional on the entire preceding public transcript. At a maximum the chosen child's value is at most $s$. At a sum with true child values $s_i$, induction gives an upper bound
\[
\sum_{i:R_i>0}\frac{R_i}{R}\frac{s_i}{R_i}\le\frac{s_0+s_1}{R}.
\]
The leaf case is immediate. On a no input $S\le2^b/3$, so the ideal bound at the root is $1/2$.

In the actual protocol choose $k$ with $100(D+1)\le2^k<200(D+1)$. After the split is fixed, send $k$ fresh public bits representing a uniform integer $j$ in $[0,2^k)$. Follow child zero if $jR<2^kR_0$ and child one otherwise. This never selects a zero claim. The probability of either branch changes by at most $2^{-k}$. Applying the same induction with child bounds capped at one adds at most $2^{-k}$ per level, since the bound for a child holds for each revealed bit string. Use the public protocol above at the leaf with fresh coins. Thus a no input succeeds with probability at most $1/2+D2^{-k}+1/100\le0.52$, and a yes input succeeds with probability at least $0.99$. Two successive runs with fresh coins, requiring both to accept, give the required gap since $0.52^2<1/3$ and $0.99^2>2/3$. All checks take polynomial time. Dummy challenges and replies and padding to fixed lengths give the format of \cref{def:am}. This proves the simulation.

\begin{lemma}[fixing the coins]\label{lem:coins}
Let a $c$-round public-coin protocol on inputs in $\RR^n$ be given, with $\rho$ coins per round, messages in $\RR^\mu$ and a verifier tree $V$ of depth $t$.
There are multisets $R_1,\dots,R_c$ of elements of $\{0,1\}^\rho$, of sizes $q_1,\dots,q_c\ge2$ with
\[
q_1\cdots q_c\le A^{3^c},\qquad A=O\bigl(c^2(n+c\mu)\,\mu\,(\rho c+t)\bigr),
\]
where the constant in $O$ is absolute, such that the \emph{sampled values}
\begin{equation}\label{eq:amsampled}
\val'_{c+1}=\val_{c+1},\qquad
\val'_i(x,h)=\frac1{q_i}\sum_{r_i\in R_i}\ \sup_{z_i\in\RR^\mu}\ \val'_{i+1}(x,h,r_i,z_i)\qquad(i=c,\dots,1),
\end{equation}
with the sum counting multiplicities, satisfy $|\val'_1(x)-\val_1(x)|\le1/8$ for all $x\in\RR^n$.
\end{lemma}

\begin{proof}
\emph{Construction.}
Put $\gamma=1/(8c)$.
We choose the multisets from the last round to the first.
Suppose that $R_{i+1},\dots,R_c$ have been chosen, and put $P_{i+1}=q_{i+1}\cdots q_c$, with $P_{c+1}=1$.
Then $\val'_{i+1}$ is defined and takes values in $P_{i+1}^{-1}\ZZ\cap[0,1]$, so its suprema are attained.
As $(x,h)$ ranges over all inputs and all histories of the first $i-1$ rounds, real messages included, the functions
\[
g_{x,h}\colon\{0,1\}^\rho\to[0,1],\qquad g_{x,h}(r_i)=\sup_{z_i\in\RR^\mu}\val'_{i+1}(x,h,r_i,z_i),
\]
form a family $\mathfrak F_i$.
This family is finite, because each of its members maps a finite set into a finite set.
It does not depend on $R_i$.
Let $q_i$ be the least integer with $q_i>32c^2\ln(2|\mathfrak F_i|)$.
In particular $q_i\ge2$.
Draw $q_i$ independent uniform elements of $\{0,1\}^\rho$.
For each $g\in\mathfrak F_i$, by Hoeffding's inequality \cite{Hoe63} the sample mean of $g$ differs from $\EE g$ by at least $\gamma$ with probability at most $2\exp(-2q_i\gamma^2)=2\exp(-q_i/(32c^2))<1/|\mathfrak F_i|$.
By the union bound there is an outcome $R_i$ for which the sample mean of every $g\in\mathfrak F_i$ is within $\gamma$ of its mean.
Fix such an $R_i$.

\emph{Accumulated error.}
We show $|\val'_i(x,h)-\val_i(x,h)|\le(c+1-i)\gamma$ for all $x$ and $h$, by downward induction on $i$.
For $i=c+1$ the two sides agree.
Let $g(r_i)=\sup_{z_i}\val_{i+1}(x,h,r_i,z_i)$ and $g'=g_{x,h}$.
Taking suprema does not increase sup-norm distances, so $|g'-g|\le(c-i)\gamma$ pointwise by the induction hypothesis.
Taking averages does not increase these distances either.
Hence
\[
|\val'_i(x,h)-\val_i(x,h)|\le\Bigl|\frac1{q_i}\sum_{r_i\in R_i}g'(r_i)-\EE g'\Bigr|+\bigl|\EE g'-\EE g\bigr|\le\gamma+(c-i)\gamma .
\]
For $i=1$ this gives $|\val'_1-\val_1|\le c\gamma=1/8$.

\emph{Counting.}
It remains to bound $|\mathfrak F_i|$.
The suprema in \eqref{eq:amsampled} are attained and range over independent arguments, so a sum of suprema is a maximum over joint choices.
Hence, for $\theta\in P_{i+1}^{-1}\ZZ$, the inequality $g_{x,h}(r_i)\ge\theta$ holds exactly when there are a reply $z_i$ and replies for every sampled continuation such that at least a fraction $\theta$ of the $P_{i+1}$ sampled leaves $(x,h,r_i,z_i,r_{i+1},z_{i+1},\dots,r_c,z_c)$ with $(r_{i+1},\dots,r_c)\in R_{i+1}\times\dots\times R_c$ are accepted by $V$.
Here the replies for the sampled continuations are a reply $z_{i+1}$ for every element of $R_{i+1}$, a reply $z_{i+2}$ for every pair in $R_{i+1}\times R_{i+2}$, and so on.
Since every $q_j\ge2$, this condition is an existential statement with one block of at most $K=2\mu P_{i+1}$ quantified reals.
The condition that $V$ accepts an input is a Boolean combination of sign conditions on the polynomials of conditions \textup{(a)}--\textup{(c)} of \cref{sec:cells}.
There is at most one such polynomial for each node of $V$, and $V$ has fewer than $2^t$ nodes.
Along a path each operation at most doubles the degrees of the numerators and denominators.
So these degrees are at most $2^t$, and the polynomials of conditions \textup{(a)}--\textup{(c)}, including the products $S=PD$, have degree at most $\Delta=2^{t+1}$.
Substitute the coin bits.
There are $2^{\rho i}$ coin prefixes $(r_1,\dots,r_i)$ and $P_{i+1}$ sampled continuations.
So, over all coin prefixes and all $r_i$, the statements involve at most $S_0=2^{\rho i}P_{i+1}2^{t}$ polynomials of degree at most $\Delta$.
These are polynomials in the $M=n+(i-1)\mu\le n+c\mu$ free reals $(x,z_1,\dots,z_{i-1})$ and the $K$ quantified ones.
We use the following counting bound.
\begin{enumerate}[label=\textup{(C)},leftmargin=3em]
\item For $S_0$ polynomials of degree at most $\Delta$ in $M+K$ variables, there is a partition of $\RR^M$ into at most $(2+S_0\Delta)^{O((M+1)(K+1))}$ sets such that on each set the truth value of every one-block existential statement over these polynomials is constant.
\end{enumerate}
Here a one-block existential statement over the polynomials is a formula $\exists u\in\RR^K\,\Psi$, where $\Psi$ is a Boolean combination of the conditions that a polynomial is positive, zero or negative at $(y,u)$, with $y\in\RR^M$ free.
The bound \textup{(C)} follows from block elimination \cite[Algorithm~14.1]{BPR06}.
When $M=0$ there is just one parameter point, and when $S_0\Delta=0$ the realized signs are independent of the parameter. For $K=0$ one can use the original polynomials. Otherwise, padding the number and degree bounds to at least two, block elimination gives a family of $(2+S_0\Delta)^{O(K+1)}$ polynomials in the $M$ free variables, of degree $(2+\Delta)^{O(K+1)}$, with the following property.
The set of sign conditions realized by the original polynomials on the fiber $\{y\}\times\RR^K$ is constant as $y$ ranges over a connected component of a sign condition of the family.
By the standard count of sign conditions \cite[Proposition~7.31]{BPR06}, the number of these components is at most $(2+S_0\Delta)^{O((M+1)(K+1))}$.
The set of sign conditions realized on the fiber determines the truth value of every one-block existential statement.

The value $g_{x,h}(r_i)$ is the largest $\theta$ for which $g_{x,h}(r_i)\ge\theta$ holds.
So $g_{x,h}$ is determined by the coin prefix of $h$ and by the set of the partition in \textup{(C)} that contains $(x,z_1,\dots,z_{i-1})$.
Hence $|\mathfrak F_i|\le2^{\rho c}(2+S_0\Delta)^{O((M+1)(K+1))}$ and
\[
\ln|\mathfrak F_i|\le O((M+1)(K+1))\,(\rho c+t+\log P_{i+1}).
\]
Since $q_i\le32c^2\ln(2|\mathfrak F_i|)+1$, $K\le2\mu P_{i+1}$ and $M\le n+c\mu$, this gives $q_i\le A\,P_{i+1}(1+\ln P_{i+1})\le A\,P_{i+1}^2$ for a suitable $A=O\bigl(c^2(n+c\mu)\mu(\rho c+t)\bigr)$.
Then $P_i=q_iP_{i+1}\le A\,P_{i+1}^3$, so $P_i\le A^{(3^{c+1-i}-1)/2}$ by downward induction, and $q_1\cdots q_c=P_1\le A^{3^c}$.
\end{proof}

Write each multiset as a list $R_i=(r_i^{(1)},\dots,r_i^{(q_i)})$ and put $P_1=q_1\cdots q_c$.
A \emph{sampled leaf} is a tuple $(j_1,\dots,j_c)$ with $1\le j_i\le q_i$.
There are $P_1$ of them.
A \emph{strategy tree} assigns a reply $z_1(j_1)\in\RR^\mu$ to each element of $R_1$, a reply $z_2(j_1,j_2)\in\RR^\mu$ to each pair in $R_1\times R_2$, and so on up to $z_c(j_1,\dots,j_c)$.
It is a vector of $\mu(q_1+q_1q_2+\dots+P_1)\le2\mu P_1$ reals.
The sampled leaf $(j_1,\dots,j_c)$ \emph{accepts} if $V$ accepts $\bigl(x,r_1^{(j_1)},z_1(j_1),\dots,r_c^{(j_c)},z_c(j_1,\dots,j_c)\bigr)$.
Since the suprema in \eqref{eq:amsampled} range over independent subtrees and are attained, downward induction on the round gives
\begin{equation}\label{eq:strategytree}
\val'_1(x)=\max_{\text{strategy trees}}\ \frac{\#\{\text{accepting sampled leaves}\}}{P_1} .
\end{equation}
So $\val'_1(x)\ge1/2$ holds exactly when, for some strategy tree, at least half of the $P_1$ sampled leaves accept.
Let $T$ be the following tree on inputs $(x,z)$, where $z$ is a strategy tree.
It runs $V$ on every sampled leaf in turn, with the coin bits of the leaf as constants.
It counts the accepting runs, and it accepts when their number is at least $P_1/2$.
Before each division in a simulated run it tests the divisor, and it counts that leaf as rejecting if the divisor is zero.
As in \cref{sec:trees}, these extra tests at most double the depth of a simulated run.
The depth of $T$ is $O(P_1t)$.
If the protocol decides $L$, then by \cref{lem:coins} we have $\val'_1\ge2/3-1/8>1/2$ on $L$ and $\val'_1\le1/3+1/8<1/2$ off $L$, so
\begin{equation}\label{eq:amcert}
T\text{ accepts }(x,z)\text{ for some strategy tree }z\quad\Longleftrightarrow\quad x\in L .
\end{equation}

\begin{proof}[Proof of \cref{thm:am}]
Let $L\in\AMR[c]$ with $c$ constant.
The numbers $\rho$ and $\mu$ and the depth $t$ of the verifier tree are polynomial in the input size $n$.
So $A$ is polynomial in $n$, and so is $P_1\le A^{3^c}$.
The multisets of \cref{lem:coins} for all input sizes form Boolean advice of polynomial length.
A machine can store all of it in one real constant and read the bits by doubling and comparing, as in the proof that randomized polynomial time over the reals equals $\PR$ \cite{CKKLW95}. Include the list lengths and insert zeros as in \cref{sec:trees} to make the binary expansion unambiguous \cite[proof of Theorem~9]{Koi94}.
Consider the machine that reads the multisets for the size of its input, takes a strategy tree $z$ of at most $2\mu P_1$ reals as its certificate, and runs $T$ on $(x,z)$.
This machine runs in polynomial time, so $L\in\NPR$ by \eqref{eq:amcert}.
Conversely, every language in $\NPR$ is in $\AMR[c]$: Merlin sends a certificate in the first round, and the verifier does not use the coins or the messages of the other rounds.
\end{proof}

\begin{theorem}\label{thm:amper}
For each $m$ let a public-coin protocol as in \cref{def:am} with $c_m\ge1$ rounds, $\rho_m$ coins and $\mu_m$ real reply coordinates per round, and verifier depth $t_m$, decide $\{Y=\per_m(X)\}$ on $\RR^{m^2}\times\RR$.
If $\rho_m+\mu_m+t_m\le(m+1)^{O(1)}$, then $c_m=\Omega(\log\log m)$.
In particular $\{Y=\per_m(X)\}$ is not in $\AMR[O(1)]$.
\end{theorem}

\begin{proof}
Fix $m$ and write $c=c_m$.
Let $\rho$, $\mu$ and $t$ be the number of coins per round, the length of Merlin's messages and the depth of the verifier tree.
These three numbers are polynomial in $m$.
If $c>m$ there is nothing to prove, so let $c\le m$.
Let $P_1$ and $T$ be as above, for the input size $m^2+1$.
By \eqref{eq:amcert}, the tree $T$ satisfies the hypothesis of \cref{thm:graph} with $f=\per_m$, $n=m^2$, $d=m$, $U=\RR^{m^2}$, depth $O(P_1t)$ and at most $2\mu P_1$ certificate coordinates.
So the border complexity of $\per_m$ is at most a polynomial in $m$, $t$ and $P_1$, and hence at most $m^{O(1)}P_1^{O(1)}$, since $t$ is polynomial in $m$.
By \cref{thm:lowerbound} it exceeds $2^{\Omega((\log m)^{4/3})}$ for large $m$.
Hence $P_1\ge2^{\Omega((\log m)^{4/3})}$.
Since the input size is $m^2+1$ and $c$, $\rho$, $\mu$ and $t$ are polynomial in $m$, we have $\log A=O(\log m)$.
From $P_1\le A^{3^c}$ we get $3^c\ge\Omega((\log m)^{1/3})$, and so $c\ge\Omega(\log\log m)$.
\end{proof}

For comparison, Babai's linear-round variant of the protocol of Lund, Fortnow, Karloff and Nisan \cite{LFKN92} gives $m$ rounds over $\RR$ (see also \cite[\S4]{BM16} for the real extension). At dimension $r\ge2$, interpolate the $r$ first-row minors of the current matrix $X$ entrywise by a matrix $B(T)$ of degree at most $r-1$ taking those values at $1,\ldots,r$. Merlin sends the coefficients of a polynomial $p$ of degree at most $(r-1)^2$, claiming $p(T)=\per_{r-1}(B(T))$. Arthur checks $Y=\sum_{j=1}^r X_{1j}p(j)$, draws a fresh uniform point $a$ from a fixed power-of-two set of size greater than $3m^3$, and continues with $(B(a),p(a))$. At dimension one Arthur checks equality directly. If a false claim passes the expansion check, $p$ differs from the true polynomial, so the chance that the next claim is true is at most $(r-1)^2/(3m^3)$. The total error is at most $\sum_{r=2}^m(r-1)^2/(3m^3)<1/3$, and completeness is perfect. An initial dummy challenge and a final dummy reply give $m$ rounds in \cref{def:am}.
The lower bound of \cref{thm:amper} is doubly logarithmic because the sample sizes in \cref{lem:coins} grow by a fixed power at each round.
\Cref{thm:am,thm:amper} concern public coins.
For Boolean messages, \cref{thm:bip} excludes protocols with private coins and any number of rounds.

\section{Open problems}\label{sec:open}

\paragraph{$\PR$ versus $\NPR$.} If a language with short real certificates is the graph of a polynomial of polynomial degree, or the region on one side of such a graph, then \cref{thm:graph,thm:threshold} give an upper bound on the border complexity of that polynomial. Therefore a lower bound on border complexity cannot prove that such a language lies outside $\PR$. If a tree of depth $t$ decides a language whose boundary contains an irreducible hypersurface $\{h=0\}$, then the generic-path argument gives a nonzero multiple of $h$ that has a straight-line program of length $O(t)$, but with no bound on its degree \cite{Bur04}.

B\"urgisser conjectures that $\VNP\not\subseteq\overline{\VP}$ over $\CC$ implies $\PC\ne\NPC$ nonuniformly \cite[Conjecture~1.1]{Bur26}. The hypothesis follows from \cref{thm:lowerbound} in its form over $\CC$. Polynomial-size circuits for the resultant of $n+1$ quadratic forms in $n+1$ variables imply $\VP=\VNP$ over $\CC$ \cite[Theorem~1.4]{BCJS26}. For the related counting-hierarchy upper bound for resultant evaluation see \cite{AGS26}. Extending this implication to every nonzero multiple of that resultant would prove the conjecture. The resultant has exponential degree, so the degree dependence in \cref{thm:burgisser} is an obstacle. See also \cite{SS95} for the analogous role of multiples of integers.

\paragraph{B\"urgisser's conjecture and squarefree parts.} We record a side observation: B\"urgisser's conjecture follows from a bound on the circuit complexity of squarefree parts. Unlike the rest of the paper, this observation is not formalized in Lean. For a nonzero polynomial $P$ over $\CC$ write $\rad(P)$ for the product of its distinct irreducible factors, and write $\doteq$ for equality up to a nonzero scalar. Consider the following hypothesis.
\begin{enumerate}[label=\textup{(R)},leftmargin=3em]
\item There is a polynomial $\pi$ such that, if a polynomial $P$ over $\CC$ is computed by an arithmetic circuit of size $s$, then $\rad(P)$ is computed by an arithmetic circuit of size $\pi(s)$, whatever the degree of $P$.
\end{enumerate}
Let $\overline{\mathrm{(R)}}$ be the weaker hypothesis that bounds the border complexity of $\rad(P)$ by $\pi(s)$. Dutta, Saxena and Sinhababu conjecture a polynomial bound for the complexity of the squarefree part \cite[Conjecture~1]{DSS22}. In a form that bounds the minimum of the degree and the circuit size of $\rad(P)$, it implies \textup{(R)}: the polynomial $P\cdot(Z^{2^s}-1)$, with a new variable $Z$, has a circuit of size $O(s)$ and a squarefree part of degree at least $2^s$, so for large $s$ the bound applies to its circuit size, and setting $Z=0$ gives $\rad(P)$ up to a scalar.

\begin{lemma}\label{lem:radpath}
Let $f\in\CC[x]$ be irreducible, and let a complex tree of depth $t$ decide $\{f=0\}$. Then there are nonzero polynomials $A,B,C\in\CC[x]$, computed together by one straight-line program with $O(t)$ operations, such that
\[
f\ \doteq\ \frac{\rad(AB)\,\rad(CB)}{\rad(ACB)\,\rad(B)} .
\]
\end{lemma}

\begin{proof}
Run the tree at the generic point of $V(f)$, that is, over the function field of the irreducible hypersurface $V(f)$, and represent the values on the path it follows by fractions as in \cref{sec:cells}. The points of a dense open subset of $V(f)$ follow the same path, so the path accepts. Its conditions are $E_1=\dots=E_m=0$ and $B\ne0$, where the $E_i$ are the tested numerators of the tests answered ``yes'' and $B$ is the product of the other tested numerators and of the numerators of the divisors. All of them are computed by one straight-line program with $O(t)$ operations, $f$ divides every $E_i$, and $f$ does not divide $B$. Every point that satisfies the conditions is accepted, so it lies in $V(f)$. We discard the $E_i$ that are the zero polynomial. Some $E_i$ remains, since otherwise the open set $\{B\ne0\}$ would be accepted.

Let $A$ be one of the remaining $E_i$. Let $C$ be a nonzero linear combination of the $E_i$ that is not divisible by any irreducible factor of $A$ that fails to divide some $E_j$. Each such factor excludes a proper linear subspace of coefficient vectors, and there are finitely many. The common irreducible factors of $A$ and $C$ are then exactly the common irreducible factors $g$ of all the $E_i$. If such a $g$ does not divide $B$, then a dense open subset of $V(g)$ satisfies the conditions of the path, so $V(g)\subseteq V(f)$ and $g\doteq f$. Conversely $f$ divides $A$ and $C$ and does not divide $B$. For an irreducible $g$ the exponent of $g$ in the displayed quotient is
\[
\mathbf 1_{g\mid AB}+\mathbf 1_{g\mid CB}-\mathbf 1_{g\mid ACB}-\mathbf 1_{g\mid B},
\]
which is $1$ if $g$ divides $A$ and $C$ but not $B$, and $0$ otherwise.
\end{proof}

\begin{proposition}\label{prop:radical}
Assume \textup{(R)}. If $\NPC$ is contained in nonuniform polynomial time over $\CC$, then $\VP=\VNP$ over $\CC$. Under $\overline{\mathrm{(R)}}$ the same assumption gives $\VNP\subseteq\overline{\VP}$ over $\CC$. In particular $\overline{\mathrm{(R)}}$ implies B\"urgisser's conjecture \cite[Conjecture~1.1]{Bur26}, and together with \cref{thm:lowerbound} in its form over $\CC$ it implies $\PC\ne\NPC$ nonuniformly.
\end{proposition}

\begin{proof}
Let $p(T')$ be a monic polynomial of degree $n$ with roots $r_1,\dots,r_n$, let $q_1,\dots,q_n$ have degree less than $n$, and let $T$ be a further variable. Put
\[
f(p,q,T)=\prod_{\sigma\in S_n}\Bigl(1-T\prod_{i=1}^nq_i(r_{\sigma(i)})\Bigr).
\]
Its coefficients are symmetric in the $r_j$, so $f$ is a polynomial in $T$ and in the coefficients of $p$ and of the $q_i$. Treat the $r_j$ and the coefficients of the $q_i$ as independent variables. The values $q_i(r_j)$ are then independent over $\CC(r)$ by the Vandermonde determinant, so the $n!$ products $\prod_iq_i(r_{\sigma(i)})$ are distinct, and $S_n$ permutes them transitively. Their common minimal polynomial over the field generated by the coefficients of $p$ and of the $q_i$ therefore has degree $n!$. It equals $T^{n!}f(1/T)=\prod_\sigma\bigl(T-\prod_iq_i(r_{\sigma(i)})\bigr)$, which is monic in $T$ and hence irreducible as a polynomial by Gauss's lemma. Since $f(0)=1$, also $f$ is irreducible. The set $\{f=0\}$ is in $\NPC$: guess $z_1,\dots,z_n$, check the coefficient identity $p(T')=\prod_j(T'-z_j)$, and check $T\prod_iq_i(z_i)=1$.

By assumption, complex trees of depth polynomial in $n$ decide $\{f=0\}$. \Cref{lem:radpath} and \textup{(R)} give polynomial-size circuits for $U=\rad(AB)\rad(CB)$ and $V=\rad(ACB)\rad(B)$, with $U=\lambda fV$ for some $\lambda\ne0$. Each radical is divisible at most once by $T$, so $V$ has order $a\le2$ in $T$ at $0$. Write $U_j$ and $V_j$ for the coefficients of $T^j$. Since $f(0)=1$ we have $U_a=\lambda V_a\ne0$ and
\[
[T]\,f=\frac{U_{a+1}}{U_a}-\frac{V_{a+1}}{V_a}.
\]
Fix distinct complex numbers $r_1,\dots,r_n$ for which $V_a$ is a nonzero polynomial in the coefficients of the $q_i$, and determine the $q_i$ by interpolation from $q_i(r_j)=X_{ij}$. Then $[T]f=-\sum_\sigma\prod_iX_{i\sigma(i)}=-\per_n(X)$. The coefficients of $T^j$ for $j\le3$ are computed from the circuits for $U$ and $V$ in $\CC[x][T]/(T^4)$. Choose $X_0$ with $V_a(X_0)\ne0$ and evaluate the right-hand side at $X_0+\tau W$ modulo $\tau^{n+1}$; the constant terms of the denominators are nonzero constants, so the divisions cost $O(n^2)$ operations each. Summing the coefficients gives $-\per_n(X_0+W)$ exactly, a polynomial-size circuit for the permanent. As the permanent is complete for $\VNP$, $\VP=\VNP$. Under $\overline{\mathrm{(R)}}$ the same construction applied to approximating circuits gives coefficients that converge to those of the permanent, because the denominators have nonzero limits at $X_0$. Hence the permanent has polynomial border complexity and $\VNP\subseteq\overline{\VP}$.
\end{proof}

The identity of \cref{lem:radpath} holds unconditionally. Hypothesis \textup{(R)} is used only to bound the coefficients of $T^j$, $j\le3$, of the four squarefree parts on the interpolation slice. The identity depends on discarding multiplicities: with the polynomials $AB$, $CB$, $ACB$, $B$ in place of their squarefree parts the quotient is $1$, and quantities that are additive under products, such as root sums counted with multiplicity, cancel in the same way.

Lower bounds for all nonzero elements are known for other ideals. Forbes, Shpilka, Tzameret and Wigderson \cite{FSTW16} prove lower bounds for all nonzero multiples of explicit polynomials in several restricted circuit models. Over a field of characteristic zero, Andrews and Forbes \cite[Theorem~1.1]{AF22} show that every nonzero polynomial in the ideal of $r\times r$ minors of a generic matrix yields, through a small oracle circuit of depth three, an approximation of a determinant of size $\Theta(r^{1/3})$. For the principal ideal $(Y-\per_m(X))$ over $\RR$, \cref{thm:lowerbound,thm:burgisser} give a lower bound even for unrestricted arithmetic circuits. If a nonzero multiple has a straight-line program of length $\ell$, then the border complexity of $\per_m$ is at most $Cm^3(\ell+m^2+1)$. Hence $\ell\ge 2^{\Omega((\log m)^{4/3})}$ regardless of the degree of the multiple.

\paragraph{Subsequent work on quantifier blocks.}
The next three questions motivated by \cref{thm:second} are addressed in a subsequent preprint by Barez \cite[Theorems~A and~B]{Bar26R}. It claims a transfer from quantified real graph and threshold tests with any fixed number of blocks to polynomial \emph{complex} border size. Together with \cite[Theorem~1.1]{OAI26}, the proposed transfer would put the permanent graph outside $\PHR$ and hence give $\PHR\subsetneq\PARR$. See also the complex-field companion \cite{Bar26C}. The repository labels the real-field submission as primarily AI-generated and records no human verification. We do not rely on these claims.

Here is how the change of field would work for a real target $f$. The coefficient image of a fixed complex circuit with scalar slots is constructible. Its Zariski and Euclidean closures agree \cite[proof of Theorem~2.4]{Bur04}. Thus the conclusion of \cite[Theorem~A]{Bar26R} would give a sequence of complex slot values whose output coefficients converge to those of $f$. Represent every gate by its real and imaginary parts, using a constant number of real gates per complex gate, and take the real output. The resulting fixed real circuit graph approximates $f$ coefficientwise. By \cref{lem:closure} it gives the bound in the sense of \cref{def:border} up to a constant factor.

\paragraph{The universal--existential level.} Suppose $y=f(x)$ holds exactly when for all $z$ some $u$ is accepted. Off the graph there is a $z$ for which every $u$ is rejected. Such witnesses can escape to infinity as $(x,y)$ approaches the graph. For example, let the verifier test $yz-1=0$, accepting exactly when this test fails and ignoring $u$. Then $\forall z\,\exists u$ defines $y=0$. For $y\ne0$ the only rejecting value is $z=1/y$. On any fixed closed ball $B$ in $z$, the accepting margin of \eqref{eq:margin} is $v(y,z)=\min\{1,(1-yz)^2\}$, which tends uniformly to $1$ as $y\to0$. For fixed $N$ and $a$, the objective \eqref{eq:J} at maximizing margins changes from its value at $y=0$ by at most $\sup_{z\in B}|v(y,z)^N-1|$, uniformly over all atom locations and weights in that ball. Its maximum is therefore continuous across $y=0$. This illustrates the obstacle to using our envelope argument to bound the border complexity of $f$ polynomially in its degree, the number of variables, the tree depth and the two block lengths for this quantifier order.

\paragraph{Thresholds at the second level.} For the permanent, negating one row reduces either closed threshold to the other, and \cref{cor:second} gives the lower bound for both. For a general polynomial $f$, the analogous question is how to deduce the bound of \cref{thm:second} directly from an $\exists z\,\forall u$ verifier for $\{y\le f(x)\}$. Here the pairs $(y,z)$ over $x$ for which every $u$ is accepted can form a positive-dimensional set. If $v^N$ is bounded by a multiple of the squared distance to this set, the envelope vanishes exactly on it. One possible approach is to minimize $e-\vartheta y$ with a smaller generic linear perturbation to select a boundary point.

\paragraph{Higher levels.} At the third level, the corresponding set of lower dimension is the set of points at which an accepting margin is positive for every value of an intermediate block of variables. Its complement is not described by a single maximization. A separate question is whether $\PHR$ is contained in polynomial time with an oracle for the permanent \cite{BM16,Bur26}. Basu and Zell's real analogue of Toda's theorem \cite{BZ10} concerns the compact hierarchy and an oracle for topological invariants of semialgebraic sets.

\paragraph{Rounds.} \Cref{thm:amper} gives a lower bound of $\Omega(\log\log m)$ on the number of rounds of a public-coin protocol for the permanent, while the upper bound is $m$. The lower bound is limited by the growth of the sample sizes in \cref{lem:coins}. Under \cite[Theorem~1.1]{OAI26}, Barez \cite[Corollary~6.1]{Bar26R} claims a lower bound of $\Omega(\log m/(\log\log m)^2)$ real replies for polynomially bounded resources, even with finite private coins. This concerns the permanent. The general question of reducing constant-round private-coin protocols with real messages to real certificates remains separate. The public simulation in \cref{sec:interaction} can use polynomially many rounds.

\appendix
\section{Formal verification in Lean}\label{sec:lean}
\begingroup\raggedright

The directory \texttt{lean/} contains the Lean~4 development (Lean and Mathlib 4.36.0). All theorem names below are in the namespace \texttt{ClassSep}. For \texttt{theorem\_A} through \texttt{theorem\_F}, \texttt{\#print axioms} reports \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. This command lists logical axioms. The mathematical hypotheses supplied as arguments appear in the theorem types.

\subsection{What is formalized}

The correspondence below lists the formal results and their Lean names. It includes the class statements of \cref{thm:A,thm:B,thm:C,thm:D,thm:E}, the graph cases of \cref{thm:F}, the separate quantitative and threshold results, \cref{rem:several,rem:complexcoef} and part (a) of \cref{rem:discrete}. The public-coin simulation in \cref{sec:interaction}, part (b) of \cref{rem:discrete}, the examples after \cref{prop:value,thm:second}, the linear-round upper bound and \cref{sec:open} are outside the formalization.

\subsection{Explicit hypotheses}

The development takes the following propositions as hypotheses where needed.
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
\item \texttt{SAFacts}: the facts \ref{S2}--\ref{S8} on semialgebraic sets, each in a precise form (file \texttt{SA/Facts.lean});
\item \texttt{PermLowerBound}: \cref{thm:lowerbound};
\item \texttt{BurgisserThm}: \cref{thm:burgisser};
\item \texttt{EffectiveQE}: effective quantifier elimination \cite[Theorem~14.16]{BPR06}, used in \cref{lem:flatten}(d);
\item \texttt{CountingBound}: the counting bound (C) in the proof of \cref{lem:coins};
\item \texttt{ClassFacts} collects $\NPR,\coNPR,\Sigma_2^{\RR}\subseteq\PARR$, $\NPC,\coNPC\subseteq\PARC$, $\BIPR\subseteq\PARR$ \cite{IdR99} and $\PARR\subsetneq\IPR$ \cite[Theorem~14]{BM16}.
\item \texttt{hPublic} supplies $\AMR[\mathrm{poly}]=\IPR$ to \texttt{am\_const\_eq\_np} and \texttt{theorem\_E}. The fixed-round equality \texttt{am\_eq\_np} takes only \texttt{CountingBound}.
\end{itemize}
Fact \ref{S1} is not a hypothesis. A set is \emph{defined} to be semialgebraic if it is defined by a first-order formula over $(\RR,+,\times,<)$ with real parameters, so \ref{S1} holds by construction, and each of its applications is a proof that a concrete set has a defining formula. The theorem of Baur and Strassen (\cref{thm:baurstrassen}), Ryser's formula, Hoeffding's inequality (from Mathlib), and the unrolling of machines into trees are proved in Lean. In particular, all lower bounds for the permanent in the formalization are conditional on \texttt{PermLowerBound}, exactly as in the paper.

\subsection{Modelling choices}

\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
\item The dimension of a semialgebraic set is described by the predicate ``some projection to $d$ coordinates has nonempty interior'' (\texttt{DimGE}); \ref{S4}(a), first part, is then a theorem.
\item A tree returns an outcome: the label of the leaf reached, or a division by zero, which rejects. Sets of marked outcomes replace marked leaves, so the convention of \cref{sec:trees} that every rejection happens at a leaf is not needed. Tests may be applied to any operand.
\item Programs and circuits have numbered slots for their constants. A program or circuit \emph{graph} is the object with slots; this expresses statements such as ``the graph depends only on the graph of the program''.
\item Taylor polynomials are defined from iterated Fr\'echet derivatives, and \cref{cor:derivatives} is stated with iterated derivatives, whose components are the partial derivatives $\partial^\alpha$.
\item Machines use index registers to address field registers. The class definitions for $\PARR$ and $\PARC$ require a polynomial-time gate describer. In both fields the index width and the exact list length satisfy \texttt{UniformNat}, as does the certificate length for $\NPC$. This predicate uses fixed expressions in the input length built from natural constants, addition, truncated subtraction, multiplication, integer square root, equality tests and powers of two with polynomially bounded exponents. By induction every intermediate value has polynomial bit length and is computable in polynomial time in the unary input length. This syntax suffices for the padding convention of \cref{sec:trees}. For the Ryser circuits we prove it for the actual widths and list lengths.
\item The real certificate and protocol lengths may be arbitrary polynomially bounded functions, using the real-constant encoding of \cref{sec:trees}. Equivalence with the padded conventions is explained there informally.
\end{itemize}

\subsection{Proofs that differ from the text}

The following arguments use different proof techniques or conventions in Lean.
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
\item \cref{lem:isolate} is proved by induction on the number of certificate coordinates, splitting off one coordinate at a time: the projection to $(x,y)$ either contains a box, and the coordinate is fixed, or has finite fibers over an open set, and \ref{S5} applies. Nash manifolds and tangent spaces are not used.
\item In \cref{lem:newton}(b), in the proof of \cref{thm:onesided} and in the proof of \cref{thm:second}, the analytic implicit function theorem is replaced by little-$o$ estimates and the uniqueness of polynomial approximations of order $o(|\xi-\xi_1|^D)$.
\item In \cref{lem:envelope}, the radius $r_0$ is assumed nonnegative explicitly.
\item In the proof of \cref{thm:onesided}, the finiteness of the set $\Delta$ of exceptional levels is replaced by a density argument.
\item In \cref{lem:boolean}, the generic point is chosen outside the zero sets of finitely many nonzero polynomials, which avoids the Baire category theorem; in \cref{rem:discrete}(a) the Baire category theorem is used.
\end{itemize}

\subsection{Correspondence}

For each result we give the Lean name and the file, relative to \texttt{lean/ClassSeparations/}.

\begin{description}[leftmargin=1.6em,itemsep=1pt,font=\normalfont\bfseries]
\item[\Cref{def:tree,def:border}] \texttt{Tree}, \texttt{Tree.run}, \texttt{Tree.depth}; \texttt{IsApprox}, \texttt{BorderLE} (\texttt{Basic/Tree.lean}, \texttt{Basic/Circuits.lean}).
\item[\Cref{thm:baurstrassen}] \texttt{baur\_strassen}, \texttt{baur\_strassen'} (\texttt{Core/BaurStrassen.lean}).
\item[\Cref{lem:cells}] \texttt{cells}, \texttt{cells\_length} (\texttt{Basic/Cells.lean}).
\item[\Cref{lem:derivatives,cor:derivatives}] \texttt{derivatives}, \texttt{derivatives\_cor} (\texttt{Core/Derivatives.lean}).
\item[\Cref{lem:closure}] \texttt{closure\_lemma} (\texttt{Core/Closure.lean}).
\item[\Cref{lem:newton}] \texttt{newton\_circuit}, \texttt{newtonPoly\_eq\_taylorPoly}, \texttt{tendsto\_coeff\_newtonPoly} (\texttt{Core/Newton.lean}).
\item[\Cref{thm:local,lem:minimisers,lem:genericcentre}] \texttt{local\_theorem}, \texttt{minimisers}, \texttt{genericCentre} (\texttt{Core/Local.lean}).
\item[\Cref{lem:isolate}] \texttt{isolate} (\texttt{Cert/Isolate.lean}).
\item[\Cref{thm:graph,rem:several,thm:threshold}] \texttt{graph\_theorem}, \texttt{graph\_theorem\_vec}, \texttt{threshold\_theorem\_le}, \texttt{threshold\_theorem\_ge} (\texttt{Cert/Graph.lean}).
\item[\Cref{prop:value}] \texttt{value\_functions} (\texttt{Cert/Value.lean}).
\item[\Cref{lem:ryser}] \texttt{ryser} (\texttt{Cert/Permanent.lean}); \texttt{permLang\_mem\_PAR}, \texttt{cpermLang\_mem\_PAR} (\texttt{Machines/Perm.lean}).
\item[\Cref{cor:np}] \texttt{cor\_np} (\texttt{Cert/Permanent.lean}) for trees; \texttt{theorem\_A} (\texttt{Main.lean}) for classes.
\item[\Cref{thm:onesided,lem:margin}] \texttt{onesided}, \texttt{Margin.margin\_cert\_iff}, \texttt{OnesidedAux.lemma\_5\_2\_b}, \texttt{OnesidedAux.lemma\_5\_2\_c} (\texttt{Universal/Onesided.lean}, \texttt{Universal/Margin.lean}).
\item[\Cref{thm:complex,rem:complexcoef}] \texttt{complex\_field}, \texttt{complex\_coeff} (\texttt{Universal/Complex.lean}).
\item[\Cref{cor:conp}] \texttt{cor\_conp\_universal}, \texttt{cor\_conp\_strict}, \texttt{cor\_conp\_complex} (\texttt{Universal/Separations.lean}); \texttt{theorem\_B}, \texttt{theorem\_C} (\texttt{Main.lean}).
\item[\Cref{thm:second}] \texttt{second\_level} (\texttt{Second/Main.lean}), from \texttt{sl\_setup} (\texttt{Second/Setup.lean}) and \texttt{sl\_conclude\_proof} (\texttt{Second/Conclude.lean}).
\item[\Cref{lem:goodz,lem:flatten}] \texttt{SetupAux.lemma\_6\_2} (\texttt{Second/Goodz.lean}); \texttt{SetupAux.lemma\_6\_3\_a}, \texttt{\_b}, \texttt{\_c} (\texttt{Second/Flatten.lean}), \texttt{SetupAux.lemma\_6\_3\_d} (\texttt{Second/FlattenD.lean}) with \texttt{exponent\_bound} (\texttt{Second/Exponent.lean}).
\item[\Cref{lem:envelope,lem:continuity,lem:envelopevalue,lem:tilt}] \texttt{envelope\_props} (\texttt{Second/Envelope.lean}), \texttt{SLData.Good.env\_continuity} (\texttt{Second/Continuity.lean}), \texttt{SLData.env\_value} (\texttt{Second/EnvValue.lean}), \texttt{SLData.Good.tilt} (\texttt{Second/Tilt.lean}).
\item[\Cref{cor:second}] \texttt{cor\_second} (\texttt{Second/Main.lean}); \texttt{theorem\_B} (\texttt{Main.lean}).
\item[\Cref{def:bip,lem:boolean,thm:bip}] \texttt{VTree}, \texttt{boundary\_test}, \texttt{bip\_lower} (\texttt{Interaction/Boolean.lean}); \texttt{theorem\_D} (\texttt{Main.lean}).
\item[\Cref{rem:discrete}(a)] \texttt{boundary\_test\_countable} (\texttt{Interaction/Remark74.lean}).
\item[\Cref{def:am,lem:coins,thm:amper}] \texttt{AMProtocol}, \texttt{fixing\_coins}, \texttt{strategy\_tree} (equation \eqref{eq:amcert}), \texttt{am\_rounds} (\texttt{Interaction/AM.lean}).
\item[\Cref{thm:am}] \texttt{am\_eq\_np}, \texttt{am\_const\_eq\_np} (\texttt{Machines/AMNP.lean}).
\item[\Cref{thm:A,thm:B,thm:C,thm:D,thm:E,thm:F}] \texttt{theorem\_A}, \dots, \texttt{theorem\_F} (\texttt{Main.lean}).
\item[Classes] \texttt{P\_R}, \texttt{NP\_R}, \texttt{coNP\_R}, \texttt{Sigma2\_R}, \texttt{PAR\_R} (\texttt{Machines/Classes.lean}); \texttt{NP\_C}, \texttt{coNP\_C}, \texttt{PAR\_C} (\texttt{Machines/Complex.lean}); \texttt{BIP\_R}, \texttt{IP\_R}, \texttt{AM\_R}, \texttt{AM\_R\_const}, \texttt{AM\_R\_poly} (\texttt{Machines/Interactive.lean}).
\end{description}

The file \texttt{Pinned.lean} checks the type of the hypothesis in \cref{thm:burgisser} and proves that even the zero polynomial in no variables requires one gate. It checks explicit types for the class conclusions of \cref{thm:A,thm:B,thm:C,thm:D,thm:E} and the three graph implications of \cref{thm:F}. It also checks \cref{lem:cells,thm:graph,thm:onesided,thm:second,cor:np}, the tree bound in \cref{thm:bip}, and \cref{thm:amper}.
\par\endgroup

\bibliographystyle{alpha}
\bibliography{refs}
\end{document}